\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[margin=2.7cm]{geometry}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{orcidlink}

\hypersetup{pdfauthor={Mohan Kolli},pdftitle={Independent weights and related estimates for the one-dimensional log gas}}

\newcommand{\proofhead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\code}[1]{\texttt{\small\detokenize{#1}}}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}
\setlist[enumerate,1]{label=\textup{(\alph*)},leftmargin=2.2em}

\newcommand{\R}{\mathbb R}\newcommand{\T}{\mathbb T}\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}\newcommand{\Disc}{\mathbb D}\newcommand{\HH}{\mathbb H}
\newcommand{\X}{\mathbb X}\newcommand{\E}{\mathbb E}\newcommand{\PP}{\mathbb P}
\newcommand{\Sph}{\mathbb S}
\newcommand{\dd}{\,\mathrm d}\newcommand{\eps}{\varepsilon}
\newcommand{\kk}{\mathsf k}\newcommand{\EE}{\mathcal E}
\newcommand{\one}{\mathbf 1}\newcommand{\FF}{\mathcal F}
\DeclareMathOperator{\Var}{Var}\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\re}{Re}\DeclareMathOperator{\im}{Im}
\DeclareMathOperator{\tr}{tr}\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\sgn}{sgn}\DeclareMathOperator{\Ent}{Ent}

\renewcommand{\thesection}{S\arabic{section}}

\title[Independent weights and related estimates for the one-dimensional log gas]{Independent weights and related estimates\\ for the one-dimensional log gas}
\date{}
\dedicatory{{\upshape{\large Mohan Kolli\,\orcidlink{0009-0008-0270-2045}}\\[3pt]
{\small\href{mailto:mohan@atemporalresearch.org}{\texttt{mohan@atemporalresearch.org}}}\\[3pt]
{\small 27 December 2026}}}

\begin{document}

\begin{abstract}
The sharp free-energy inequality for the one-dimensional log gas uses a potential and a probability weight determined by the same density. We ask whether a corresponding determinant bound holds when these two inputs vary independently. At inverse temperature $\beta$ with $0<\beta<2$, we prove it for up to three particles, at $\beta=1$ for every particle number, and for each fixed particle number when $\beta$ lies in one of two intervals, near $0$ and near $1$. For weights $C/|Q|^2$, with $Q$ a polynomial of degree at most the particle number $N$ and without zeros in the closed disk, the bound holds for all $0<\beta<2$. For general weights and $N\ge4$ it remains a conjecture outside the two intervals. Only the three-particle argument for general weights uses interval arithmetic. For every $N$ and $0<\beta<2$ we prove stability of the free-energy bound in relative entropy after centring, for a sufficiently small deficit. For $N\ge2$ we determine the critical deficit. The estimate holds up to every smaller level, and no single constant works for all centred laws with deficit below the critical one. The critical deficit is given explicitly by Gamma functions and logarithms. It is the limiting deficit of symmetrised laws in which one particle moves away from the others and the two groups independently follow M\"obius images of their own circular ensembles. We also study the second variation and the mean-field limit, and give related estimates for other interactions.
\end{abstract}

\maketitle
\markboth{Mohan Kolli}{Mohan Kolli}

\section{The independent-weight problem}
This supplement accompanies \emph{Sharp Lieb--Oxford and free-energy bounds for the one-dimensional log gas} \cite{main}. References prefixed by M point to that paper. For instance, Theorem~\textup{M3} gives the sharp free-energy bound below $\beta=2$. Numbers prefixed by S refer to this supplement.

Work on the circle $\T=\R/2\pi\Z$ with Lebesgue measure. Write
\[
 g(t)=-\log|2\sin(t/2)|,\quad
 \ell(x,y)=g(x-y),\quad |\Delta(x)|=\prod_{i<j}|e^{ix_i}-e^{ix_j}|.
\]
For a density $\rho$ of mass $N$ let $U^\rho(x)=\int \ell(x,y)\rho(y)\dd y$ and $D(\rho)=\int U^\rho\rho$. We use the Fourier coefficients $\hat f(k)=(2\pi)^{-1}\int_\T f(x)e^{-ikx}\dd x$. Write $\gamma=\beta/2$ and $Z_\gamma(N)=\Gamma(1+\gamma N)/\Gamma(1+\gamma)^N$ as in \textup{(M1.4)}.

The normalising integral in \textup{(M5.1)} has two inputs, $\nu=e^{2U^\rho}$ and $p=\rho/N$. Allowing $\nu$ and $p$ to vary independently leads to the following conjecture.

\begin{conjecture}\label{conj}
For every $\gamma\in(0,1)$, $N\ge1$, every integrable $\nu\ge0$ and every probability density $p$ on $\T$,
\begin{equation}\label{eq:Tpp}
\int_{\T^N}|\Delta(x)|^{2\gamma}\prod_{i=1}^N\nu(x_i)^\gamma p(x_i)^{1-\gamma}\dd x\ \le\ (2\pi)^{\gamma N}Z_\gamma(N)\,D_N(\nu)^\gamma ,
\end{equation}
where $D_N(\nu)=\det(\hat\nu(j-k))_{0\le j,k<N}$ is the Toeplitz determinant.
\end{conjecture}

\proofhead{What is known}
The endpoint $\gamma=1$ of this formula is the Heine identity. For $0<\gamma<1$ we prove the following cases.
\begin{itemize}[leftmargin=1.6em]
\item For $\beta=1$, interlacing gives the bound for every $N$ (Proposition~\ref{prop:half}).
\item For $N=1$ it is H\"older's inequality. Propositions~\ref{prop:two} and~\ref{prop:three} cover $N=2,3$ throughout the range. The proof for three particles uses Lemma~\ref{lem:cap} and the certificate in Appendix~\ref{app:cap}.
\item At each fixed $N\ge2$ the estimate holds for $\beta$ sufficiently close to zero or to one. Theorem~\ref{thm:windows} includes equality in these intervals. Its proof uses no numerical certificate.
\item For $\nu=C/|Q|^2$, with $Q$ of degree at most $N$ and without zeros on the closed disk, Proposition~\ref{prop:rationalweight}, a consequence of Proposition~\ref{prop:weighted}, applies for every $N$ and every $0<\gamma<1$.
\end{itemize}
For each $N\ge4$ the general case remains open outside the two intervals. Proposition~\ref{prop:impl} shows why \eqref{eq:Tpp} would imply the density bound \textup{(M1.6)}. The main paper proves that bound for all $N$ directly. Continuing the constant \textup{(M1.5)} beyond $\beta=2$ fails for $N\ge2$ by Remark~\textup{M4.1}.

\proofhead{Guide to the supplement}
Section~\ref{sec:below} gives the special cases and a first-order comparison at $\gamma=0$. The variance estimate in Section~\ref{sec:secvar} enters the proof of the two intervals in Section~\ref{sec:intervals}. Section~\ref{sec:hightemp} uses Poisson averaging and the tangent inequality to control relative entropy after centring for every $N$ and $0<\beta<2$, and determines the critical deficit for this control. Section~\ref{sec:mf} studies a different limit, with $N\beta$ fixed. Section~\ref{sec:plane} and Appendix~\ref{app:riesz} concern other kernels. Section~\ref{sec:open} lists open problems, and Appendix~\ref{app:cap} describes the interval computation for three particles.

\proofhead{Conventions}
We keep the notation of Section~\textup{M1.1} for both $\X=\T$ and $\X=\R$, where $\ell(x,y)=-\log|x-y|$ on the line. A law with density $\rho$ has summed marginal $\rho\dd x$. Admissibility means $\int\rho=N$, $\int\rho\log_+\rho<\infty$ and, on the line, $\int\rho\log(1+|x|)<\infty$. We write $H_N=\sum_{i<j}\ell(x_i,x_j)$ and $\Ent(f)=\int f\log f$. With $\Disc$ the unit disk, the Poisson density is $p_a(x)=(1-|a|^2)/(2\pi|e^{ix}-a|^2)$ for $a\in\Disc$. A basic density on the circle is a sum of such densities, allowing repetitions. We use $p_a$ for a Poisson density and $p_k$ for a power sum when $k$ is a positive integer.

\subsection{An independent potential and a probability weight}\label{sec:weighted}
Let $\dd\omega=\dd x/(2\pi)$, $z=e^{ix}$, and let $\E_\gamma$ denote expectation under the circular ensemble $L_\gamma$ with density $|\Delta|^{2\gamma}/Z_\gamma(N)$ relative to $\omega^N$. The two inputs may vary independently if we replace the Toeplitz determinant by its Szeg\H o upper bound. The distinction disappears for the equality weights of Lemma~\textup{M2.3}.

\begin{proposition}\label{prop:weighted}
Let $N\ge1$, $0<\gamma\le1$ and $\delta=1-\gamma$. Let $p$ be any probability density relative to $\dd x$ and let $\phi$ be real and bounded with $S(\phi)=\sum_{k\ge1} k|\hat\phi(k)|^2<\infty$. Then
\begin{equation}\label{eq:weighted}
 \log \E_\gamma\prod_{i=1}^N e^{\gamma\phi(x_i)}(2\pi p(x_i))^\delta
 \le \gamma\bigl(N\hat\phi(0)+S(\phi)\bigr).
\end{equation}
For $0<\gamma<1$, equality holds precisely when $p=p_a$ and $e^\phi=Cp_a^N$ almost everywhere, for some $a\in\Disc$ and $C>0$. At $\gamma=1$ we set $(2\pi p)^0=1$ everywhere. Equality then holds as in Lemma~\textup{M2.3}.
\end{proposition}
\begin{proof}
At $\gamma=1$ use the Heine identity and Lemma~\textup{M2.3}. Suppose $0<\gamma<1$. Call the expectation in \eqref{eq:weighted} $I$. Tilt $L_\gamma$ by the displayed product and divide by $I$ to obtain a probability law $P$ with summed density $\sigma$. Indeed $0<I<\infty$ since the diagonals are null, $\phi$ and $\Delta$ are bounded and $p^\delta$ is integrable. Relative to Lebesgue measure the joint density is bounded by a constant times $\prod_i p(x_i)^\delta$, so it belongs to $L^{1/\delta}$ and $\sigma\le C' p^\delta$. Since $1/\delta>1$, both entropies are finite. The interaction is integrable by H\"older's inequality, since the log kernel belongs to every finite $L^q$ on the circle. Also $\int_{\{p>0\}}\sigma|\log p|<\infty$ since $u^\delta|\log u|\le C_\delta(1+u)$.

Put $a_k=\int z^{-k}\sigma(x)\dd x$ and let $F$ be the deficit in \textup{(M1.6)}. For densities of the same mass use $\KL(f\Vert g)=\int f\log(f/g)$. Expanding the log likelihood relative to $L_\gamma$ gives
\[
 F=\gamma\left(\int\sigma\phi-D(\sigma)\right)-\log I
      -\delta\KL(\sigma\Vert Np).
\]
By \textup{(M2.1)} and completion of squares,
\[
 \gamma\bigl(N\hat\phi(0)+S(\phi)\bigr)-\log I
 =F+\delta\KL(\sigma\Vert Np)
       +\gamma\sum_{k\ge1}\frac{|k\hat\phi(k)-a_k|^2}{k}.
\]
To pair $\sigma$ with $\phi$, first use Poisson averages of $\phi$ and pass to the limit by bounded convergence and Cauchy--Schwarz, since $S(\phi)$ and $D(\sigma)$ are finite. Theorem~\textup{M3} gives $F\ge0$.

Equality forces $\sigma=Np_a$ by Theorem~\textup{M3}, then $p=p_a$ and $k\hat\phi(k)=N\bar a^k$ for $k\ge1$. The logarithm series gives $e^\phi=Cp_a^N$. Conversely these inputs tilt $L_\gamma$ by a constant times $\prod_i(2\pi p_a(x_i))^{1+\gamma(N-1)}$. By Lemma~\textup{M2.2} the normalised tilt is the image of $L_\gamma$ under the inverse of $z\mapsto(z-a)/(1-\bar a z)$ applied to each coordinate. Its summed density is $Np_a$. All three terms vanish.
\end{proof}

For $0<\gamma\le1$ and $t(z)=\sum_{k\ge1}t_kz^k$ analytic near the closed disk, take $\phi=2\re t$ and write $q=2\pi p$. This gives
\[
 \log \E_\gamma\prod_i e^{2\gamma\re t(z_i)}q(z_i)^{1-\gamma}
 \le\gamma\sum_{k\ge1}k|t_k|^2,\qquad \int q\dd\omega=1 .
\]
For $0<\gamma<1$ equality means $q=2\pi p_a$ and $t(z)=-N\log(1-\bar a z)$. For $q=1$ the bound agrees with \cite[Cor.~1.3, (1.3)]{Gor25}.

\begin{proposition}\label{prop:rationalweight}
For every $N\ge1$, $0<\gamma<1$ and every probability density $p$, \eqref{eq:Tpp} holds if $\nu=C/|Q|^2$, where $C>0$ and $Q$ is a polynomial of degree at most $N$ without zeros in the closed disk. Equality holds exactly for $p=p_a$ and $\nu=C' p_a^N$ almost everywhere, with $a\in\Disc$ and $C'>0$.
\end{proposition}
\begin{proof}
For $\phi=\log\nu$, Lemma~\textup{M2.3} gives $\log D_N(\nu)=N\hat\phi(0)+S(\phi)$. Exponentiate \eqref{eq:weighted} and multiply by $(2\pi)^{\gamma N}Z_\gamma(N)$ to obtain \eqref{eq:Tpp}, with the same equality cases.
\end{proof}

\section{Independent weights and special cases}\label{sec:below}

Throughout this section $0<\gamma\le1$, $\beta=2\gamma$, and $Z_\gamma(N)$ is given by \textup{(M1.4)}. For $\gamma=1$ the factors with the exponent $1-\gamma$ are equal to one.

\subsection{From weights to densities}
\begin{proposition}\label{prop:impl}
Let $A>0$ be such that for all integrable $\nu\ge0$ and all probability densities $p$ on $\T$
\begin{equation}\label{eq:hypA}
\int_{\T^N}|\Delta(x)|^{2\gamma}\prod_i\nu(x_i)^\gamma p(x_i)^{1-\gamma}\dd x\le(2\pi)^{\gamma N}A\,D_N(\nu)^\gamma .
\end{equation}
Then for every probability density $P$ on $\X^N$ with admissible density $\rho$
\begin{equation}\label{eq:concA}
\beta\,\E_PH_N+\Ent(P)\ge\gamma D(\rho)+(1-\gamma)\Ent(\rho)-\bigl[\gamma N\log2\pi+\log A+(1-\gamma)N\log N\bigr].
\end{equation}
If $\X=\T$ and there is equality in \eqref{eq:concA}, then there is equality in \eqref{eq:hypA} for $\nu=e^{2U^\rho}$, $p=\rho/N$, and $P$ is proportional to the integrand in \eqref{eq:hypA}.
\end{proposition}
\begin{proof}
Both sides of \eqref{eq:concA} change by the same amount under the Cayley map (Lemma \textup{M2.2}), so let $\X=\T$. We may assume that $\E_PH_N$ and $\Ent(P)$ are finite. Let $\nu=e^{2U^\rho}$, $p=\rho/N$ and let $W$ be the integrand in \eqref{eq:hypA}. $P$-almost surely the points are distinct and $\rho(x_i)>0$, so $W>0$ and
\[ \int P\log W=-2\gamma\,\E_PH_N+2\gamma D(\rho)+(1-\gamma)\bigl(\Ent(\rho)-N\log N\bigr),\]
because $\int\rho U^\rho=D(\rho)$. By Jensen's inequality $\int P\log(P/W)\ge-\log\int W$, with equality only if $P=W/\int W$. By \eqref{eq:hypA} and Corollary \textup{M4}, $\log\int W\le\gamma N\log2\pi+\log A+\gamma D(\rho)$. Insert these.
\end{proof}

For $A=Z_\gamma(N)$ the bracket in \eqref{eq:concA} is $c_N(\beta)$. So \eqref{eq:Tpp} implies \textup{(M1.6)}.

\begin{lemma}\label{lem:back}
Let $\X=\T$. The circular $\beta$-ensemble and its images under M\"obius maps give equality in \textup{(M1.6)}. If $0<\gamma<1$, $\rho=Np$ with a Poisson kernel $p$, and $P$ gives equality in \textup{(M1.6)}, with \eqref{eq:Tpp} known for this $\gamma$ and $N$, then $P$ is such an image.
\end{lemma}
\begin{proof}
For $P=|\Delta|^{2\gamma}/((2\pi)^NZ_\gamma(N))$ the left side of \textup{(M1.6)} is $-N\log2\pi-\log Z_\gamma(N)$. Here $\rho=N/2\pi$, $D(\rho)=0$, $\Ent(\rho)=N\log N-N\log2\pi$, and the right side is the same number. The rest of the first claim is Lemma \textup{M2.2}. For the second claim, a M\"obius map takes $p$ to $1/2\pi$. Then $U^\rho=0$, and by Proposition \ref{prop:impl} $P$ is proportional to $|\Delta|^{2\gamma}$.
\end{proof}

\subsection{The case \texorpdfstring{$\beta=1$}{beta = 1}}

\emph{Superpositions.} Gunson \cite[p.~752, before (3)]{Gun62} attributes the following conjecture to Part~III of Dyson's series \cite{Dys62c}. Superpose two independent circular $\beta=1$ samples of size $N$. Choose one of the two alternating classes in cyclic order with probability $1/2$ each. Gunson proves that the retained points have the circular $\beta=2$ law \cite[(3) and the paragraph after (11), pp.~752--753]{Gun62}. His determinant argument is related to Lemma~\ref{lem:gun}. The factor $2^N$ in that lemma appears explicitly for ordered real points in \cite[Lemma~4.1, (4.1)]{FR01}.

\begin{lemma}[{cf.~\cite[(5)--(10)]{Gun62} and \cite[Lemma~4.1, (4.1)]{FR01}}]\label{lem:gun}
For $0\le z_1<\dots<z_{2N}<2\pi$
\[ \sum_{|S|=N}|\Delta(z_S)||\Delta(z_{S^c})|=2^N|\Delta(z_1,z_3,\dots,z_{2N-1})||\Delta(z_2,z_4,\dots,z_{2N})|,\]
where $S$ runs over the subsets of $\{1,\dots,2N\}$ with $N$ elements and $z_S=(z_i)_{i\in S}$.
\end{lemma}
\begin{proof}
By continuity let $z_1>0$. With $t_i=-\cot\frac{z_i}2$ we have $t_1<\dots<t_{2N}$ and $2\sin\frac{z_j-z_i}2=2\sin\frac{z_i}2\sin\frac{z_j}2(t_j-t_i)$. In every term on both sides each point occurs in $N-1$ differences. So it suffices to show, as an identity between polynomials,
\[ L(t):=\sum_{|S|=N}\ \prod_{\substack{i<j\\\{i,j\}\subset S\text{ or }S^c}}(t_j-t_i)=2^N\prod_{\substack{i<j\\ i\equiv j\ (2)}}(t_j-t_i).\]
Both sides are homogeneous of degree $N(N-1)$. Let $i<j$, $j-i$ even, and put $t_i=t_j$. The terms with $i,j$ on the same side vanish. If $i\in S$, $j\in S^c$, compare the term of $S$ with the term of the set $S'$ obtained by exchanging $i$ and $j$. Each $k$ with $i<k<j$ gives one factor that changes its sign, and the other factors do not change. There are $j-i-1$ such $k$, an odd number, so the two terms cancel. Hence $L$ is divisible by the product on the right, and it is a constant multiple of it. For $t_1=t_2=s_1$, $t_3=t_4=s_2$, \dots\ only the $2^N$ sets $S$ that separate each pair contribute, and each contributes $\prod_{i<j}(s_j-s_i)^2$, which is also the value of the product on the right. So the constant is $2^N$.
\end{proof}

\begin{lemma}\label{lem:inter}
Let $u$ consist of $N$ distinct points on $\T$ and let $G_1,\dots,G_N$ be the arcs of $\T\setminus u$. Then $\int_{G_1\times\dots\times G_N}|\Delta(u')|\dd u'=\kappa_N|\Delta(u)|$ with a constant $\kappa_N$.
\end{lemma}
This integral is the normalisation of the conditional density in Forrester and Rains \cite[Lem.~1, (4.6), and Thm.~3, (4.14)--(4.15), pp.~12--13]{FR05} at $d_0=d=1$. With one angle in each successive gap their constant is $\kappa_N^{-1}=\Gamma((N+1)/2)^2/(2\pi)$. We give a direct determinant proof.
\begin{proof}
Let $u_1<\dots<u_N<u_{N+1}:=u_1+2\pi$ and $G_b=(u_b,u_{b+1})$. For $u'_b\in G_b$, $|\Delta(u')|=\prod_{a<b}2\sin\frac{u'_b-u'_a}2=\zeta\det(e^{imu'_b})_{m,b}$, where $m$ runs over $M=\{-\frac{N-1}2,\dots,\frac{N-1}2\}$ and $|\zeta|=1$ is a constant. The same formula holds for $u$. Integrate each column over $G_b$. For $m\ne0$ the entry becomes $\frac1{im}(e^{imu_{b+1}}-e^{imu_b})$. Let $F_b=(e^{imu_b})_m$.

If $N$ is even, all $m$ are half-integers and $F_{N+1}=-F_1$. The columns are $F_2-F_1,\dots,F_N-F_{N-1},-F_1-F_N$, up to the factors $\frac1{im}$ of the rows. Adding the first $N-1$ columns to the last one gives $-2F_1$. So the determinant is $\pm2\det(F_1,\dots,F_N)$ and $\kappa_N=2\prod_m|m|^{-1}$.

If $N$ is odd, the row $m=0$ is $(u_{b+1}-u_b)_b$, and in the other rows $F_{N+1}=F_1$. Add all columns to the last one. It becomes $2\pi$ in the row $m=0$ and $0$ elsewhere. What remains is the determinant of $(e^{imu_{b+1}}-e^{imu_b})_{m\ne0,b<N}$, which is $\pm\det(F_1,\dots,F_N)$, since the row $m=0$ of $(F_1,\dots,F_N)$ consists of ones. So $\kappa_N=2\pi\prod_{m\ne0}|m|^{-1}$.
\end{proof}

\begin{proposition}\label{prop:half}
Inequality \eqref{eq:Tpp} holds for $\gamma=\frac12$ and every $N$.
\end{proposition}
\begin{proof}
Let $I$ be the left side of \eqref{eq:Tpp}. Identify $\T$ with $[0,2\pi)$ and let $T(v)=\inf\{x\in[0,2\pi):\int_0^xp\ge\frac v{2\pi}\}$, $0<v<2\pi$. $T$ is strictly increasing and pushes $\frac{\mathrm dv}{2\pi}$ to $p\dd x$. Let $a(v)=(\nu/p)^{1/2}(T(v))$, finite for almost every $v$, and $\Phi(v)=|\Delta(Tv)|\prod_{i=1}^Na(v_i)$ with $Tv=(Tv_i)_i$. Then
\begin{equation}\label{eq:Phi}
\begin{gathered}
I=(2\pi)^{-N}\int_{(0,2\pi)^N}\Phi\dd v,\\
\int_{(0,2\pi)^N}\Phi^2\dd v\le(2\pi)^N\int_{\T^N}|\Delta|^2\prod_i\nu(x_i)\dd x=(2\pi)^{2N}N!\,D_N(\nu),
\end{gathered}
\end{equation}
by \textup{(M2.4)}. Let $O_n=\{0<z_1<\dots<z_n<2\pi\}$. Write $I^2$ as an integral over $2N$ variables, and sort them. Since $\Phi$ is symmetric and $T$ is increasing, Lemma \ref{lem:gun} at the points $T(z_1)<\dots<T(z_{2N})$ gives
\begin{equation}\label{eq:I2}
I^2=\frac{(N!)^2}{(2\pi)^{2N}}\int_{O_{2N}}\sum_{|S|=N}\Phi(z_S)\Phi(z_{S^c})\dd z=\frac{(N!)^22^N}{(2\pi)^{2N}}\int_{O_{2N}}\Phi(z_1,z_3,\dots)\,\Phi(z_2,z_4,\dots)\dd z .
\end{equation}
Let $\Theta(v)=\Phi(v)/|\Delta(v)|$. With $u=(z_1,z_3,\dots)$, $u'=(z_2,z_4,\dots)$,
\begin{equation}\label{eq:amgm}
\Phi(u)\Phi(u')=\Theta(u)\Theta(u')\,|\Delta(u)||\Delta(u')|\le\tfrac12\bigl(\Theta(u)^2+\Theta(u')^2\bigr)|\Delta(u)||\Delta(u')| .
\end{equation}
Let $R\subset O_N\times O_N$ be the set of pairs $(u,u')$ such that every arc of $\T\setminus u$ contains exactly one point of $u'$. Up to a null set it is the disjoint union of $\{u_1<u_1'<u_2<\cdots\}$ and $\{u'_1<u_1<u'_2<\cdots\}$, and these two sets are exchanged by $(u,u')\mapsto(u',u)$. So the integral of the right side of \eqref{eq:amgm} over $O_{2N}$ is, by Lemma \ref{lem:inter},
\[ \frac12\int_R\Theta(u)^2|\Delta(u)||\Delta(u')|\dd u\dd u'=\frac{\kappa_N}2\int_{O_N}\Theta^2|\Delta|^2\dd u=\frac{\kappa_N}{2N!}\int_{(0,2\pi)^N}\Phi^2\dd v .\]
With \eqref{eq:Phi} and \eqref{eq:I2} we get $I^2\le C_ND_N(\nu)$, $C_N=(N!)^22^{N-1}\kappa_N$. For $\nu=1$, $p=\frac1{2\pi}$ all steps are equalities, and $I=(2\pi)^{-N/2}\int|\Delta|=(2\pi)^{N/2}Z_{1/2}(N)$. So $C_N=(2\pi)^NZ_{1/2}(N)^2$.
\end{proof}

\subsection{Two particles}
\begin{proposition}\label{prop:two}
Inequality \eqref{eq:Tpp} holds for $N=2$ and every $0<\gamma\le1$. If $0<\gamma<1$ and $\nu$ is not zero almost everywhere, equality implies that $p$ is a Poisson kernel.
\end{proposition}
\begin{proof}
Assume that $\nu$ does not vanish almost everywhere. Let $\eta(x)=(\cos\frac x2,\sin\frac x2)^t$, defined up to a sign. Then $|e^{ix}-e^{iy}|=2|\eta(x)\wedge\eta(y)|$. The matrix $S=\int\nu\,\eta\eta^t\dd x$ is positive definite, and since $\eta\eta^t=\frac12\bigl(\begin{smallmatrix}1+\cos x&\sin x\\\sin x&1-\cos x\end{smallmatrix}\bigr)$,
\[ \det S=\tfrac14\bigl[(2\pi\hat\nu(0))^2-|2\pi\hat\nu(1)|^2\bigr]=\pi^2D_2(\nu).\]
Let $M=(\det S)^{1/4}S^{-1/2}$. Then $\det M=1$ and $MSM^t=(\det S)^{1/2}\cdot1$. Write $M\eta(x)=\pm r(x)\eta(\tilde x)$ with $r>0$. The map $x\mapsto\tilde x$ is a M\"obius map of $\T$, $|e^{ix}-e^{iy}|=r(x)r(y)|e^{i\tilde x}-e^{i\tilde y}|$, and
\[ \int r^2\nu\dd x=\tr(MSM^t)=2(\det S)^{1/2}=2\pi D_2(\nu)^{1/2}.\]
Let $\mu$ be the image of the measure $(r^2\nu)^\gamma p^{1-\gamma}\dd x$ under $x\mapsto\tilde x$. The left side of \eqref{eq:Tpp} is
\[ \iint|e^{is}-e^{it}|^{2\gamma}\dd\mu(s)\dd\mu(t)=\sum_{k\in\Z}c_k\Bigl|\int e^{-iks}\dd\mu\Bigr|^2,\qquad c_k=\frac{(-1)^k\,\Gamma(1+2\gamma)}{\Gamma(1+\gamma+k)\Gamma(1+\gamma-k)},\]
where $c_k$ are the Fourier coefficients of $|1-e^{it}|^{2\gamma}$, an absolutely convergent series. We have $c_0=Z_\gamma(2)$ and $c_k/c_{k-1}=\frac{k-1-\gamma}{k+\gamma}$ for $k\ge1$. This is negative for $k=1$ and $\ge0$ for $k\ge2$, so $c_k\le0$ for all $k\ne0$, and $c_k<0$ if $\gamma<1$. With H\"older's inequality
\[ \sum_kc_k|\cdot|^2\le Z_\gamma(2)\,\mu(\T)^2,\qquad\mu(\T)=\int(r^2\nu)^\gamma p^{1-\gamma}\dd x\le\Bigl(\int r^2\nu\Bigr)^\gamma=(2\pi)^\gamma D_2(\nu)^{\gamma/2}.\]
This is \eqref{eq:Tpp}. If $0<\gamma<1$ and equality holds, then $\mu$ is a multiple of Lebesgue measure, because all its Fourier coefficients with $k\neq0$ vanish, and $r^2\nu$ is a multiple of $p$. So $p\dd x$ is the image of $\frac{\mathrm dx}{2\pi}$ under a M\"obius map.
\end{proof}

\subsection{An equivalent form of the conjecture}\label{sec:C2}
Let $m(x)=(1,e^{ix},\dots,e^{i(N-1)x})^t\in\C^N$, so that $|\Delta(x)|=|\det(m(x_1),\dots,m(x_N))|$.

\begin{proposition}\label{prop:C2}
Let $0<\gamma\le1$ and $N\ge1$. Inequality \eqref{eq:Tpp} holds for all $\nu,p$ if and only if for all integrable $w\ge0$ and all positive definite Hermitian $N\times N$ matrices $M$ with $\det M=1$
\begin{equation}\label{eq:C2}
\int_{\T^N}|\Delta(x)|^{2\gamma}\prod_iw(x_i)\dd x\le\frac{Z_\gamma(N)}{N^{\gamma N}}\Bigl(\int_\T w\,(m^*Mm)^\gamma\dd x\Bigr)^N .
\end{equation}
\end{proposition}
\begin{proof}
For integrable $\nu\ge0$, not almost everywhere $0$, let $T_\nu=\frac1{2\pi}\int\nu\,mm^*\dd x$. This matrix is positive definite, $\det T_\nu=D_N(\nu)$, $\int\nu\,m^*Mm\dd x=2\pi\tr(MT_\nu)$, and by the inequality of the arithmetic and geometric means $\tr(MT_\nu)\ge N\det(MT_\nu)^{1/N}=ND_N(\nu)^{1/N}$, with equality for $M=D_N(\nu)^{1/N}T_\nu^{-1}$.

Assume \eqref{eq:C2} and let $w=\nu^\gamma p^{1-\gamma}$ and $M$ be this minimiser. By H\"older's inequality
\[\int w\,(m^*Mm)^\gamma\dd x\le\Bigl(\int\nu\,m^*Mm\dd x\Bigr)^\gamma=(2\pi N)^\gamma D_N(\nu)^{\gamma/N},\]
and \eqref{eq:Tpp} follows. Conversely, assume \eqref{eq:Tpp}, let $w,M$ be given, $G=m^*Mm$ and $J=\int wG^\gamma>0$. Put $p=wG^\gamma/J$ and $\nu=p/G$. Then $\nu^\gamma p^{1-\gamma}=w/J$ and $ND_N(\nu)^{1/N}\le\frac1{2\pi}\int\nu G=\frac1{2\pi}$. So \eqref{eq:Tpp} gives $J^{-N}\int|\Delta|^{2\gamma}\prod w\le(2\pi)^{\gamma N}Z_\gamma(N)(2\pi N)^{-\gamma N}$, which is \eqref{eq:C2}.
\end{proof}

Inequality \eqref{eq:C2} can be read as follows. Among probability measures on the image of the curve $m$ under an invertible linear map, normalised to unit vectors, $\E|\det(\xi_1,\dots,\xi_N)|^{2\gamma}$ is largest for the uniform law on the curve $m/\sqrt N$ itself. For probability measures on the whole unit sphere of $\R^d$ the corresponding question is studied in \cite{BFGMPV}. There it is conjectured that the uniform measure maximises the mean of the $s$-th power of the volume spanned by $k\ge3$ independent vectors for $0<s<2$; for $k=2$ this is proved.

\proofhead{A dual form}
The conjecture can also be stated with one density. For a density $\sigma$ of mass $N$ on $\T$ put
\[
 K_1(\sigma)=\sup_f\Bigl\{\int\sigma f\dd x-\log D_N(e^f)\Bigr\},
\]
the supremum over bounded real $f$. Fix $N\ge1$ and $0<\gamma<1$. Then \eqref{eq:Tpp} holds for all $\nu,p$ if and only if
\[
 \KL(P\Vert L_\gamma)\ \ge\ \gamma K_1(\sigma)+(1-\gamma)\KL\bigl(\sigma\,\Vert\,N/(2\pi)\bigr)
\]
for every probability density $P$ on $\T^N$ with summed density $\sigma$. For admissible $\sigma$, Theorem~\textup{M3} is this inequality with $D(\sigma)$ in place of $K_1(\sigma)$. Corollary~\textup{M4} gives $K_1(\sigma)\ge D(\sigma)$ for admissible $\sigma$. Indeed let $\sigma_r$ be the Poisson mean of $\sigma$ at radius $r<1$ and $f=2U^{\sigma_r}$. Put $a_k=\int\sigma(x)e^{-ikx}\dd x$. By Corollary~\textup{M4} for $\sigma_r$ and Lemma~\textup{M2.1}, $\int\sigma f\dd x-\log D_N(e^f)\ge2\int\sigma U^{\sigma_r}\dd x-D(\sigma_r)=\sum_{k\ge1}(2r^k-r^{2k})|a_k|^2/k$, and this tends to $D(\sigma)$ as $r\to1$. So the conjecture asks for a stronger form of Theorem~\textup{M3}. At $\gamma=1$ the displayed inequality follows from Gibbs' inequality and the Heine identity.

To prove the equivalence let $\Lambda(h)=\log\E_\gamma\prod_ie^{h(x_i)}$ for bounded real $h$. With $\nu=e^f$ and $2\pi p=e^\psi/\int e^\psi\dd\omega$, \eqref{eq:Tpp} reads
\[
 \Lambda(\gamma f+(1-\gamma)\psi)\le\gamma\log D_N(e^f)+(1-\gamma)N\log\int e^\psi\dd\omega .
\]
If this holds for all bounded $f,\psi$, then \eqref{eq:Tpp} holds for all inputs. Indeed truncate $\nu$ and $p$ above and below and renormalise $p$. The Toeplitz determinants converge by $L^1$ convergence, and Fatou's lemma applies on the left. Now let $P$ have summed density $\sigma$. Gibbs' inequality gives $\KL(P\Vert L_\gamma)\ge\int\sigma h\dd x-\Lambda(h)$ for bounded $h$. Take $h=\gamma f+(1-\gamma)\psi$, insert the bound for $\Lambda$, and take the suprema over $f$ and $\psi$ separately. The second supremum is $\KL(\sigma\Vert N/(2\pi))$. Conversely, given bounded $f,\psi$, apply the one-density inequality to $P=e^{\sum_ih(x_i)-\Lambda(h)}L_\gamma$, for which $\KL(P\Vert L_\gamma)=\int\sigma h\dd x-\Lambda(h)$, and bound the two suprema from below by their values at $f$ and $\psi$.

\subsection{A concavity property for every \texorpdfstring{$N$}{N}}\label{sec:lor}
Let $\mathrm d\omega=\frac{\mathrm dx}{2\pi}$ be the normalised Lebesgue measure on $\T$. For $v_1,\dots,v_N\in L^1(\T)$ let
\[ \FF_N(v_1,\dots,v_N)=\int_{\T^N}|\Delta(x)|^{2\gamma}\prod_{i=1}^Nv_i(x_i)\dd\omega(x_i),\qquad \FF_N(v)=\FF_N(v,\dots,v). \]
This $N$-linear form is symmetric, and it is continuous on $L^1(\T)^N$ because $|\Delta|$ is bounded. By \textup{(M1.4)}, $\FF_N(1)=Z_\gamma(N)$. We write $v^{[k]}$ for $k$ arguments equal to $v$. Both sides of \eqref{eq:C2} are homogeneous of degree $N$ in $\mathrm dx$, so \eqref{eq:C2} is the same as
\begin{equation}\label{eq:C2om}
\FF_N(w)\le\frac{Z_\gamma(N)}{N^{\gamma N}}\Bigl(\int_\T w\,(m^*Mm)^\gamma\dd\omega\Bigr)^N .
\end{equation}

\begin{lemma}\label{lem:lor}
Let $N\ge2$, $0<\gamma\le1$, let $v\in L^1(\T)$ be positive almost everywhere, let $k$ be a bounded measurable real function and $h=kv$. Then
\begin{equation}\label{eq:lor}
\FF_N(v^{[N-1]},h)^2\ \ge\ \FF_N(v)\,\FF_N(v^{[N-2]},h,h).
\end{equation}
If $\gamma<1$, equality holds only if $k$ is constant almost everywhere.
\end{lemma}
\begin{proof}
We use the following remark. \emph{Let $q$ be a symmetric bilinear form on a real vector space $\mathcal H$, let $v\in\mathcal H$ with $q(v,v)>0$, and let $\lambda$ be a linear functional with $\lambda(v)\ne0$ and $q(h,h)\le0$ whenever $\lambda(h)=0$. Then $q(v,h)^2\ge q(v,v)q(h,h)$ for all $h$. If even $q(h,h)<0$ whenever $\lambda(h)=0$ and $h\ne0$, equality holds only for multiples $h$ of $v$.} Indeed, let $\lambda(h-\tau v)=0$. The quadratic polynomial $u\mapsto q(h-uv,h-uv)$ has the leading coefficient $q(v,v)>0$ and a value $\le0$ at $u=\tau$. So its discriminant is $\ge0$, and it is $>0$ if the value at $\tau$ is negative. In what follows $\mathcal H$ is the space of the functions $kv$ with bounded $k$.

\emph{$N=2$.} With the numbers $c_k$ from the proof of Proposition \ref{prop:two}, $\FF_2(h,h)=\sum_{k\in\Z}c_k|\hat h(k)|^2$, and $c_k\le0$ for $k\ne0$, with $c_k<0$ if $\gamma<1$. Apply the remark with $\lambda(h)=\hat h(0)$.

\emph{Induction.} Let $N\ge3$ and assume the lemma for $N-1$. Let $d_x(y)=|e^{ix}-e^{iy}|^{2\gamma}$. Then
\begin{equation}\label{eq:peel}
\FF_N(h,v_2,\dots,v_N)=\int_\T h(x)\,\FF_{N-1}(d_xv_2,\dots,d_xv_N)\dd\omega(x).
\end{equation}
Let $A(y,z)=\int_{\T^{N-2}}|\Delta(y,z,x_3,\dots,x_N)|^{2\gamma}\prod_{i\ge3}v(x_i)\dd\omega(x_i)$. This is a continuous symmetric function, and $A(y,z)>0$ if $e^{iy}\ne e^{iz}$. We also write $A$ for the operator with this kernel, $(Ah)(y)=\int A(y,z)h(z)\dd\omega(z)$. Then
\[ (Ah)(x)=\FF_{N-1}\bigl((d_xv)^{[N-2]},d_xh\bigr),\qquad \int hAh\dd\omega=\FF_N(v^{[N-2]},h,h).\]
Let $b(x)=(Av)(x)=\FF_{N-1}(d_xv)>0$. The function $b$ is continuous, so it is bounded above and below by positive constants. By \eqref{eq:peel} and \eqref{eq:lor} for $N-1$, applied to $d_xv$ and $d_xh=k\,d_xv$,
\begin{equation}\label{eq:boch}
\int hAh\dd\omega=\int v(x)\,\FF_{N-1}\bigl((d_xv)^{[N-3]},d_xh,d_xh\bigr)\dd\omega(x)\le\int v\,\frac{(Ah)^2}b\dd\omega .
\end{equation}
Let $\mathsf S$ be the operator on $L^2(\omega)$ with the kernel $(v/b)^{1/2}(y)\,A(y,z)\,(v/b)^{1/2}(z)$. The kernel is symmetric, square integrable and positive almost everywhere, so $\mathsf S$ is compact and its largest eigenvalue is simple, with a positive eigenfunction (Jentzsch's theorem). The function $e=(vb)^{1/2}\in L^2(\omega)$ is positive and $\mathsf Se=(v/b)^{1/2}Av=e$. As $e$ is not orthogonal to the positive eigenfunction of the largest eigenvalue, this eigenvalue is $1$. For $h=kv$ let $f=ke$. Then $\mathsf Sf=(v/b)^{1/2}Ah$, and \eqref{eq:boch} says $\langle f,\mathsf Sf\rangle\le\|\mathsf Sf\|^2$. The functions $ke$ with bounded $k$ are dense in $L^2(\omega)$, so this holds for all $f$. Hence $\mathsf S$ has no eigenvalue in $(0,1)$, and $\mathsf S\le0$ on the orthogonal complement of $e$. In other words, $\int hAh\dd\omega\le0$ whenever $\lambda(h):=\int hAv\dd\omega=\int k e^2\dd\omega=0$. Since $\lambda(v)=\FF_N(v)>0$, the remark gives \eqref{eq:lor}.

\emph{Equality.} Let $\gamma<1$, $\lambda(h)=0$ and $\int hAh\dd\omega=0$. We show $h=0$. As $\mathsf S\le0$ on the complement of $e$, $\langle f,\mathsf Sf\rangle=0$ implies $\mathsf Sf=0$, so $Ah=0$ almost everywhere, and everywhere by continuity. So both sides of \eqref{eq:boch} vanish, and for almost every $x$ there is equality in \eqref{eq:lor} for $N-1$, $d_xv$ and $d_xh$. By the induction hypothesis $k$ is constant, and $\lambda(h)=0$ gives $k=0$.
\end{proof}

\begin{corollary}\label{cor:conc}
Let $N\ge2$ and $0<\gamma\le1$. The function $w\mapsto\FF_N(w)^{1/N}$ is concave on $\{w\in L^1(\T):w\ge0\}$. If $w_0,w\in L^1(\T)$, $w_0>0$ almost everywhere and $w\ge0$, then
\begin{equation}\label{eq:tangent}
\FF_N(w)\,\FF_N(w_0)^{N-1}\le\FF_N(w_0^{[N-1]},w)^N,\qquad\text{in particular}\quad \FF_N(w)\le Z_\gamma(N)\Bigl(\int_\T w\dd\omega\Bigr)^N .
\end{equation}
If $\gamma<1$, equality in the first inequality holds only if $w$ is a constant multiple of $w_0$, and in the second only if $w$ is constant.
\end{corollary}
\begin{proof}
For $0\le\tau\le1$ let $w_\tau=(1-\tau)w_0+\tau w$, $h=w-w_0$, $\Phi(\tau)=\FF_N(w_\tau)$, a polynomial that is positive on $[0,1)$, and $g=\Phi^{1/N}$. For $0<\tau<1$ we have $h=kw_\tau$ with $|k|\le\max(\frac1\tau,\frac1{1-\tau})$. Since $\Phi'=N\FF_N(w_\tau^{[N-1]},h)$ and $\Phi''=N(N-1)\FF_N(w_\tau^{[N-2]},h,h)$,
\[ g''=(N-1)\,\Phi^{\frac1N-2}\bigl[\Phi\;\FF_N(w_\tau^{[N-2]},h,h)-\FF_N(w_\tau^{[N-1]},h)^2\bigr]\le0 \]
by Lemma \ref{lem:lor}. So $g$ is concave on $[0,1]$. By approximation in $L^1(\T)$ this gives the first claim. Next, $g(1)\le g(0)+g'(0)$ with $g'(0)=\Phi(0)^{\frac1N-1}\bigl[\FF_N(w_0^{[N-1]},w)-\Phi(0)\bigr]$, which is the first inequality in \eqref{eq:tangent}. For $w_0=1$ rotation invariance gives $\FF_N(1^{[N-1]},w)=Z_\gamma(N)\int w\dd\omega$. If there is equality, then $g$ is affine on $[0,1]$, $g''(\frac12)=0$, and by Lemma \ref{lem:lor} $w-w_0$ is a constant multiple of $w+w_0$. So $w$ is a multiple of $w_0$.
\end{proof}

\begin{remark}\label{rem:lor}
Lemma \ref{lem:lor} and Corollary \ref{cor:conc} hold for every $N$. The second inequality in \eqref{eq:tangent} is \eqref{eq:C2om} for $M=1$, since $m^*m=N$. So the open part of Conjecture \ref{conj} concerns the matrices $M$ that are not equivalent to $1$ under M\"obius maps. For sums of point masses the concavity is known. If $w=\sum_aw_a\delta_{x_a}$, then $\FF_N(w)$ is a constant times $\sum_{|S|=N}\det(L_S)^\gamma\prod_{a\in S}w_a$ with the positive semidefinite matrix $L=(m(x_a)^*m(x_b))_{a,b}$ and its principal submatrices $L_S$, because $\det L_S=|\Delta(x_S)|^2$. Anari, Liu, Oveis Gharan and Vinzant \cite[Thm.~1.7, Cor.~1.8]{ALOV} prove that such a polynomial is strongly log-concave for $0\le\gamma\le1$. In the terms of Br\"and\'en and Huh it is Lorentzian \cite[Props.~2.2 and 3.25]{BH20}, and the $N$-th root of a Lorentzian polynomial of degree $N$ is concave on the positive orthant \cite[Thm.~2.30, Prop.~2.33]{BH20}. For points $t_a$ on the line, Zhang \cite[Prop.~2.4]{Zha26} proves the Lorentzian property of $\sum_{|S|=N}|\Delta(t_S)|^{2\gamma}\prod_{a\in S}w_a$ for $0<\gamma\le1$ directly, from the fact that the matrix $(|t_a-t_b|^{2\gamma})$ has exactly one positive eigenvalue, and passes to densities by Riemann sums (proof of their Proposition 2.5). The circle reduces to the line by $t=\tan(x/2)$, which changes only the weights. The concavity for $w\in L^1(\T)$ follows by approximation. The proof above is an instance of the ``Bochner method'' of Shenfeld and van Handel \cite{SvH19}. We give it because it is short and yields the cases of equality, which do not follow by approximation.
\end{remark}

\subsection{Three particles}\label{sec:three}

The proof of the independent-weight estimate for $N=3$ uses a concavity property of $\int|\Delta|^{2\gamma}\prod w(x_i)\dd x$ in $w$ (Section \ref{sec:lor}), which holds for every $N$. For sums of point masses it is a result of Anari, Liu, Oveis Gharan and Vinzant \cite[Cor.~1.8]{ALOV}; see also Br\"and\'en and Huh \cite{BH20}. For points on the line, Zhang \cite{Zha26} recently gave a direct proof that these polynomials are Lorentzian and used the resulting log-concavity in the weight, for densities, in a central limit theorem for Gaussian $\beta$-ensembles with $\beta\le2$. The concavity itself is known. We give a direct proof on the circle that includes the cases of equality. The remaining steps are a normal form, an explicit trial weight and a formula for Bessel functions. The last step uses ball arithmetic \cite{Joh17}.

\begin{proposition}\label{prop:three}
Inequalities \eqref{eq:Tpp} and \eqref{eq:C2} hold for $N=3$ and every $0<\gamma\le1$. If $0<\gamma<1$ and $\nu$ is not zero almost everywhere, equality in \eqref{eq:Tpp} implies that $p$ is a Poisson kernel.
\end{proposition}
\emph{The proof is computer-assisted.} Lemmas \ref{lem:nf}, \ref{lem:trial} and \ref{lem:cross} and the final argument are proved by hand. They reduce the proposition to two inequalities for explicit functions of $(\gamma,y)$ and of $(\gamma,y,s)$, Lemma \ref{lem:cap}. These two inequalities were verified by computer with interval arithmetic. Appendix \ref{app:cap} describes the verification.

For $\gamma=1$ \eqref{eq:Tpp} is the identity \textup{(M2.4)}. From now on $0<\gamma<1$, $N=3$, $m(x)=(1,e^{ix},e^{2ix})^t$ and $Z=Z_\gamma(3)=\Gamma(1+3\gamma)/\Gamma(1+\gamma)^3$. We write $(a)_n=a(a+1)\cdots(a+n-1)$ and ${}_2F_1(a,b;c;z)=\sum_{n\ge0}\frac{(a)_n(b)_n}{(c)_n\,n!}z^n$.

\medskip
\emph{Step 1: normal form.} For $0\le t<1$ let $T_t(x)=3-t^2-2t\cos2x$. For $0\le w\in L^1(\T)$ and a positive definite Hermitian matrix $M$ let $J_w(M)=\int_\T w\,(m^*Mm)^\gamma\dd\omega$.

\begin{lemma}\label{lem:nf}
Let $0\le w\in L^1(\T)$, not zero almost everywhere.
\begin{enumerate}
\item $J_w$ attains its minimum over the positive definite Hermitian $3\times3$ matrices $M$ with $\det M=1$.
\item Let $M$ be a minimiser. There are $t\in[0,1)$ and a M\"obius map $\varphi$ of $\T$ such that, with $\tilde w=(w\circ\varphi)\,(\varphi')^{1+2\gamma}$,
\begin{gather*}
\FF_3(w)=\FF_3(\tilde w),\qquad (m^*Mm)(\varphi(x))=(1-t^2)^{-2/3}\,\varphi'(x)^2\,T_t(x),\\
J_w(M)=(1-t^2)^{-2\gamma/3}\int_\T\tilde w\,T_t^\gamma\dd\omega .
\end{gather*}
Moreover, the function $h=\tilde w\,T_t^{\gamma-1}$ satisfies
\begin{equation}\label{eq:moment}
\int_\T h\cos2x\dd\omega=t\int_\T h\dd\omega .
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $J_w$ is continuous. Let $\Lambda$ be the largest eigenvalue of $M$ and $e$ a unit eigenvector. Then $m^*Mm\ge\Lambda|e^*m|^2$. The function $e\mapsto\int w|e^*m|^{2\gamma}\dd\omega$ is continuous and positive on the unit sphere, because $e^*m$ has at most two zeros. So $J_w(M)\ge c\Lambda^\gamma$ with $c>0$, and the sets $\{\det M=1,\,J_w(M)\le R\}$ are compact.

(b) \emph{Covariance.} Let $\varphi$ be a M\"obius map, $e^{i\varphi(x)}=\zeta\frac{e^{ix}-a}{1-\overline ae^{ix}}$. Then $\varphi'(x)=\frac{1-|a|^2}{|1-\overline ae^{ix}|^2}$ and $|e^{i\varphi(x)}-e^{i\varphi(y)}|^2=\varphi'(x)\varphi'(y)|e^{ix}-e^{iy}|^2$. Each of three points occurs in two pairs, so
\[ |\Delta(\varphi(x_1),\varphi(x_2),\varphi(x_3))|=|\Delta(x_1,x_2,x_3)|\,\varphi'(x_1)\varphi'(x_2)\varphi'(x_3).\] The components of $(1-\overline ae^{ix})^2m(\varphi(x))$ are polynomials of degree $\le2$ in $e^{ix}$. So $m(\varphi(x))=\chi(x)\varphi'(x)Vm(x)$ with $|\chi|=1$ and a constant matrix $V$. Since $|\Delta(x)|=|\det(m(x_1),m(x_2),m(x_3))|$, we have $|\det V|=1$. The substitution $x_i\mapsto\varphi(x_i)$ gives
\begin{equation}\label{eq:covF}
\FF_3(w_1,w_2,w_3)=\FF_3(\tilde w_1,\tilde w_2,\tilde w_3),\qquad J_w(M)=J_{\tilde w}(\tilde M),\qquad\tilde M=V^*MV,
\end{equation}
where $\tilde w_i=(w_i\circ\varphi)(\varphi')^{1+2\gamma}$, and $(m^*Mm)(\varphi(x))=\varphi'(x)^2(m^*\tilde Mm)(x)$. As $\det\tilde M=1$, $\tilde M$ is a minimiser for $\tilde w$.

\emph{Maximal determinant.} A minimiser $M$ has the largest determinant among all $M'>0$ with $m^*M'm=m^*Mm$. Otherwise $(\det M')^{-1/3}M'$ would have the determinant one and a smaller value of $J_w$. As $\log\det$ is strictly concave, a matrix with this maximal property is determined by the function $m^*Mm$.

\emph{Choice of $\varphi$.} By the Fej\'er--Riesz theorem $m^*Mm=s_0^2|1-\overline{a_1}e^{ix}|^2|1-\overline{a_2}e^{ix}|^2$ with $a_1,a_2\in\Disc$. This is a constant multiple of $1/(p_{a_1}p_{a_2})$. Since $p_a(\varphi(x))\varphi'(x)=p_{\varphi^{-1}(a)}(x)$, $m^*\tilde Mm$ is a constant multiple of $1/(p_{\varphi^{-1}(a_1)}p_{\varphi^{-1}(a_2)})$. Choose $\varphi$ such that $\varphi^{-1}(a_1)=c_0=-\varphi^{-1}(a_2)$ with $0\le c_0<1$ (move the midpoint of $a_1,a_2$ in the hyperbolic metric to $0$ and rotate). Then $m^*\tilde Mm$ is a constant multiple of $|1-c_0^2e^{2ix}|^2$, that is, of the form $T(x)=k_1-k_2\cos2x$ with $0\le k_2<k_1$.

\emph{Form of $\tilde M$.} We have $m(x+\pi)=\operatorname{diag}(1,-1,1)m(x)$, $m(-x)=\overline{m(x)}$ and $m(-x)=e^{-2ix}Rm(x)$, where $R$ reverses the order of the components. As $T(x)=T(x+\pi)=T(-x)$, the matrices $\operatorname{diag}(1,-1,1)\tilde M\operatorname{diag}(1,-1,1)$, $\tilde M^t$ and $R\tilde MR$ represent the same function $T$ and have the same determinant as $\tilde M$. So they are all equal to $\tilde M$, and
\[ \tilde M=c_1\begin{pmatrix}1&0&-t\\0&b_1&0\\-t&0&1\end{pmatrix},\qquad T=c_1(2+b_1-2t\cos2x),\qquad c_1,b_1>0,\ 0\le t<1 .\]
For given $T$ the numbers $c_1t$ and $c_1(2+b_1)$ are fixed. Under this condition $\det\tilde M=c_1^3b_1(1-t^2)$ is stationary only for $b_1=1-t^2$. So $T=c_1T_t$, and $1=\det\tilde M=c_1^3(1-t^2)^2$.

\emph{Stationarity.} For Hermitian $H$ and small real $\eps$ we have $J_{\tilde w}(\tilde M+\eps H)\ge\det(\tilde M+\eps H)^{\gamma/3}J_{\tilde w}(\tilde M)$ with equality for $\eps=0$. As $T>0$, we may differentiate: $\int\tilde w\,T^{\gamma-1}m^*Hm\dd\omega=\frac13\tr(\tilde M^{-1}H)J_{\tilde w}(\tilde M)$. So the matrix $\int\tilde w\,T^{\gamma-1}mm^*\dd\omega$ is a multiple of
\[ \tilde M^{-1}=\frac1{c_1(1-t^2)}\begin{pmatrix}1&0&t\\0&1&0\\t&0&1\end{pmatrix}.\]
Compare the entries $(3,1)$ and $(1,1)$ and take real parts to get \eqref{eq:moment}.
\end{proof}

In the situation of the lemma let $\bar h=\int_\T h\dd\omega>0$. By \eqref{eq:moment}, $\int\tilde w\,T_t^\gamma\dd\omega=\int h\,T_t\dd\omega=(3-t^2-2t^2)\bar h=3(1-t^2)\bar h$. So \eqref{eq:C2om} for $w$ and its minimiser $M$ reads
\begin{equation}\label{eq:goal}
\FF_3(\tilde w)\le Z\,3^{3-3\gamma}(1-t^2)^{3-2\gamma}\,\bar h^3 .
\end{equation}
For $t=0$ we have $h=3^{\gamma-1}\tilde w$, and \eqref{eq:goal} is the second inequality in \eqref{eq:tangent}. For $t>0$ we use the first inequality in \eqref{eq:tangent} with a suitable weight $w_0$.

\medskip
\emph{Step 2: the trial weight.} Let $0<c<1$ and
\begin{equation}\label{eq:CS}
C=\frac{1+c^2}{1-c^2},\qquad S=\frac{2c}{1-c^2},\qquad y=\frac{S^2}{C^2}\in(0,1).
\end{equation}
Then $C^2-S^2=1$, $C^2=\frac1{1-y}$ and $S^2=\frac y{1-y}$.
For $x\in\T$ let
\begin{equation}\label{eq:qQ}
q_\pm=\frac1{2\pi p_{\pm c}(x)}=C\mp S\cos x,\qquad Q=q_+q_-=1+S^2\sin^2x,\qquad s=1-\frac1Q\in[0,y].
\end{equation}
The trial weight is $w_0=W_++W_-$, $W_\pm=(2\pi p_{\pm c})^{1+2\gamma}=q_\pm^{-1-2\gamma}$. For $0\le s\le y<1$ let
\begin{align}
E_1(y,s)&=\tfrac12\bigl(\sqrt{1-s}-\sqrt{y-s}\bigr)^{2\gamma}+\tfrac12\bigl(\sqrt{1-s}+\sqrt{y-s}\bigr)^{2\gamma},\label{eq:E1}\\
E_2(y,s)&=\sum_{n\ge0}\frac{(-\gamma)_n^2\,(3\gamma+1)_n}{(\frac12)_n\,(\gamma+1)_n\,n!}\,s^n\,{}_2F_1(-2\gamma,n-\gamma;n+\gamma+1;y),\label{eq:E2}
\end{align}
$E=E_1+E_2$ and $\mathcal J(y)={}_2F_1(-2\gamma,-2\gamma;1;y)$.

\begin{lemma}\label{lem:trial}
With $s=s(x)$ as in \eqref{eq:qQ},
\begin{gather*}
\iint_{\T^2}|\Delta(x,x_2,x_3)|^{2\gamma}w_0(x_2)w_0(x_3)\dd\omega(x_2)\dd\omega(x_3)=2Z\,(C^2Q)^\gamma E(y,s),\\
\FF_3(w_0)=Z\bigl(2+6(1-y)^{-2\gamma}\mathcal J(y)\bigr).
\end{gather*}
\end{lemma}
\begin{proof}
Let $\psi$ be a M\"obius map with $\psi'=2\pi p_c$. For $w_2=w_3=1$ and all $w_1$, \eqref{eq:covF} with $\varphi=\psi$ gives
\[ \iint|\Delta(x,x_2,x_3)|^{2\gamma}W_+(x_2)W_+(x_3)\dd\omega\dd\omega=Z\,\psi'(x)^{-2\gamma}=Zq_+^{2\gamma},\]
and $\FF_3(W_+)=Z$. The same holds for $W_-$ and $q_-$. By \eqref{eq:CS} and \eqref{eq:qQ} $C^2Q(1-s)=C^2$ and $C^2Q(y-s)=C^2-Q=S^2\cos^2x$, so $q_+^{2\gamma}+q_-^{2\gamma}=2(C^2Q)^\gamma E_1(y,s)$. The mixed terms are twice
\begin{equation}\label{eq:cross}
\iint|\Delta(x,x_2,x_3)|^{2\gamma}W_+(x_2)W_-(x_3)\dd\omega\dd\omega=Z\,(C^2Q)^\gamma E_2(y,s),
\end{equation}
which is Lemma \ref{lem:cross} below. This proves the first formula. By symmetry $\FF_3(w_0)=2Z+6\FF_3(W_+,W_+,W_-)$ and $\FF_3(W_+,W_+,W_-)=Z\int(p_c/p_{-c})^{-2\gamma}\,2\pi p_{-c}\dd\omega$. The M\"obius map $e^{i\psi}=\frac{e^{ix}+c}{1+ce^{ix}}$ has $\psi'=2\pi p_{-c}$, and $p_c=(p_d\circ\psi)\psi'$ with $d=\frac{2c}{1+c^2}=\sqrt y$. So the last integral is
\[ \int_\T(2\pi p_d)^{-2\gamma}\dd\omega=(1-y)^{-2\gamma}\int_\T|1-de^{ix}|^{4\gamma}\dd\omega=(1-y)^{-2\gamma}\sum_{n\ge0}\Bigl(\frac{(-2\gamma)_n}{n!}\Bigr)^2y^n .\qedhere\]
\end{proof}

\emph{Step 3: the cross term.}
\begin{lemma}\label{lem:cross}
Formula \eqref{eq:cross} holds for every $x\in\T$.
\end{lemma}
\begin{proof}
\emph{(i) A one-dimensional random variable.} For fixed $x$ write $x_2=x+\theta$, $u=\cot\frac\theta2$, and $x_3=x+\theta'$, $u'=\cot\frac{\theta'}2$. Then $\mathrm d\omega(x_2)=\frac{\mathrm du}{\pi(1+u^2)}$, $|1-e^{i\theta}|=2(1+u^2)^{-1/2}$ and $|e^{i\theta}-e^{i\theta'}|=2|u-u'|(1+u^2)^{-1/2}(1+u'^2)^{-1/2}$, so
\[ |\Delta(x,x_2,x_3)|^{2\gamma}=8^{2\gamma}(1+u^2)^{-2\gamma}(1+u'^2)^{-2\gamma}|u-u'|^{2\gamma}.\]
From $\cos\theta=\frac{u^2-1}{u^2+1}$, $\sin\theta=\frac{2u}{u^2+1}$ and $q_+q_--S^2\sin^2x=1$ we get, with $q_\pm=q_\pm(x)$,
\[ q_+(x_2)=\frac{q_+u^2+2S\sin x\,u+q_-}{1+u^2}=\frac{1+V^2}{q_+(1+u^2)},\qquad V=q_+u+S\sin x,\]
and in the same way $q_-(x_3)=\frac{1+V'^2}{q_-(1+u'^2)}$ with $V'=q_-u'-S\sin x$. Hence $u-u'=\frac{q_-V-q_+V'-D}Q$ with $D=2CS\sin x$, and since $\mathrm du=\mathrm dV/q_+$ and $q_+q_-=Q$, the left side of \eqref{eq:cross} equals
\[ \frac{8^{2\gamma}}{\pi^2}\iint_{\R^2}|q_-V-q_+V'-D|^{2\gamma}(1+V^2)^{-1-2\gamma}(1+V'^2)^{-1-2\gamma}\dd V\dd V'.\]
For $c=0$ we have $W_\pm=1$, $q_\pm=1$, $D=0$, and the left side is $Z$. So, if $V,V'$ denote independent random variables with density proportional to $(1+v^2)^{-1-2\gamma}$, which is even, the claim is
\begin{equation}\label{eq:EV}
\frac{\E|q_+V+q_-V'+D|^{2\gamma}}{\E|V+V'|^{2\gamma}}=(C^2Q)^\gamma E_2(y,s).
\end{equation}
Note that
\begin{equation}\label{eq:quad}
(q_++q_-)^2=4C^2,\qquad q_+q_-=Q,\qquad D^2=4C^2(Q-1).
\end{equation}

\emph{(ii) A Bessel integral.} Fix $\nu>\frac12$ and let now $V,V'$ be independent with density proportional to $(1+v^2)^{-\nu-\frac12}$; we need $\nu=2\gamma+\frac12$. (In this proof $\nu$ is a number, not a weight.) Let $K_\nu$ be the modified Bessel function. By Basset's formula $\E e^{i\tau V}=\kappa_\nu\tau^\nu K_\nu(\tau)$ for $\tau>0$, $\kappa_\nu=2^{1-\nu}/\Gamma(\nu)$. Let $X=q_+V+q_-V'+D$ and let first $-1<a<0$. For $\eps>0$ and $X\ne0$, $\int_0^\infty e^{-\eps\tau}\cos(\tau X)\,\tau^{-a-1}\dd\tau=\Gamma(-a)\re(\eps-iX)^a$. This is bounded by $\Gamma(-a)|X|^a$ and tends to $\Gamma(-a)\cos(\frac{\pi a}2)|X|^a$ as $\eps\to0$. $X$ has a bounded density, so $\E|X|^a<\infty$, and $\E\cos(\tau X)$ decays exponentially. Take expectations and let $\eps\to0$:
\begin{equation}\label{eq:bes}
\Gamma(-a)\cos\bigl(\tfrac{\pi a}2\bigr)\,\E|X|^a=\kappa_\nu^2\,Q^\nu\int_0^\infty\tau^{2\nu-a-1}\cos(\tau D)\,K_\nu(q_+\tau)K_\nu(q_-\tau)\dd\tau .
\end{equation}

\emph{(iii) Three integrals.} \emph{First}, for $Y,Y'>0$
\[ K_\nu(Y)K_\nu(Y')=\frac12\int_\R e^{\nu r}K_0\bigl(\sqrt{Y^2+Y'^2+2YY'\cosh r}\bigr)\dd r .\]
To see this, insert $K_\nu(Y)=\frac12\int_\R e^{-Y\cosh\alpha+\nu\alpha}\dd\alpha$ twice, with the variables $\alpha$ and $r-\alpha$, and use that $Y\cosh\alpha+Y'\cosh(r-\alpha)=R\cosh(\alpha-\alpha_0)$ with $R^2=Y^2+Y'^2+2YY'\cosh r$. \emph{Second}, for $\mu>0$, $R>0$ and real $D$
\begin{equation}\label{eq:K0}
\int_0^\infty\tau^{2\mu-1}\cos(\tau D)K_0(\tau R)\dd\tau=2^{2\mu-2}\Gamma(\mu)^2R^{-2\mu}\,{}_2F_1\Bigl(\mu,\mu;\tfrac12;-\tfrac{D^2}{R^2}\Bigr).
\end{equation}
For $|D|<R$ expand the cosine and use $\int_0^\infty\tau^{\lambda-1}K_0(\tau)\dd\tau=2^{\lambda-2}\Gamma(\frac\lambda2)^2$; for other $D$ both sides are analytic in $D$ near the real axis. \emph{Third}, for $k>\nu$ and $S\ge0$
\begin{equation}\label{eq:Ik}
\int_\R\frac{\cosh(\nu r)\dd r}{(\cosh^2\frac r2+S^2)^k}=4^k\,\frac{\Gamma(k+\nu)\Gamma(k-\nu)}{\Gamma(2k)}\;{}_2F_1\bigl(k+\nu,k-\nu;k+\tfrac12;-S^2\bigr).
\end{equation}
For $S=0$ this is the classical integral $\int_\R\cosh(2\nu r)(\cosh r)^{-2k}\dd r=2^{2k-1}\Gamma(k+\nu)\Gamma(k-\nu)/\Gamma(2k)$. For $S<1$ expand in powers of $S^2$ and use $\Gamma(2k+2j)=\Gamma(2k)4^j(k)_j(k+\frac12)_j$; for larger $S$ both sides are analytic in $S^2$ near $[0,\infty)$.

\emph{(iv) Evaluation.} Let $\mu=\nu-\frac a2>\nu$. Apply the first integral with $Y=q_+\tau$, $Y'=q_-\tau$. By \eqref{eq:quad} the argument of $K_0$ is $\tau R_r$ with $R_r^2=4C^2+4Q\sinh^2\frac r2$. Then use \eqref{eq:K0} with $R=R_r$ (the double integral converges absolutely, because $R_r^{-2\mu}$ decays like $e^{-\mu|r|}$) and Pfaff's transformation ${}_2F_1(\mu,\mu;\frac12;z)=(1-z)^{-\mu}{}_2F_1(\mu,\frac12-\mu;\frac12;\frac z{z-1})$ with $z=-D^2/R_r^2$. By \eqref{eq:quad} $R_r^2+D^2=4Q(C^2+\sinh^2\frac r2)=4Q(\cosh^2\frac r2+S^2)$ and $\frac{D^2}{R_r^2+D^2}=\frac{C^2s}{\cosh^2\frac r2+S^2}\le s<1$. So, with factors $\mathrm{const}$ that depend only on $\nu$ and $a$,
\[ \E|X|^a=\mathrm{const}\;Q^{\nu-\mu}\int_\R\cosh(\nu r)\sum_{n\ge0}\frac{(\mu)_n(\frac12-\mu)_n}{(\frac12)_n\,n!}\,\frac{(C^2s)^n}{(\cosh^2\frac r2+S^2)^{\mu+n}}\dd r .\]
By \eqref{eq:Ik} with $k=\mu+n$ and $\Gamma(2\mu+2n)=\Gamma(2\mu)4^n(\mu)_n(\mu+\frac12)_n$,
\begin{multline*}
\E|X|^a=\mathrm{const}\;Q^{a/2}\sum_{n\ge0}\frac{(\frac12-\mu)_n(\mu+\nu)_n(\mu-\nu)_n}{(\frac12)_n(\mu+\frac12)_n\,n!}\,(C^2s)^n\\
\times{}_2F_1\bigl(\mu+\nu+n,\mu-\nu+n;\mu+\tfrac12+n;-S^2\bigr).
\end{multline*}
By Pfaff's transformation the last factor is $(C^2)^{\nu-\mu-n}\,{}_2F_1(\frac12-\nu,\mu-\nu+n;\mu+\frac12+n;y)$, since $1+S^2=C^2$ and $\frac{S^2}{C^2}=y$. For $c=0$ we have $X=V+V'$, $Q=C=1$ and $s=y=0$, and the sum is $1$. This determines the constant:
\begin{equation}\label{eq:Xa}
\begin{split}
\E|q_+V+q_-V'+D|^a={}&\E|V+V'|^a\,(C^2Q)^{a/2}\sum_{n\ge0}\frac{(\frac12-\mu)_n(\mu+\nu)_n(\mu-\nu)_n}{(\frac12)_n(\mu+\frac12)_n\,n!}\,s^n\\
&\times{}_2F_1\bigl(\tfrac12-\nu,\mu-\nu+n;\mu+\tfrac12+n;y\bigr).
\end{split}
\end{equation}

\emph{(v) Continuation in $a$.} The variables $X$ and $V+V'$ have bounded densities that are $O(|v|^{-2\nu-1})$ as $|v|\to\infty$. So the two expectations in \eqref{eq:Xa} are analytic in $a$ for $-1<\re a<2\nu$. In this strip $\re\mu>0$, so no denominator in the series vanishes. For large $n$ the quotients $\frac{\mu-\nu+n+j}{\mu+\frac12+n+j}$, $j\ge0$, have modulus at most one, so the hypergeometric functions in \eqref{eq:Xa} are bounded uniformly in $n$, locally uniformly in $a$. The coefficients grow at most like a power of $n$, and $s\le y<1$. So the right side is analytic too, and \eqref{eq:Xa} holds in the strip. For $\nu=2\gamma+\frac12$ and $a=2\gamma<2\nu$ we have $\mu=\gamma+\frac12$, $\frac12-\mu=\mu-\nu=-\gamma$, $\mu+\nu=3\gamma+1$, $\mu+\frac12=\gamma+1$ and $\frac12-\nu=-2\gamma$. This is \eqref{eq:EV}.
\end{proof}

\emph{Step 4: the inequality in two variables.} For $0<y<1$ let
\begin{equation}\label{eq:sstar}
\begin{gathered}
s_*=\frac y{2(1+\gamma y)},\qquad l=1-4\gamma+4\gamma(1-\gamma)y,\\
L(s)=3-(1-4\gamma)y-ls,\qquad f(s)=L(s)^{1-\gamma}E(y,s),
\end{gathered}
\end{equation}
\begin{equation}\label{eq:G}
G(\gamma,y)=2\log\frac{(1-y)^{2\gamma}+3\mathcal J(y)}4-3\log\frac{E(y,s_*)}2-\gamma\log\frac{(1+\gamma y)^2}{(1-s_*)(1+2\gamma y)} .
\end{equation}

\begin{lemma}[computer-assisted]\label{lem:cap}
$L>0$ on $[0,y]$ for all $0<\gamma<1$, $0<y<1$. There are numbers $\gamma_0,\gamma_1,y_0$ with $|\gamma_0-0.1|,|\gamma_1-0.55|,|y_0-0.3|<10^{-15}$ such that, with $\mathcal R=[\gamma_0,\gamma_1]\times(0,y_0]$:
\begin{enumerate}[label=\textup{(\Alph*)}]
\item $G(\gamma,y)>0$ for all $0<\gamma<1$, $0<y<1$, and $G(\gamma,y)\ge0.08\,\gamma(1-\gamma)y^2$ for $(\gamma,y)\in\mathcal R$.
\item $f''(s)\le0$ for $0\le s\le y$ if $(\gamma,y)\notin\mathcal R$, and $f''(s)\le0.1\,\gamma(1-\gamma)L(s)^{1-\gamma}$ for $0\le s\le y$ if $(\gamma,y)\in\mathcal R$.
\end{enumerate}
\end{lemma}
The statement on $L$ is proved by hand in Appendix \ref{app:cap}. Statements (A) and (B) were verified by computer, after some reductions by hand which are given there.

\begin{proof}[Proof of Proposition \ref{prop:three}, assuming Lemma \ref{lem:cap}]
\emph{Inequality \eqref{eq:goal} for $0<t<1$, with strict inequality.} Let $\kappa=1+2\gamma$. The map $y\mapsto\frac{\kappa S^2}{2+\kappa S^2}$ with $S^2=\frac y{1-y}$ is an increasing bijection of $(0,1)$. Let $y$ be such that $t=\frac{\kappa S^2}{2+\kappa S^2}$, and let $c$ be the parameter that belongs to $y$ by \eqref{eq:CS}. By \eqref{eq:qQ} $\cos2x=1-\frac2{S^2}(Q-1)$. So $T_t$ is an affine function of $Q$. With $3-2t-t^2=(3+t)(1-t)$ and $\frac1Q=1-s$ one finds
\begin{equation}\label{eq:TQL}
\begin{split}
T_t&=\frac4{(2+\kappa S^2)^2}\bigl[(3-2\kappa)+\kappa(2-\kappa)S^2+\kappa(2+\kappa S^2)Q\bigr]=k_0\,Q\,L(s),\\
k_0&=\frac4{(2+\kappa S^2)^2(1-y)} .
\end{split}
\end{equation}
Since $\tilde w=h\,T_t^{1-\gamma}$, Lemma \ref{lem:trial} gives
\begin{equation}\label{eq:F00w}
\FF_3(w_0,w_0,\tilde w)=2ZC^{2\gamma}k_0^{1-\gamma}\int_\T h\,Q\,f(s)\dd\omega .
\end{equation}
By \eqref{eq:moment} the mean of $\cos2x$ with respect to $\frac h{\bar h}\dd\omega$ is $t$. So the mean of $Q=1+\frac{S^2}2(1-\cos2x)$ is
\[ Q_t:=1+\frac{S^2}2(1-t)=1+\frac{S^2}{2+\kappa S^2}=\frac1{1-s_*}.\]
Let $\pi$ be the probability measure $\frac{hQ}{\bar hQ_t}\dd\omega$. The mean of $s=1-\frac1Q$ with respect to $\pi$ is $1-\frac1{Q_t}=s_*$, and as $0\le s\le y$, the variance is at most $s_*(y-s_*)\le\frac{y^2}4$. Let $\eps=\sup_{[0,y]}\max(f'',0)$. Taylor's formula at $s_*$ gives $\int f(s)\dd\pi\le f(s_*)+\frac{\eps y^2}8$. By \eqref{eq:tangent}, Lemma \ref{lem:trial} and \eqref{eq:F00w}
\begin{equation}\label{eq:chain}
\FF_3(\tilde w)\le\frac{\FF_3(w_0,w_0,\tilde w)^3}{\FF_3(w_0)^2}\le\frac{8Z\,C^{6\gamma}k_0^{3-3\gamma}\,\bar h^3Q_t^3f(s_*)^3}{\bigl(2+6(1-y)^{-2\gamma}\mathcal J(y)\bigr)^2}\Bigl(1+\frac{\eps y^2}{8f(s_*)}\Bigr)^3 .
\end{equation}
We compare this with the right side of \eqref{eq:goal}. At a point with $\cos2x=t$ \eqref{eq:TQL} reads $k_0Q_tL(s_*)=3-t^2-2t^2=3(1-t^2)$, so $k_0^{1-\gamma}Q_tf(s_*)=(3(1-t^2))^{1-\gamma}Q_t^\gamma E(y,s_*)$. With $P=2-(1-2\gamma)y$ we have $t=\frac{(1+2\gamma)y}P$, $1-t^2=\frac{4(1-y)(1+2\gamma y)}{P^2}$, $Q_t=\frac{2(1+\gamma y)}P$ and $C^2=\frac1{1-y}$. Therefore the right side of \eqref{eq:chain}, divided by the right side of \eqref{eq:goal}, is
\begin{gather*}
\frac{2\,C^{-2\gamma}(1-t^2)^{-\gamma}Q_t^{3\gamma}E(y,s_*)^3}{\bigl((1-y)^{2\gamma}+3\mathcal J(y)\bigr)^2}\Bigl(1+\frac{\eps y^2}{8f(s_*)}\Bigr)^3=e^{-G(\gamma,y)}\Bigl(1+\frac{\eps y^2}{8f(s_*)}\Bigr)^3,\\
\text{because}\quad C^{-2\gamma}(1-t^2)^{-\gamma}Q_t^{2\gamma}=\Bigl(\frac{(1+\gamma y)^2}{1+2\gamma y}\Bigr)^\gamma,\qquad Q_t^\gamma=(1-s_*)^{-\gamma}.
\end{gather*}
It remains to show
\begin{equation}\label{eq:AB}
3\log\Bigl(1+\frac{\eps y^2}{8f(s_*)}\Bigr)<G(\gamma,y).
\end{equation}
If $(\gamma,y)\notin\mathcal R$, then $\eps=0$ by (B) and \eqref{eq:AB} follows from (A). Let $(\gamma,y)\in\mathcal R$. Then $2.6<L<3.7$ on $[0,y]$: $L$ is affine in $s$, and $L(0)=3-(1-4\gamma)y$, $L(y)=3-2(1-4\gamma)y-4\gamma(1-\gamma)y^2$ are increasing in $\gamma$. Also $E(y,s_*)\ge E_1(y,s_*)\ge(1-y)^\gamma>0.82$, because $E_2\ge0$ by \eqref{eq:cross} and the two bases in \eqref{eq:E1} have the product $1-y$. So the left side of \eqref{eq:AB} is at most
\[ \frac{3\eps y^2}{8f(s_*)}\le\frac38\cdot0.1\cdot\frac{3.7}{2.6}\cdot\frac1{0.82}\,\gamma(1-\gamma)y^2<0.07\,\gamma(1-\gamma)y^2<G(\gamma,y).\]

\emph{The inequalities.} So \eqref{eq:goal} holds for all $0\le t<1$. By Lemma \ref{lem:nf} \eqref{eq:C2om} holds for every $w$ and the minimiser of $J_w$, hence for every $M$ with $\det M=1$. This is \eqref{eq:C2}, and \eqref{eq:Tpp} follows by Proposition \ref{prop:C2}.

\emph{Equality.} Let there be equality in \eqref{eq:Tpp}, $\nu\ne0$, and let $w=\nu^\gamma p^{1-\gamma}$ and $M$ be as in the first part of the proof of Proposition \ref{prop:C2}. Then there is equality in \eqref{eq:C2} for $w$ and $M$, and in H\"older's inequality, so $\nu\,m^*Mm$ is a constant multiple of $p$. As \eqref{eq:C2} holds for all matrices, $M$ minimises $J_w$. Take $t$, $\varphi$ and $\tilde w$ from Lemma \ref{lem:nf}(b). Since \eqref{eq:goal} is strict for $t>0$, we have $t=0$, and $\tilde w$ is constant by Corollary \ref{cor:conc}. Let $\psi=\varphi^{-1}$. Then $\varphi'\circ\psi=1/\psi'$, so $w$ is a constant multiple of $(\psi')^{1+2\gamma}$ and $m^*Mm=3(\psi')^{-2}$. Therefore $w=\nu^\gamma p^{1-\gamma}$ is a constant multiple of $p\,(m^*Mm)^{-\gamma}$, that is, of $p\,(\psi')^{2\gamma}$. So $p$ is a constant multiple of $\psi'$, which is a Poisson kernel times $2\pi$.
\end{proof}

\begin{remark}\label{rem:three}
For $\gamma=1$ the weight $w_0$ with the above $c$ gives equality in \eqref{eq:chain}, since $G(1,y)=0$ and $f$ is then affine. For $N\ge4$ Corollary \ref{cor:conc} is still available, and there is an analogue of Lemma \ref{lem:nf}(a), but we have no normal form with one parameter and no closed formulas for the mixed terms of a trial weight.
\end{remark}

\subsection{A second argument in the special cases}
For $\beta=1$ or $N\le3$, the inequality in Theorem~\textup{M3} also follows from Propositions \ref{prop:half}, \ref{prop:two}, \ref{prop:three} and \ref{prop:impl}. For $N=1$ it reads $\gamma(\Ent(\rho)-D(\rho)+\log2\pi)\ge0$, and Theorem \textup{M1}(b) gives the equality cases. For $N=2$ and $N=3$ they follow from Proposition \ref{prop:impl}, from Proposition \ref{prop:two} respectively \ref{prop:three}, and from Lemma \ref{lem:back}. The equality cases on $\R$ follow from those on $\T$ by transfer, since the maps in the statement are exactly the compositions of the inverse Cayley map with M\"obius maps of $\T$.

It remains to treat equality for $\beta=1$, $N\ge2$, $\X=\T$. The following argument covers all these $N$ and does not use a computer. By Lemma \ref{lem:back} we have to show that $p=\rho/N$ is a Poisson kernel. By Proposition \ref{prop:impl} there is equality in \eqref{eq:Tpp} for $\nu=e^{2U^\rho}$ and $p$. We use the notation of the proof of Proposition \ref{prop:half}. Here $a$ is finite and positive almost everywhere. Equality in \eqref{eq:amgm} for almost every point of $O_{2N}$, together with the symmetry of $R$, means
\begin{equation}\label{eq:thetaeq}
\Theta(u)=\Theta(u')\qquad\text{for almost every }(u,u')\in R .
\end{equation}
\emph{$\Theta$ is constant almost everywhere on $O_N$.} Every $u^0\in O_N$ has a partner $u'^0$ with $(u^0,u'^0)$ in the interior of $R$, hence there are neighbourhoods $A\ni u^0$ and $A'$ with $A\times A'\subset R$. By Fubini's theorem there is $u'\in A'$ with $\Theta(u)=\Theta(u')$ for almost every $u\in A$. So $\Theta$ is locally constant, up to null sets, on the connected set $O_N$.

\emph{Two-point form.} We have $\Theta(v)=\prod_{i<j}q(v_i,v_j)\prod_ia(v_i)$ with $q(v,w)=|e^{iTv}-e^{iTw}|/|e^{iv}-e^{iw}|$. For $N\ge3$ fix $v_3,\dots,v_N$ outside a null set and put $A(v)=a(v)\prod_{k\ge3}q(v,v_k)$. For $N=2$ put $A=a$. Then for some constant $c>0$
\[ |e^{iTv}-e^{iTw}|\,A(v)A(w)=c\,|e^{iv}-e^{iw}|\qquad\text{for almost every }(v,w).\]
Hence $T$ preserves the modulus of the cross ratio $\frac{|e^{iv_1}-e^{iv_2}||e^{iv_3}-e^{iv_4}|}{|e^{iv_1}-e^{iv_4}||e^{iv_2}-e^{iv_3}|}$ of almost every quadruple, for every order of the four points.

\emph{$T$ is a M\"obius map.} Choose $v_1<v_2<v_3$ such that this holds for almost every fourth point $v_4=v$. As $T$ is increasing, there is a M\"obius map $M$ of $\T$ with $M(v_i)=T(v_i)$, $i=1,2,3$. The map $T'=M^{-1}\circ T$ preserves the cyclic order, fixes $v_1,v_2,v_3$ and preserves the moduli of cross ratios. Use a coordinate on $\R\cup\{\infty\}$ in which $v_1,v_2,v_3$ are $0,\infty,1$. The cross ratio condition says that the coordinates of $T'v$ and $v$ have the same absolute value. The order condition says that they have the same sign. So $T'v=v$, and $T=M$ almost everywhere. Then $p\dd x$ is the image of $\frac{\mathrm dv}{2\pi}$ under $M$, a Poisson kernel. \qed

\subsection{An interpolation estimate}
The sharp constant in \textup{(M1.6)} is known. The next theorem quantifies the loss from using only the three exponents $\gamma=0,\tfrac12,1$.

\begin{theorem}[Interpolation for independent weights]\label{thm:almost}
Let $0<\beta<2$, $\gamma=\beta/2$, $N\ge1$, and let $\ell_N$ be the continuous function on $[0,1]$ that is linear on $[0,\frac12]$ and on $[\frac12,1]$ with $\ell_N(0)=0$, $\ell_N(\frac12)=\log\bigl[\Gamma(1+\frac N2)/\Gamma(\frac32)^N\bigr]$, $\ell_N(1)=\log N!$. For all inputs in Conjecture~\ref{conj}, inequality \eqref{eq:hypA} holds with $A=e^{\ell_N(\gamma)}$. Equivalently, \eqref{eq:C2} holds with $Z_\gamma(N)$ replaced by $e^{\ell_N(\gamma)}$.

Consequently \textup{(M1.6)} holds with $c_N(\beta)$ replaced by
\[ \bar c_N(\beta)=\gamma N\log2\pi+\ell_N(\gamma)+(1-\gamma)N\log N .\]
Moreover $0\le\bar c_N(\beta)-c_N(\beta)\le N\Lambda(\gamma)$ for every $N$, where $\Lambda=f_1-f$, $f(\gamma)=\gamma\log\gamma-\gamma-\log\Gamma(1+\gamma)$, $f(0)=0$, and $f_1$ is the function linear on $[0,\frac12]$ and on $[\frac12,1]$ that agrees with $f$ at $0,\frac12,1$. Numerically $\max_{[0,1/2]}\Lambda=0.1484$ and $\max_{[1/2,1]}\Lambda=0.0187$ (rounded up).
\end{theorem}

\begin{proof}
For $\nu=0$ the assertion is immediate. Let $\nu$, $p$ be as in \eqref{eq:hypA} with $0<D_N(\nu)<\infty$, let $X=(x_1,\dots,x_N)$ have the density $\prod p(x_i)$, and $Y=|\Delta(X)|^2\prod_i\nu(x_i)/p(x_i)$. The left side of \eqref{eq:hypA} is $\E Y^\gamma$. By H\"older's inequality $\E Y^\gamma\le(\E Y^{1/2})^{2\gamma}$ for $\gamma\le\frac12$ and $\E Y^\gamma\le(\E Y^{1/2})^{2-2\gamma}(\E Y)^{2\gamma-1}$ for $\frac12\le\gamma\le1$. Insert Proposition \ref{prop:half} and \textup{(M2.4)}, that is, $\E Y^{1/2}\le(2\pi)^{N/2}Z_{1/2}(N)D_N(\nu)^{1/2}$ and $\E Y\le(2\pi)^NN!\,D_N(\nu)$. The result is \eqref{eq:hypA} with $A=e^{\ell_N(\gamma)}$. Both directions of Proposition~\ref{prop:C2} apply with the same replacement of the constant. Proposition~\ref{prop:impl} gives the inequality.

\emph{The loss.} By \textup{(M1.4)}, $\gamma\mapsto\log Z_\gamma(N)$ is convex, and $\ell_N$ is its piecewise linear interpolation. So $\bar c_N-c_N=\ell_N(\gamma)-\log Z_\gamma(N)\ge0$. Let $q(x)=\log\Gamma(1+x)-x\log x+x$, $q(0)=0$. This function is continuous on $[0,\infty)$ and concave, since $(\log\Gamma)''(1+x)=\sum_{n\ge1}(n+x)^{-2}<\int_0^\infty(t+x)^{-2}\dd t=\frac1x$. We have
\[ \log Z_\gamma(N)=Nf(\gamma)+\gamma N\log N+q(\gamma N).\]
Take the piecewise linear interpolation of both sides and subtract. The linear term drops out and the interpolation of the concave function $q(\gamma N)$ is at most $q(\gamma N)$. So $\ell_N(\gamma)-\log Z_\gamma(N)\le N(f_1-f)(\gamma)$. As $f''(\gamma)=\frac1\gamma-(\log\Gamma)''(1+\gamma)>0$, $\Lambda$ is concave on $[0,\frac12]$ and on $[\frac12,1]$ and has one maximum on each interval. The two maxima were computed numerically from the explicit formula, without interval arithmetic. They are $0.14834\ldots$ at $\gamma\approx0.168$ and $0.01861\ldots$ at $\gamma\approx0.727$. \end{proof}

\subsection{First order at \texorpdfstring{$\gamma=0$}{gamma = 0}}\label{sec:first}

\begin{theorem}\label{thm:first}
Let $N\ge2$, let $\nu\ge0$ be an integrable function on $\T$, not zero almost everywhere, and let $p$ be a probability density on $\T$ with $\int p\log_+p\dd x<\infty$. Then
\begin{equation}\label{eq:first}
N\int_\T p\log\frac\nu p\dd x-N(N-1)D(p)\ \le\ \log D_N(\nu)+N\log2\pi .
\end{equation}
Equality holds if and only if $p$ is a Poisson kernel and $\nu=C\,p^N$ with a constant $C>0$.
\end{theorem}

Both sides of \eqref{eq:Tpp} are equal to $1$ at $\gamma=0$ (for $\nu>0$), and \eqref{eq:first} compares the derivatives of their logarithms. For fixed $\nu,p$, bounded above and below and not a case of equality, it follows that \eqref{eq:Tpp} is true for small $\gamma$, with a threshold that may depend on $\nu,p$ (Corollary \ref{cor:first}).

\begin{proof}[Proof of Theorem \ref{thm:first}]
Put $J=\int p\log\frac\nu p\dd x$. Since $p\log_+\frac\nu p\le\nu$, $J\in[-\infty,\infty)$, and we may assume $J>-\infty$. By Lemma \textup{M2.1} $D(p)$ is finite.

\emph{Step 1 (Jensen).} Let $m(x)=(1,e^{ix},\dots,e^{i(N-1)x})^t$, $T_\nu=\frac1{2\pi}\int\nu\,mm^*\dd x$, $M=T_\nu^{-1}$ and $K=m^*Mm>0$. Then $\det M=1/D_N(\nu)$ and $\int\nu K\dd x=2\pi\tr(MT_\nu)=2\pi N$. By Jensen's inequality
\begin{equation}\label{eq:f1}
J+\int p\log K\dd x=\int p\log\frac{\nu K}p\dd x\le\log(2\pi N).
\end{equation}
So \eqref{eq:first} follows from
\begin{equation}\label{eq:f2}
\log\det M\le N\int p\log K\dd x-N\log N+N(N-1)D(p).
\end{equation}

\emph{Step 2 (the worst $p$).} $K$ is a positive trigonometric polynomial of degree at most $N-1$. By the Fej\'er--Riesz theorem $K=s_0^2\prod_{j=1}^{N-1}|1-\overline{a_j}e^{ix}|^2$ with $s_0>0$ and $a_j\in\Disc$, where some $a_j$ may be $0$. Let $\kappa=\frac1{N-1}\sum_{j=1}^{N-1}p_{a_j}$, a probability density. By \textup{(M2.7)} $\log K=2\log s_0-2(N-1)U^\kappa$, so the right side of \eqref{eq:f2} is
\begin{multline}\label{eq:f3}
2N\log s_0-N\log N+N(N-1)\Bigl[D(p)-2\int pU^\kappa\dd x\Bigr]\\
=2N\log s_0-N\log N+N(N-1)\bigl[D(p-\kappa)-D(\kappa)\bigr].
\end{multline}
Here $D(p-\kappa)\ge0$, with equality only for $p=\kappa$, by \textup{(M2.1)}, which holds for differences too. So it suffices to show
\begin{equation}\label{eq:f4}
\log\det M\le2N\log s_0-N\log N-N(N-1)D(\kappa).
\end{equation}

\emph{Step 3 (Hadamard at the level sets of a Blaschke product).} Let $b\in\Disc$, $a_0=b$, $\varrho=\sum_{j=0}^{N-1}p_{a_j}=p_b+(N-1)\kappa$, a basic density of mass $N$, and let $B=P/Q$, $P(z)=\prod_{j=0}^{N-1}(z-a_j)$, $Q(z)=\prod_{j=0}^{N-1}(1-\overline{a_j}z)$ be the associated function. For $|\lambda|=1$ let $x_1,\dots,x_N$ be the solutions of $B=\lambda$ and $z_i=e^{ix_i}$. The polynomial $P-\lambda Q=Q\,(B-\lambda)$ has the zeros $z_i$ and the leading coefficient $c_\lambda=1-\lambda(-1)^N\prod_j\overline{a_j}$. Its derivative at $z_i$ is $Q(z_i)B'(z_i)=c_\lambda\prod_{j\ne i}(z_i-z_j)$, and $|B'(z_i)|=2\pi\varrho(x_i)$. Multiply over $i$, and use Hadamard's inequality for the positive matrix $(m(x_i)^*Mm(x_j))_{i,j}$:
\[ \det M\prod_i|Q(z_i)|\,2\pi\varrho(x_i)=\det M\,|c_\lambda|^N|\Delta(x)|^2\le|c_\lambda|^N\prod_iK(x_i) .\]
Take logarithms and the mean over $\lambda$, uniform on the unit circle. As in the proof of Theorem \textup{M1}(b) the mean of $\sum_ig(x_i)$ is $\int g\varrho\dd x$, and the mean of $\log|c_\lambda|$ is $0$, because $|\prod\overline{a_j}|<1$. Since $\log|Q|=-U^\varrho$ on $\T$ and $\log K=2\log s_0-2U^\varrho+2U^{p_b}$,
\begin{equation}\label{eq:f5}
\log\det M\le2N\log s_0-D(\varrho)+2\int\varrho\,U^{p_b}\dd x-\int\varrho\log(2\pi\varrho)\dd x .
\end{equation}
As $\varrho-p_b=(N-1)\kappa$, $D(\varrho)-2\int\varrho U^{p_b}=(N-1)^2D(\kappa)-D(p_b)$. So \eqref{eq:f4} follows if for some $b$
\begin{equation}\label{eq:f6}
N\int r\log(2\pi r)\dd x\ge D(p_b)+(N-1)D(\kappa),\qquad r=\frac\varrho N .
\end{equation}

\emph{Step 4 (a consequence of the case $N=2$ of \textup{(M2.5)}).} For every admissible density $r$ of mass one there is $b'\in\Disc$ with
\begin{equation}\label{eq:f7}
\int r\log(2\pi r)\dd x\ge2D(r)-\int r\log(2\pi p_{b'})\dd x .
\end{equation}
Let $w=e^{4U^r}$, $m_2=(1,e^{ix})^t$, $T_2=\frac1{2\pi}\int w\,m_2m_2^*\dd x$. $T_2$ is a Toeplitz matrix, so the two diagonal entries of $T_2^{-1}$ are equal, say $T_2^{-1}=\bigl(\begin{smallmatrix}\alpha&\overline\beta\\\beta&\alpha\end{smallmatrix}\bigr)$ with $|\beta|<\alpha$. Hence $m_2^*T_2^{-1}m_2=s_1^2|1-\overline{b'}e^{ix}|^2$ with $b'\in\Disc$, $s_1^2(1+|b'|^2)=2\alpha$, $s_1^2|b'|=|\beta|$, and $\alpha^2-|\beta|^2=\frac14s_1^4(1-|b'|^2)^2$. So $s_1^2(1-|b'|^2)=2D_2(w)^{-1/2}$ and
\[ m_2^*T_2^{-1}m_2=\frac{2D_2(w)^{-1/2}}{2\pi p_{b'}},\qquad\int w\,m_2^*T_2^{-1}m_2\dd x=4\pi .\]
By the Gibbs principle with the probability density $\frac1{4\pi}w\,m_2^*T_2^{-1}m_2$, $\int r\log(2\pi r)\ge\int r\bigl[4U^r-\frac12\log D_2(w)-\log(2\pi p_{b'})\bigr]=4D(r)-\frac12\log D_2(w)-\int r\log(2\pi p_{b'})$. By Corollary \textup{M4} for the density $2r$ of mass two, $\log D_2(w)\le4D(r)$.

\emph{Step 5 (choice of $b$).} For $b'\in\Disc$ let $\Psi(b')=\int\kappa\log(2\pi p_{b'})\dd x=\log(1-|b'|^2)+2\int U^\kappa p_{b'}\dd x$. This function is continuous and tends to $-\infty$ as $|b'|\to1$, because $U^\kappa$ is bounded. Let $b$ be a point where it attains its maximum. By the Gibbs principle $b'\mapsto\int p_b\log(2\pi p_{b'})\dd x$ also has its maximum at $b'=b$. Hence so does $\int r\log(2\pi p_{b'})$ for $r=\frac1N(p_b+(N-1)\kappa)$. By \textup{(M2.7)} and $D(p_b)=-\log(1-|b|^2)$ we have $\log(2\pi p_b)=2U^{p_b}-D(p_b)$. So \eqref{eq:f7} gives
\[ \int r\log(2\pi r)\dd x\ge2D(r)-2\int rU^{p_b}\dd x+D(p_b).\]
Let $\delta=\kappa-p_b$, so $r=p_b+\frac{N-1}N\delta$. Expanding the quadratic form $D$,
\begin{multline}\label{eq:f8}
N\int r\log(2\pi r)\dd x-D(p_b)-(N-1)D(\kappa)\\
\ge N\Bigl[2D(r)-2\int rU^{p_b}\dd x+D(p_b)\Bigr]-D(p_b)-(N-1)D(\kappa)=\frac{(N-1)(N-2)}N\,D(\delta)\ge0 .
\end{multline}
This is \eqref{eq:f6}, and \eqref{eq:first} is proved.

\emph{Equality.} If there is equality in \eqref{eq:first}, then $p=\kappa$ by \eqref{eq:f3}, and $D(\kappa-p_b)=0$ by \eqref{eq:f8} if $N\ge3$, so $p=\kappa=p_b$. If $N=2$, then $\kappa=p_{a_1}$, so $p$ is a Poisson kernel too, and we write $p=\kappa=p_b$ also in this case. Equality in \eqref{eq:f1} means that $\nu K$ is a constant multiple of $p$. As $\log K=2\log s_0-2(N-1)U^{p_b}$ and $\log(2\pi p_b)=2U^{p_b}-D(p_b)$, $K$ is a constant multiple of $p_b^{-(N-1)}$, and $\nu=\mathrm{const}\cdot p_b^N$. Conversely, let $p=p_b$. Both sides of \eqref{eq:first} change by the same amount if $\nu$ is multiplied by a constant, so let $\nu=(2\pi p_b)^N=(1-|b|^2)^N|1-\overline be^{ix}|^{-2N}$. Then $D_N(\nu)=1$ by \textup{(M2.6)}, and the left side of \eqref{eq:first} is $N\log2\pi+N(N-1)\bigl[\int p_b\log(2\pi p_b)-D(p_b)\bigr]=N\log2\pi$.
\end{proof}

\begin{corollary}\label{cor:first}
Let $N\ge2$.
\begin{enumerate}
\item Let the weight $\nu$ and the probability density $p$ on $\T$ be bounded above and below by positive constants, and assume that $(\nu,p)$ is not of the form $(Cp_b^N,p_b)$. Then there is $\gamma_0=\gamma_0(\nu,p)>0$ such that \eqref{eq:Tpp} holds with strict inequality for $0<\gamma<\gamma_0$.
\item For every probability density $p$ on $\T$ with $\int p\log_+p<\infty$
\[ 0\le N^2D(p)-\log D_N\bigl(e^{2NU^p}\bigr)\le N\Bigl(\int_\T p\log(2\pi p)\dd x-D(p)\Bigr).\]
\end{enumerate}
\end{corollary}
\begin{proof}
(a) Let $Y=|\Delta(x)|^2\prod_i\nu(x_i)/p(x_i)$, where the $x_i$ are independent with density $p$. The left side of \eqref{eq:Tpp} is $\E Y^\gamma$. $Y$ is bounded and $\E|\log Y|<\infty$, so the right derivative of $\log\E Y^\gamma$ at $\gamma=0$ is $\E\log Y=-N(N-1)D(p)+N\int p\log\frac\nu p$. The derivative of the logarithm of the right side is $N\log2\pi+\log D_N(\nu)$, because $\frac{\mathrm d}{\mathrm d\gamma}\log Z_\gamma(N)$ vanishes at $\gamma=0$. Both sides are $1$ at $\gamma=0$, and by Theorem \ref{thm:first} the first derivative is strictly smaller.

(b) $U^p$ is bounded by Lemma \textup{M2.1}. The first inequality is Corollary \textup{M4} for $\rho=Np$. For $\nu=e^{2NU^p}$ the left side of \eqref{eq:first} is $2N^2D(p)-N\int p\log p-N(N-1)D(p)$. Rearranging \eqref{eq:first} gives the second inequality.
\end{proof}

Corollary \ref{cor:first}(a) on its own gives a threshold depending on $(\nu,p)$. Section \ref{sec:intervals} obtains a threshold depending only on $N$.

\begin{remark}[a formal computation]\label{rem:schw}
Let $\gamma\in(0,1)$ be fixed, $p$ smooth and positive, $\nu=e^{2NU^p}$ and $N\to\infty$. If one assumes the usual expansions in powers of $1/N$ of the one- and two-point functions of the law proportional to the integrand of \eqref{eq:Tpp}, a formal computation gives for the logarithm of the right side of \eqref{eq:Tpp} minus the logarithm of the left side
\[ \frac{1-\gamma}{12\,\gamma N}\,\mathcal S(2\pi p)+O(N^{-2}),\qquad\mathcal S(q)=\int_\T\Bigl(\frac{q'^2}{q^3}-\frac1q+1\Bigr)\frac{\mathrm dx}{2\pi}.\]
We have not proved this expansion, and nothing in this paper depends on it. The sign agrees with Conjecture \ref{conj}: $\mathcal S(q)\ge0$ for smooth $q>0$ with $\int q\frac{\mathrm dx}{2\pi}=1$. To see this, let $V'=q$. The function $g=q^{-1/2}e^{iV/2}$ satisfies $g(x+2\pi)=-g(x)$, so $\int|g'|^2\ge\frac14\int|g|^2$, and $|g'|^2=\frac14\bigl(\frac{q'^2}{q^3}+q\bigr)$, $|g|^2=\frac1q$.
\end{remark}

\subsection{Numerical tests of the density and weight bounds}\label{sec:evid}
The following tests were made with programs written for this project. The first tests the density bound now proved in Section~\textup{M5}. The searches over independent weights concern Conjecture~\ref{conj}. None is needed for the sharp free-energy theorem.
\begin{itemize}[leftmargin=1.6em]
\item Inequality \textup{(M1.6)}, in the equivalent form \eqref{eq:dual}, for $N=2,3,4$ and $\beta$ between $0.04$ and $1.96$, for about $12\,500$ densities made of $2$ to $5$ clusters. For $N=2,3$ also about $1600$ minimisations, from random starting points, of the difference of the two sides of \eqref{eq:dual} divided by $\gamma\bigl(\Ent(\rho)-\frac1ND(\rho)+N\log\frac{2\pi}N\bigr)$, which vanishes exactly at the M\"obius images of the uniform density. No violation was found. The proof of the density bound in the main paper applies to all $N$ without a numerical certificate.
\item Inequality \eqref{eq:C2} for $N=3$ and $N=4$, with alternating maximisation in $w$ and $M$ on grids, with the exact kernel, from $315$ and $781$ random starting points and five values of $\gamma$. No value exceeded that of the uniform weight and $M=1$ on the same grid.
\item The quotient of the two sides of \eqref{eq:C2}, extended by approximation as below to sums of $n$ point masses, with free positions and weights and with the best $M$, for $N=3,4,5,6$, $n$ up to $24$ and $\gamma$ between $0.02$ and $0.98$, in about $21\,500$ gradient ascents from random, clustered and nearly degenerate starting points. The regular $n$-gon with equal weights gave a value below $1$ and ordinarily gave the largest value found. A few double-precision runs at $N=6$ and $\gamma\in\{0.95,0.98\}$ gave values above the polygon value when all points clustered in a short arc. Repeating the three runs at $0.98$ with $60$ digits showed no violation. At $0.95$ we could recover neither the configuration nor its value, so we cannot tell whether the reported value exceeded one. Loss of precision is plausible. There is a rigorous ceiling at this parameter. By Theorem~\ref{thm:almost}, the quotient is at most
\[
 \exp\bigl(\ell_6(0.95)-\log Z_{0.95}(6)\bigr)<1.027.
\]
Indeed, for each fixed positive definite $M$, approximate the point measure by smooth densities in \eqref{eq:C2}. The kernels are continuous, so the same bound holds in the limit and then on taking the supremum over $M$.
\item Every step of the proof of Theorem \ref{thm:first} for several hundred random pairs $(\nu,p)$ and $N$ between $2$ and $9$.
\item Inequality \eqref{eq:var} in exact rational arithmetic for $k\le11$, $N\le25$ and several $\gamma$, as a test of the proof below.
\end{itemize}
These tests concern small $N$. The proof in Section \ref{sec:intervals} uses special structure at the two limiting exponents and a local estimate valid throughout $0<\gamma<1$.

\section{The second variation at the uniform density}\label{sec:secvar}

Let $\gamma=\beta/2$, let $\E_\gamma$ denote expectation in the circular $\beta$-ensemble and write $p_k(x)=\sum_je^{ikx_j}$.

\begin{theorem}\label{thm:var}
For all integers $k\ge1$, $N\ge1$ and all $0<\gamma\le1$
\begin{equation}\label{eq:var}
\E_\gamma|p_k|^2\ \le\ \frac{kN}{\gamma N+(1-\gamma)k},
\end{equation}
with equality for $k=1$, and for $\gamma=1$, $k\le N$. If $\gamma>1$ and $k\le N$, the opposite inequality holds.
Consequently the second variation at $\rho=N/2\pi$ of the difference of the two sides of \textup{(M1.6)}, minimised over $P$, is nonnegative for every $N$ and every $\beta\in(0,2]$.
\end{theorem}

The precise meaning of the last sentence is given in Proposition \ref{prop:secvar}.

Theorem~\ref{thm:var} uses Jack polynomials in the integral normalisation \cite[Ch.~VI, (10.13)--(10.14), (10.22), (10.29)]{Mac95}, \cite[Thm.~1.1]{Sta89}. The equality for $k=1$ in \eqref{eq:var} is \cite[(2.4)]{JM15}, and the bound $\E_\gamma|p_k|^2\le k/\gamma$ for $k\le N$ and $\gamma\le1$ is contained in \cite[Thm.~1(a)]{JM15}.

On $\T$ put $V_k=\E_\gamma|p_k|^2=V_{-k}>0$. For an admissible density $\rho$ let
\[ \delta(\rho)=\inf_P\bigl\{\beta\,\E_PH_N+\Ent(P)\bigr\}-\frac\beta2D(\rho)-\Bigl(1-\frac\beta2\Bigr)\Ent(\rho)+c_N(\beta),\]
where $P$ runs over the probability densities with density $\rho$, and $c_N(\beta)$ is given by \textup{(M1.5)} also for $\beta>2$. For $\beta\le2$ the free-energy bound implies $\delta\ge0$, and $\delta(N/2\pi)=0$ for every $\beta>0$.

\begin{proposition}\label{prop:secvar}
Let $\psi$ be a real trigonometric polynomial with $\hat\psi(0)=0$, let $P_\eps$ be the probability density on $\T^N$ proportional to $|\Delta|^\beta\prod_ie^{\eps\psi(x_i)}$, and $\rho_\eps$ its density. Then
\[ \rho_\eps=\frac N{2\pi}+\frac\eps{2\pi}\sum_{k\ne0}V_k\hat\psi(k)e^{ikx}+O(\eps^2),\qquad
\delta(\rho_\eps)=\frac{\eps^2}2\sum_{k\ne0}V_k|\hat\psi(k)|^2\Bigl[1-V_k\Bigl(\frac\gamma{|k|}+\frac{1-\gamma}N\Bigr)\Bigr]+O(\eps^3).\]
\end{proposition}
Since $V_k>0$, every trigonometric polynomial of mean zero is the first order term of such a family. So the second variation of $\delta$ at the uniform density is nonnegative if and only if $V_k\le\bigl(\frac\gamma k+\frac{1-\gamma}N\bigr)^{-1}$ for all $k\ge1$, which is \eqref{eq:var}.
\begin{proof}
For $P$ with density $\rho_\eps$ the difference of $\beta\,\E H_N+\Ent$ at $P$ and at $P_\eps$ is $\int P\log(P/P_\eps)\ge0$, because $\log P_\eps+\beta H_N$ is a sum of one-particle functions. So $P_\eps$ attains the infimum. $P_\eps$ is a smooth function of $\eps$ with values in the bounded functions, hence so is $\rho_\eps$. By rotation invariance $\E_\gamma[p_k\overline{p_l}]=0$ for $k\ne l$. So the first order term of $\int\rho_\eps e^{-ikx}\dd x$ is $\eps\,\E_\gamma[\overline{p_k}\sum_j\psi(x_j)]=\eps V_k\hat\psi(k)$. Let $\mathcal Z_\eps=\int|\Delta|^\beta\prod e^{\eps\psi(x_i)}$. Then
\begin{align*}
\log\mathcal Z_\eps&=\log\mathcal Z_0+\frac{\eps^2}2\sum_kV_k|\hat\psi(k)|^2+O(\eps^3),\\
\beta\,\E_{P_\eps}H_N+\Ent(P_\eps)&=\eps\int\psi\rho_\eps-\log\mathcal Z_\eps=-\log\mathcal Z_0+\frac{\eps^2}2\sum_kV_k|\hat\psi(k)|^2+O(\eps^3).
\end{align*}
By \textup{(M2.1)}, $D(\rho_\eps)=\eps^2\sum_{k\ge1}\frac1kV_k^2|\hat\psi(k)|^2+O(\eps^3)$. By Taylor's formula $\Ent(\rho_\eps)=N\log\frac N{2\pi}+\frac{\eps^2}{2N}\sum_kV_k^2|\hat\psi(k)|^2+O(\eps^3)$. The terms of order $\eps^0$ cancel by Lemma \ref{lem:back}.
\end{proof}

\subsection{Facts on Jack polynomials}
Let $\alpha=1/\gamma$. We use the notation of \cite[Ch.~VI, (10.22), (10.27), (10.29)]{Mac95} and \cite[Thm.~1.1]{Sta89}. The box $s$ in row $i$ and column $j$ of the diagram of a partition $\lambda$ has the content $c_s=\alpha(j-1)-(i-1)$. A box $t$ is \emph{addable} to $\lambda$ if $\lambda+t$ is again a diagram. Let $J_\lambda$ be the Jack symmetric function in the normalisation in which the coefficient of $p_1^{|\lambda|}$ is one (equivalently, the coefficient of $z_1z_2\cdots z_{|\lambda|}$ is $|\lambda|!$, as in \cite{Sta89}), $j_\lambda=\langle J_\lambda,J_\lambda\rangle_\alpha$ with $\langle p_\lambda,p_\mu\rangle_\alpha=\delta_{\lambda\mu}z_\lambda\alpha^{\ell(\lambda)}$, $C(\lambda)=\sum_{s\in\lambda}c_s$ and $\theta_\lambda=\prod_{s\ne(1,1)}c_s$. We use the following facts.

\begin{enumerate}[label=\textup{(J\arabic*)},leftmargin=3em]
\item The $J_\lambda$ are orthogonal for $\langle\cdot,\cdot\rangle_\alpha$ \cite[Thm.~1.1]{Sta89}, and for $|\lambda|=k$ the coefficient of $p_k$ in $J_\lambda$ is $\theta_\lambda$ \cite[(5.3)]{JM15}. The latter also follows from \cite[Thm.~5.4]{Sta89}: the value of $J_\lambda$ at $z_1=\dots=z_n=1$, $z_{n+1}=\dots=0$ is $\prod_{s\in\lambda}(n+c_s)$, that of $p_\mu$ is $n^{\ell(\mu)}$, and the coefficient of $n$ in the product is $\theta_\lambda$ because $c_{(1,1)}=0$. Since $\langle p_k,p_k\rangle_\alpha=\alpha k$, $p_k=\sum_{|\lambda|=k}a_\lambda J_\lambda$ with $a_\lambda=\alpha k\,\theta_\lambda/j_\lambda$.
\item For $N$ variables $z_j=e^{ix_j}$, $J_\lambda=0$ if $\lambda$ has more than $N$ rows, and $\E_\gamma[J_\lambda\overline{J_\mu}]=\delta_{\lambda\mu}\,j_\lambda\,g_N(\lambda)$, where $g_N(\lambda)=\prod_{s\in\lambda}\frac{N+c_s}{N+c_s+\alpha-1}$ if $\lambda$ has at most $N$ rows and $g_N(\lambda)=0$ otherwise \cite[Lemma~4.2]{JM15}, \cite[Prop.~2.3]{Gor25}. In \cite[Ch.~VI, (10.18), (10.22), (10.34)--(10.37)]{Mac95}, take the inner partition empty in (10.18) for the vanishing statement. The circular weight in (10.34) has exponent $2/\alpha=2\gamma$. Divide the finite scalar product in (10.37) by its value on two constants. Replacing the dual pair $P_\lambda,Q_\lambda$ by $J_\lambda,J_\lambda$ via (10.22) contributes $c_\lambda c'_\lambda=j_\lambda$. The remaining product is $g_N(\lambda)$.
\item For $N$ variables let $\mathcal L=\sum_i(z_i\partial_i)^2+\gamma\sum_{i<j}\frac{z_i+z_j}{z_i-z_j}(z_i\partial_i-z_j\partial_j)$. For symmetric polynomials $f$ integration by parts gives $\E_\gamma[\overline f\,\mathcal Lf]=\E_\gamma\sum_i|z_i\partial_if|^2$. Moreover $\mathcal LJ_\lambda=e_\lambda J_\lambda$ with $e_\lambda=\sum_i\lambda_i^2+\gamma\sum_i(N+1-2i)\lambda_i$. This is \cite[Thm.~3.1]{Sta89}, since $\mathcal L=2\gamma D(\alpha)+(1-\gamma(N-1))\sum_iz_i\partial_i$ with Stanley's operator $D(\alpha)=\frac\alpha2\sum_iz_i^2\partial_i^2+\sum_{i\ne j}\frac{z_i^2}{z_i-z_j}\partial_i$.
\item (Pieri rule and transition probabilities.) $p_1J_\lambda=\sum_t\psi_\lambda(t)J_{\lambda+t}$, the sum being over the addable boxes, and $\psi_\lambda(t)>0$ is the residue at $u=c_t$ of
\[ G_\lambda(u)=\frac1u\prod_{s\in\lambda}\Bigl(1+\frac\alpha{(u-c_s-\alpha)(u-c_s+1)}\Bigr)=\sum_t\frac{\psi_\lambda(t)}{u-c_t}\]
\cite{Ker00} (their (6.1), Lemma 7.2 and Theorem 7.5). There the rule is stated for $P_\lambda=\varphi(\lambda)J_\lambda$, where $\varphi(\lambda)$ is the inverse of a product of hook lengths, and $G_\lambda$ is a quotient of products over the corners of the diagram. This is the same function, as one sees by adding the boxes one by one.
\item The operator $\mathcal D=\frac{\alpha-1}2\sum_ii(i-1)p_i\partial_{p_i}+\frac\alpha2\sum_{i,j}ij\,p_{i+j}\partial_{p_i}\partial_{p_j}+\frac12\sum_{i,j}(i+j)p_ip_j\partial_{p_{i+j}}$ satisfies $\mathcal DJ_\lambda=C(\lambda)J_\lambda$. Subtract $(N-1)\sum_i i p_i\partial_{p_i}$ from Stanley's power-sum formula \cite[p.~84, (11), Thm.~3.1 and the first display of its proof]{Sta89}. On degree $|\lambda|$ the eigenvalue decreases by $(N-1)|\lambda|$, leaving $C(\lambda)$. The shifted operator and eigenvalue also occur as exercises in \cite[Ch.~VI, \S3, Ex.~3(d)--(e) and \S4, Ex.~3(a)--(b)]{Mac95}.
\end{enumerate}

\subsection{A probability measure and a Markov kernel}
Let $w_k(\lambda)=\theta_\lambda a_\lambda=\alpha k\theta_\lambda^2/j_\lambda$ for $|\lambda|=k$. By (J1), $\sum_\lambda w_k(\lambda)=\langle p_k,p_k\rangle_\alpha/(\alpha k)=1$. So $w_k$ is a probability measure on the partitions of $k$. By (J1) and (J2)
\begin{equation}\label{eq:Vk}
V_k=\sum_{|\lambda|=k}a_\lambda^2j_\lambda g_N(\lambda)=\alpha k\,\E_{w_k}[g_N].
\end{equation}

\begin{lemma}\label{lem:sumrule}
$kN=V_k\bigl(\gamma N+(1-\gamma)k\bigr)+2\Cov_{w_k}(C,g_N)$.
\end{lemma}
\begin{proof}
With $\sum_i\lambda_i^2=\sum_s(2(j-1)+1)$ and $\sum_ii\lambda_i=\sum_si$ one finds $e_\lambda=2\gamma C(\lambda)+\gamma Nk+(1-\gamma)k$. Apply (J3) to $f=p_k$: $k^2N=\sum_\lambda a_\lambda^2j_\lambda g_N(\lambda)e_\lambda=\alpha k\,\E_{w_k}[e_\lambda g_N]$. Divide by $k$ and use $\alpha\gamma=1$:
\[ kN=V_k(\gamma N+1-\gamma)+2\,\E_{w_k}[C\,g_N].\]
Let $N\to\infty$ with $k$ fixed. Then $g_N(\lambda)=1-\frac{(\alpha-1)k}N+O(N^{-2})$, so $V_k=\alpha k\bigl(1-\frac{(\alpha-1)k}N\bigr)+O(N^{-2})$. The terms of order $N^0$ give $\alpha k(1-\gamma)-(\alpha-1)k^2+2\E_{w_k}[C]=0$, that is, $\E_{w_k}[C]=\frac12(\alpha-1)k(k-1)$. Hence $2\E_{w_k}[Cg_N]=2\Cov_{w_k}(C,g_N)+(\alpha-1)k(k-1)\frac{V_k}{\alpha k}$, and $(\alpha-1)(k-1)/\alpha=(1-\gamma)(k-1)$.
\end{proof}

For $|\lambda|=k\ge1$ let $K(\lambda,\lambda+t)=\frac{c_t^2\,\psi_\lambda(t)}{\alpha k}$.

\begin{lemma}\label{lem:markov}
$K$ is a Markov kernel from the partitions of $k$ to those of $k+1$, and $w_kK=w_{k+1}$.
\end{lemma}
\begin{proof}
As $u\to\infty$, $G_\lambda(u)=\frac1u+\frac{\alpha k}{u^3}+O(u^{-4})$. So $\sum_t\psi_\lambda(t)=1$, $\sum_t\psi_\lambda(t)c_t=0$ and $\sum_t\psi_\lambda(t)c_t^2=\alpha k$. By (J5), $[\mathcal D,p_1]=\alpha\sum_jj\,p_{j+1}\partial_{p_j}$, so $[\mathcal D,p_1]p_k=\alpha k\,p_{k+1}$. On the other hand, by (J4) and (J5), $[\mathcal D,p_1]p_k=\sum_\lambda a_\lambda\sum_tc_t\psi_\lambda(t)J_{\lambda+t}$. Compare the coefficients of $J_\Lambda$: $\alpha k\,a_\Lambda=\sum_{\lambda+t=\Lambda}a_\lambda c_t\psi_\lambda(t)$. Multiply by $\theta_\Lambda=\theta_\lambda c_t$.
\end{proof}

\subsection{Monotonicity and association}
Partitions of $k$ are ordered by dominance. We write $\lambda\le\mu$ if $\sum_{i\le r}\lambda_i\le\sum_{i\le r}\mu_i$ for all $r$. If $\mu$ covers $\lambda$, then $\mu$ arises from $\lambda$ by moving one box to a higher row \cite[Prop.~2.3, pp.~204--205]{Bry73}. In the notation of \cite[Ch.~I, (1.16), pp.~9--10]{Mac95}, $\mu=R_{ij}\lambda$ for some $i<j$. So $\nu=\lambda\cap\mu$ is a diagram, $\lambda=\nu+s$, $\mu=\nu+s'$, where $s,s'$ are addable to $\nu$ and $s'$ is in a higher row. For two addable boxes of the same diagram, the one in the higher row has the larger content, and the contents differ by at least $\alpha+1$.

\begin{lemma}\label{lem:mono}
If $f$ is an increasing function on the partitions of $k+1$, then $Kf$ is an increasing function on the partitions of $k$.
\end{lemma}
\begin{proof}
It is enough to show $K(\nu+s,\mathcal U)\le K(\nu+s',\mathcal U)$ for $s,s'$ as above and every up-set $\mathcal U$. Let $S$ be the set of the boxes $t$ addable to $\nu+s$ with $\nu+s+t\in\mathcal U$, and define $S'$ in the same way with $s'$. If $t$ moves to a higher row, $\lambda+t$ increases. So $S$ and $S'$ contain with a box all addable boxes of larger content.

By (J4), if $t$ is addable to both $\nu$ and $\nu+s$, then $\psi_{\nu+s}(t)=\psi_\nu(t)A_{c_s}(c_t)$ with $A_c(u)=1+\frac\alpha{(u-c-\alpha)(u-c+1)}$. The function $A_c(u)-1$ is positive for $|u-c|\ge\alpha+1$ and decreases when $|u-c|$ increases on either side.

\emph{Case 1: all boxes in $S$ are in rows above $s'$.} Let $t\in S$. Then $t$ is not adjacent to $s$, so it is addable to $\nu$, and also to $\nu+s'$. As $\nu+s'+t\ge\nu+s+t$, we have $t\in S'$. Moreover $c_t-c_s>c_t-c_{s'}\ge\alpha+1$, so $A_{c_{s'}}(c_t)\ge A_{c_s}(c_t)$. Hence $K(\nu+s,\mathcal U)=\sum_{t\in S}\frac{c_t^2}{\alpha k}\psi_\nu(t)A_{c_s}(c_t)\le K(\nu+s',\mathcal U)$.

\emph{Case 2: $S$ contains a box in the row of $s'$ or below.} Since $s'$ is addable to $\nu+s$, it follows that $s'\in S$, so $\nu+s+s'\in\mathcal U$ and $s\in S'$. Let $t$ be addable to $\nu+s'$ with $t\notin S'$. Then $c_t<c_s$. The boxes that become addable when $s'$ is added have contents $c_{s'}+\alpha$ and $c_{s'}-1>c_s$. So $t$ is addable to $\nu$ and lies in a row below $s$, and it is also addable to $\nu+s$. If $t\in S$, then $\nu+s'+t\ge\nu+s+t\in\mathcal U$ and $t\in S'$, a contradiction. So $t\notin S$. Moreover $c_{s'}-c_t>c_s-c_t\ge\alpha+1$, so $A_{c_s}(c_t)\ge A_{c_{s'}}(c_t)$. Hence $K(\nu+s',\mathcal U^c)\le K(\nu+s,\mathcal U^c)$.
\end{proof}

\begin{lemma}\label{lem:assoc}
If $f,h$ are increasing functions on the partitions of $k$, then $\Cov_{w_k}(f,h)\ge0$.
\end{lemma}
\begin{proof}
Induction on $k$; for $k=1$ there is one partition. The measure $K(\lambda,\cdot)$ is carried by the chain $\{\lambda+t\}$, so by Chebyshev's inequality $K(fh)\ge Kf\cdot Kh$. With Lemmas \ref{lem:markov} and \ref{lem:mono} and the induction hypothesis,
$\E_{w_{k+1}}[fh]=\E_{w_k}[K(fh)]\ge\E_{w_k}[Kf\,Kh]\ge\E_{w_k}[Kf]\,\E_{w_k}[Kh]=\E_{w_{k+1}}[f]\,\E_{w_{k+1}}[h]$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:var}]
$C$ is increasing, because moving a box from $s$ to $s'$ adds $c_{s'}-c_s>0$. Let $\gamma\le1$, so $\alpha\ge1$. For boxes in the first $N$ rows $N+c_s\ge1$, and $c\mapsto\frac{N+c}{N+c+\alpha-1}$ is non-decreasing and positive for $c>-N$. If $\lambda\le\mu$, then $\mu$ has at most as many rows as $\lambda$. So $g_N$ is increasing. By Lemma \ref{lem:assoc}, $\Cov_{w_k}(C,g_N)\ge0$, and Lemma \ref{lem:sumrule} gives \eqref{eq:var}. For $k=1$ the covariance is $0$. For $\gamma=1$ and $k\le N$, $g_N\equiv1$ and the covariance is $0$. If $\gamma>1$ and $k\le N$, all partitions of $k$ have at most $N$ rows and $g_N$ is positive and decreasing. The covariance is then $\le0$, and since $\gamma N+(1-\gamma)k>0$ the inequality is reversed. The last statement of the theorem is Proposition \ref{prop:secvar}.
\end{proof}

\begin{lemma}[Strict variance bound]\label{lem:strictvar}
For every $N\ge1$, $k\ge2$ and $0<\gamma<1$, inequality \eqref{eq:var} is strict.
\end{lemma}
\begin{proof}
For $N=1$ we have $V_k=1$ and the right side exceeds one. Let $N\ge2$ and put $\alpha=1/\gamma>1$. In the proof of Lemma~\ref{lem:assoc} condition on the parent of size $k-1$. The one-row parent $(k-1)$ has positive $w_{k-1}$ mass. Its successors $(k)$ and $(k-1,1)$ have respective probabilities $\alpha(k-1)/(1+\alpha(k-1))$ and $1/(1+\alpha(k-1))$ by (J4) and Lemma~\ref{lem:markov}. The two new contents are $\alpha(k-1)$ and $-1$. Both successors have at most $N$ rows, so $C$ and $g_N$ both increase strictly with this content. Their conditional covariance is therefore positive at this parent. It is nonnegative at every other parent by the chain argument in Lemma~\ref{lem:assoc}. The covariance of the conditional means is nonnegative by Lemmas~\ref{lem:mono} and~\ref{lem:assoc}. Thus $\Cov_{w_k}(C,g_N)>0$ and Lemma~\ref{lem:sumrule} gives strictness.
\end{proof}

\section{Two intervals for the independent-weight bound}\label{sec:intervals}

We prove Conjecture \ref{conj} on two open sets. All constants in this section may depend on $N$. The argument uses the strict form of the variance estimate, interlacing at $\gamma=1/2$ and the logarithmic minimisation in Section \ref{sec:first}. It uses no interval computation.

\begin{theorem}\label{thm:windows}
For each $N\ge2$ there is $\varepsilon_N\in(0,1/4)$ such that if
\begin{equation}\label{eq:windows}
 0<\beta<\varepsilon_N \qquad\text{or}\qquad |\beta-1|<\varepsilon_N,
\end{equation}
then \eqref{eq:C2} and \eqref{eq:Tpp} hold with $\gamma=\beta/2$ for all their stated inputs. For $\nu$ nonzero, equality in \eqref{eq:Tpp} holds exactly for $p=p_b$ and $\nu=Cp_b^N$ almost everywhere with $b\in\Disc$ and $C>0$. This gives another proof of \textup{(M1.6)} in these intervals.
\end{theorem}

The equality conditions are understood almost everywhere. In particular the theorem gives the equality cases at $\beta=1$ for every $N$, complementing Proposition~\ref{prop:half}. The interval widths are qualitative. From now on we take the minimum of the widths at sizes $2,\ldots,N$ as $\varepsilon_N$. The bound then holds simultaneously at all these sizes. For $N=1$ the weight bound is H\"older's inequality, with equality for proportional weights. For the rest of this section fix $N\ge2$.

\subsection{A bounded determinant and a choice of coordinates}
Use $z=e^{ix}$, $m(z)=(1,z,\ldots,z^{N-1})^t$ and $\dd\omega=\dd x/(2\pi)$. For a positive definite Hermitian $M$, put
\[
 K_M=m^*Mm,\quad b_M=M^{1/2}m/\sqrt{K_M},\qquad
 B_M(z_1,\ldots,z_N)=|\det(b_M(z_1),\ldots,b_M(z_N))|.
\]
Thus $B_M\le1$ and $B_M^2=\det M\,|\Delta|^2/\prod_i K_M(z_i)$. For a probability measure $r$ on the circle put
\[
 J_\gamma(M,r)=\frac{N^{\gamma N}}{Z_\gamma(N)}
 \int B_M^{2\gamma}\dd r^{\otimes N}.
\]
The zero weight is trivial. For $w$ nonzero, $\det M=1$ and $\dd r=w K_M^\gamma\dd\omega/\int wK_M^\gamma\dd\omega$, the bound $J_\gamma\le1$ is \eqref{eq:C2om}. Every probability density occurs this way. When proving the bound and the equality statement for densities we can enlarge the class to arbitrary measures in the local argument.

Scaling $M$ does not change $B_M$. For a disk automorphism $\phi(z)=e^{it}(z-a)/(1-\bar a z)$ let $V$ be the invertible matrix such that $V m(z)=(1-\bar a z)^{N-1}m(\phi(z))$. Invertibility follows by taking $N$ distinct points. Under
\[
 r\longmapsto\phi_*r,\qquad M\longmapsto (V^{-1})^* M V^{-1},
\]
the unit columns change by a common unitary and individual phases, by polar decomposition. In particular $J_\gamma$ is unchanged. We restore determinant one by scaling.

For every atomless probability $r$ the map
\[
 H_r(a)=\int\frac{z-a}{1-\bar a z}\dd r(z)
\]
extends continuously to $|a|=1$ with $H_r(\zeta)=-\zeta$. Indeed the integrand has modulus one and this limit holds for every $z\ne\zeta$. The boundary map winds once around zero, so $H_r$ has a zero in the disk. The corresponding automorphism centres $r$, giving $\int z\dd r=0$ in the new coordinates. See also \cite[Cor.~6]{Lau20}. We will also use the following observation. If $r_n$ converges weakly to $\omega$, it can be centred by maps tending to the identity. Indeed $H_{r_n}(a)$ converges to $H_\omega(a)=-a$ uniformly on each compact subdisk by compactness of the test functions there. On any fixed small circle about zero the winding number is eventually one. Choose a zero tending to zero. The matrices $V$ for these maps tend to the identity.

\subsection{A strict local bound uniform down to zero}\label{sec:locmat}

\begin{lemma}\label{lem:locmat}
Fix $0<g<1$. Suppose $0<\gamma_j\le g$, $\int z\dd r_j=0$, $r_j\to\omega$ weakly and $A_j\to0$ are traceless Hermitian matrices. For some $c=c(N,g)>0$ and all sufficiently large $j$,
\[
 J_{\gamma_j}(e^{A_j},r_j)\le1-c\gamma_j\tr(A_j^2).
\]
For $A=0$ and a density $r$, equality $J_\gamma(I,r)=1$ with $0<\gamma<1$ requires $r=\omega$.
\end{lemma}
\begin{proof}
Here the $r_j$ may be arbitrary probability measures on $\T$. We use $V_k$ from Section~\ref{sec:secvar} and the strict bound in Lemma~\ref{lem:strictvar}.

For fixed $k\ne0$ we also have
\begin{equation}\label{eq:vzero}
 V_k=N-\gamma N(N-1)/|k|+O_k(\gamma^2)\qquad(\gamma\downarrow0).
\end{equation}
At zero the points are independent and uniform. Differentiating the integral inserts $2\log|\Delta|$, of mean zero. In a term $e^{ik(x_i-x_j)}$ with $i\ne j$ only the matching pair survives, with Fourier coefficient $-1/|k|$. All right derivatives exist. Indeed $2\log|\Delta|$ is bounded above and has all finite absolute moments under product Haar measure, also with one point fixed by rotation.

Suppress the index $j$. Write $\|A\|^2=\tr A^2$ and put
\[
 f=m^*Am/N,\quad q=m^*A^2m/N,\quad
 h=(K_{e^A}/N)^{-\gamma}
 =1-\gamma f-\tfrac\gamma2 q+\tfrac{\gamma(1+\gamma)}2 f^2+O(\gamma\|A\|^3).
\]
Here $\hat f(0)=0$, $\hat q(0)=\tr(A^2)/N$. For $1\le |k|<N$, \eqref{eq:var} gives
\[
 V_k\le\frac{|k|N}{\gamma N+(1-\gamma)|k|}<N .
\]
We may therefore define the real trigonometric polynomial $d$ by
\[
 \hat d(k)=-\frac{\gamma V_k}{N-V_k}\hat f(k)\quad (2\le |k|<N),
 \qquad \hat d(k)=0\quad\text{otherwise}.
\]
By \eqref{eq:vzero}, $(N-V_k)/\gamma$ extends smoothly from the right to $\gamma=0$ with value $N(N-1)/|k|$. Thus $\gamma V_k/(N-V_k)$ extends smoothly with value $|k|/(N-1)$. In particular $\|d\|_\infty=O(\|A\|)$ uniformly and $r_*=(1+d)\omega$ is a positive centred probability for small $A$.

Write $J_*=J_\gamma(e^A,r_*)=\E_\gamma\prod_i[h(x_i)(1+d(x_i))]$. Since $\E_\gamma|p_k|^2=V_k$, rotation and permutation invariance give
$\E_\gamma e^{ik(x_1-x_2)}=(V_k-N)/(N(N-1))$ for $k\ne0$. Expansion to second order yields, with $f_k=\hat f(k)$, $d_k=\hat d(k)$,
\begin{align*}
 J_*-1={}&-\tfrac\gamma2\tr(A^2)+\tfrac12\sum_{0<|k|<N}
 \big[(\gamma N+\gamma^2V_k)|f_k|^2\\
 &\hspace{32mm}-2\gamma V_k\re(d_k\overline{f_k})-(N-V_k)|d_k|^2\big]
 +O(\gamma\|A\|^3).
\end{align*}
Indeed the single-coordinate terms are $N\int(-\gamma q/2+\gamma(1+\gamma)f^2/2-\gamma fd)\dd\omega$ and the pair terms are $\tfrac12\sum_{k\ne0}(V_k-N)|d_k-\gamma f_k|^2$.
After substitution the quadratic term becomes
\[
 \tfrac\gamma2\left[-\tr(A^2)+N\sum_{0<|k|<N} c_k|f_k|^2\right],
 \qquad
 c_k=\begin{cases}
 1+\gamma V_1/N & |k|=1,\\
 1+\gamma V_k/(N-V_k)& 2\le |k|<N .
 \end{cases}
\]
By Cauchy--Schwarz along each diagonal,
$\tr(A^2)\ge\sum_{0<|k|<N}N^2|f_k|^2/(N-|k|)$.
For $|k|=1$, $V_1=N/(1+(N-1)\gamma)$ gives $c_1<N/(N-1)$. For $2\le|k|<N$, strictness in \eqref{eq:var} gives $c_k<N/(N-|k|)$. At zero the latter coefficients tend to $1+|k|/(N-1)$, still strictly smaller. By compactness the quadratic term is at most $-c'\gamma\|A\|^2$ with $c'>0$ uniform on $(0,g]$.

To pass from the trial density to $r$, apply \eqref{eq:tangent} to the measure $h\,r$ at $h\,r_*$. The kernel is continuous for $\gamma>0$, so approximation applies also to singular $r$. It gives
\[
 J_\gamma(e^A,r)^{1/N}
 \le J_*^{1/N}+J_*^{1/N-1}\int T\dd(r-r_*),
 \quad T(x)=h(x)\E_\gamma\left[\prod_{i=2}^N h(x_i)(1+d(x_i))\,\middle|\,x_1=x\right].
\]
The linear term of $T$ in $A$ has Fourier coefficient
$[(V_k-N)d_k-\gamma V_k f_k]/N$ for $k\ne0$. This follows from the same pair formula. The coefficient vanishes for $2\le|k|<N$ by the choice of $d$ and for $|k|\ge N$ since $d_k=f_k=0$. The constant and first harmonics integrate to zero against $r-r_*$ by equal mass and centring.

\proofhead{Uniformity of the remainders}
Write $w_*=h(1+d)$ and
\[
 \varpi_\gamma(y)=\frac{|\Delta(0,y_2,\ldots,y_N)|^{2\gamma}}{Z_\gamma(N)}
\]
in angle coordinates. Conditioning on $x_1=x$ and translating the other angles gives
\[
 T(x)=h(x)\int \varpi_\gamma(y)\prod_{i=2}^N w_*(x+y_i)\dd\omega^{\otimes(N-1)}(y),
 \qquad J_*=\int T(1+d)\dd\omega .
\]
The map $\gamma\mapsto\varpi_\gamma$ is smooth into $L^1$ on $[0,g]$ with right derivatives at zero. Indeed differentiating the numerator inserts powers of $2\log|\Delta|$, dominated in each order by the moment bounds above since $|\Delta|^{2\gamma}$ is uniformly bounded. The extended coefficients of $d$ and the uniform lower bound on $K_{e^A}/N$ for small $A$ make $h,d,w_*$ jointly smooth in $(\gamma,A)$ into $C(\T)$. The integral is a bounded multilinear map from $L^1\times C(\T)^{N-1}$ to $C(\T)$, with norm at most one. Thus $T$ and $J_*$ are jointly smooth up to $\gamma=0$.

At $\gamma=0$ independence, $h=1$ and $\int d\dd\omega=0$ give $T=J_*=1$ for every small $A$. For either $Y=T$ or $Y=J_*$ write
\[
 Y(\gamma,A)-1=\gamma\int_0^1\partial_\gamma Y(s\gamma,A)\dd s .
\]
Taylor expansion in $A$ inside the integral gives a uniform $O(\gamma\|A\|^3)$ remainder. For $T$ this is in the sup norm. Its quadratic term divided by $\gamma\|A\|^2$ is a continuous function of $\gamma\in[0,g]$ and the unit direction $A/\|A\|$, with values in $C(\T)$. This family is compact. Along our sequence $r-r_*$ tends weakly to zero with total variation at most two. A finite net therefore gives uniform convergence of its integrals over this family to zero. The tangent correction is $o(\gamma\|A\|^2)$ along nonzero $A$. Since $J_*\to1$, the negative quadratic bound for $J_*$ proves the lemma after decreasing the constant. For $A=0$ apply \eqref{eq:tangent} at the constant weight, including its equality statement for densities.
\end{proof}
\subsection{Compactness as the inverse temperature tends to zero}

Suppose $\gamma_j\to0^+$ and $J_{\gamma_j}(M_j,r_j)\ge1$ for densities $r_j$. Centre $r_j$ and scale $M_j$ to largest eigenvalue one. We show, after passing to a subsequence, that $r_j\to\omega$ weakly and $M_j\to I$.

Take a joint weak limit of $(z,b_{M_j}(z))$ for $z$ of law $r_j$, using compactness of the circle and the unit sphere. Denote its law by $\eta$, its first marginal by $r$, and a subsequential matrix limit by $M\ge0$ of operator norm one. For independent copies $(z_i,b_i)$ put $L=-\log|\det(b_1,\ldots,b_N)|^2\in[0,\infty]$. Under the approximating laws,
\[
 \E\frac{1-e^{-\gamma_jL}}{\gamma_j}
 \le \frac{1-Z_{\gamma_j}(N)N^{-\gamma_j N}}{\gamma_j}
 \longrightarrow N\log N .
\]
For $R>0$, the integrand dominates $(1-e^{-\gamma_j R})\min(L,R)/(\gamma_j R)$. The truncation is continuous, also at singular matrices. Passing to product weak limits and then letting $R\to\infty$ gives $\E_{\eta^{\otimes N}}L\le N\log N$. In particular $N$ independent columns are almost surely linearly independent.

The measure $r$ has no atoms. Use four independent samples and $N-2$ further independent columns as common anchors. Write $D_{ij}$ for the absolute determinant of columns $i,j$ and the anchors. The Vandermonde formula implies the closed identity
\begin{equation}\label{eq:crdet}
 D_{12}D_{34}|z_1-z_3||z_2-z_4|
 =D_{13}D_{24}|z_1-z_2||z_3-z_4|.
\end{equation}
Indeed all single-column factors and all distances to anchors cancel, and the multiplied identity holds also at collisions. Hence it holds in the limit. An atom $a$ of mass strictly between zero and one would give positive probability to $z_1=z_2=a$, $z_3,z_4\ne a$, contradicting positivity of every determinant. Centring excludes a single atom of mass one.

The limit satisfies $\sqrt{K_M(z)}b=M^{1/2}m(z)$ almost surely. The nonzero trigonometric polynomial $K_M$ vanishes at only finitely many points since $\int K_M\dd\omega=\tr M>0$. Therefore $b=b_M(z)$ almost surely and full rank forces $M>0$. The logarithmic bound reads
\begin{equation}\label{eq:loglim}
 N(N-1)D(r)+N\int\log K_M\dd r-\log\det M\le N\log N .
\end{equation}
Here $D(r)$ is the same double integral for a probability measure. It is finite because $\log K_M$ is bounded. Steps 2--5 of Section \ref{sec:first} give the reverse bound, with equality only if $r$ is a Poisson measure. To see the scope of those steps, \eqref{eq:f3} uses only $D(r-\kappa)\ge0$ with equality only at $r=\kappa$. This holds for finite-energy measures by replacing $-\log|1-e^{it}|$ by $-\log|1-se^{it}|$ and taking $s\uparrow1$. For $s\ge1/2$ the absolute value is dominated by a constant plus the positive part of the original kernel since $|1-se^{it}|^2\ge s|1-e^{it}|^2$. Polarisation with the smooth $\kappa$ and Fourier uniqueness give the assertion. The remaining steps involve only smooth auxiliary densities. Equation \eqref{eq:f8} forces $\kappa=p_b$ when $N\ge3$, and for $N=2$ it is already a single Poisson kernel.

By centring, $r=\omega$. The factorisation in Step 2 gives constant $K_M$ since $U^\kappa=0$. Thus $K_M=\tr M$ and \eqref{eq:loglim} gives $\tr M\le N(\det M)^{1/N}$. Equality in the arithmetic--geometric mean inequality implies $M=I$ in our normalisation.

\subsection{Compactness near the interlacing exponent}

Suppose $\gamma_j\to1/2$ and $J_{\gamma_j}(M_j,r_j)\ge1$ for densities $r_j$. We have
\[
 Z_{\gamma_j}(N)N^{-\gamma_jN}
 -\sup_{0\le t\le1}|t^{2\gamma_j}-t|
 \ \le\ \int B_{M_j}\dd r_j^{\otimes N}
 \ \le\ Z_{1/2}(N)N^{-N/2}.
\]
The lower bound follows from $J_{\gamma_j}\ge1$ and $0\le B_{M_j}\le1$. The upper bound follows from Propositions~\ref{prop:half} and~\ref{prop:C2} at $\gamma=1/2$. The supremum tends to zero by uniform continuity of $(a,t)\mapsto t^a$ on $[1/2,3/2]\times[0,1]$. Continuity of the gamma quotient gives convergence of the integral to the upper bound.

Let $\tau_j$ be the increasing quantile map from $\omega$ to $r_j$. It is strictly increasing on $(0,2\pi)$ because $r_j$ has no atoms, so it preserves cyclic order. On the ordered chamber $O_N$ of Section \ref{sec:below} use the probability measure $\dd\mu=|\Delta(u)|^2\dd\omega^{\otimes N}(u)$, of mass one by \textup{(M1.4)}. Write
\[
 \Phi_j(v)=B_{M_j}(\tau_jv),\qquad \Theta_j(v)=\Phi_j(v)/|\Delta(v)|.
\]
We regard the maps on angles also as maps on the unit circle. Let $P$ be the Markov operator on $O_N$ with transition density relative to $\mu$ given by
\[
 P(u,u')=\frac{(2\pi)^N}{\kappa_N}\,
 \frac{\one_R(u,u')}{|\Delta(u)||\Delta(u')|}.
\]
Here $R$ is the symmetric interlacing relation of \eqref{eq:amgm}. For fixed $u$ its section is the sorted image of $G_1\times\cdots\times G_N$ from Lemma~\ref{lem:inter}, up to null boundaries. This gives the stated normalisation. In the notation of Metcalfe, O'Connell and Warren \cite[(6)--(8), p.~7, and (23)--(24), p.~26]{MOW08}, this is the kernel $m_1$. Indeed, with respect to $\dd u'$ the transition density is $\one_R(u,u')|\Delta(u')|/(\kappa_N|\Delta(u)|)$. The invariant measure is $\mu$. The kernel is symmetric and its squared integral against $\mu\otimes\mu$ is $((2\pi)^N/\kappa_N)^2\,2/(2N)!$ because the Vandermonde factors cancel and the two alternating orders have equal volume. Thus $P$ is self-adjoint and compact. Its eigenvalue one is simple. Indeed
$\langle h,(I-P)h\rangle$ is half the expected squared difference across an interlacing pair. Vanishing forces equality almost everywhere on $R$, and the product-neighbourhood argument following \eqref{eq:thetaeq} makes $h$ constant on the connected chamber.

The sorting identity \eqref{eq:I2} applies because $\Phi_j$ is the modulus of the transported Vandermonde times a product of single-coordinate factors and a constant. Calibrating at $\Phi=|\Delta|$ gives
\[
 \left(\frac{\int\Phi_j\dd\omega^{\otimes N}}{Z_{1/2}(N)}\right)^2
 =\langle\Theta_j,P\Theta_j\rangle
 \le\|\Theta_j\|_2^2
 =\det\left(\int b_{M_j}b_{M_j}^*\dd r_j\right)\le N^{-N}.
\]
For the identity with the determinant expand the squared determinant of the independent columns and divide by $N!$ for ordering. The matrix has trace one. The two ends of the chain tend to $N^{-N}$. Write $\Theta_j=c_j+h_j$, with $c_j=\int\Theta_j\dd\mu\ge0$ and $h_j\perp1$. Compactness and simplicity give an upper spectral bound $\lambda<1$ on the orthogonal complement of the constants. Hence
\[
 (1-\lambda)\|h_j\|_2^2
 \le\|\Theta_j\|_2^2-\langle\Theta_j,P\Theta_j\rangle\longrightarrow0.
\]
It follows that $c_j^2=\|\Theta_j\|_2^2-\|h_j\|_2^2\to N^{-N}$ and $\Theta_j\to N^{-N/2}$ in $L^2(\mu)$. On $O_N$ the measures $\mu$ and $\omega^{\otimes N}$ are equivalent. Passing to a subsequence and using symmetry gives
\[
 \Phi_j(v)\longrightarrow N^{-N/2}|\Delta(v)|
 \quad\text{for almost every }v\text{ under }\omega^{\otimes N}.
\]

\proofhead{Recovery of the coordinates}
Take four points $v_1,\ldots,v_4$ with $N-2$ common anchors $y$. For almost every such tuple the four determinants $\Phi_j(v_a,v_b,y)$ for $ab=12,34,13,24$ converge simultaneously to positive limits by Fubini. The distances between distinct images under $\tau_j$ are nonzero. Applying \eqref{eq:crdet} to the images and then to the original points gives
\[
 \frac{|\tau_jv_1-\tau_jv_2|\,|\tau_jv_3-\tau_jv_4|}
      {|\tau_jv_1-\tau_jv_3|\,|\tau_jv_2-\tau_jv_4|}
 \longrightarrow
 \frac{|v_1-v_2|\,|v_3-v_4|}{|v_1-v_3|\,|v_2-v_4|},
\]
where distances are chordal. The ratios are independent of the anchors. By Fubini fix three distinct reference points for which convergence holds for almost every fourth point. Since $\tau_j$ preserves cyclic order, there is a disk automorphism $\phi_j$ taking the three images back to the reference points. The map $S_j=\phi_j\circ \tau_j$ fixes the triple and has the same absolute cross ratios as $\tau_j$. In a real projective coordinate taking the triple to $1,\infty,0$, the displayed ratio for $S_j$ is the absolute coordinate of the fourth image. Cyclic order fixes its sign, so $S_j(v)\to v$ almost everywhere.

Transform $M_j$ by $\phi_j$ and scale it to operator norm one, calling the result $M'_j$. The transformed measures $(S_j)_*\omega$ tend weakly to $\omega$ by dominated convergence. Pass to a further subsequence with $M'_j\to M\ge0$ of norm one. By covariance $\Phi_j(v)=B_{M'_j}(S_jv)$. Away from the finite zero set of $K_M$, continuity of the positive semidefinite square root gives $b_{M'_j}(S_jv_i)\to b_M(v_i)$. If $M$ were singular, every limiting column would lie in the same proper subspace, contradicting the positive determinant limit. The formula for $B_M^2$ now yields $\prod_i K_M(v_i)=N^N\det M$ almost everywhere. Fixing all but one coordinate gives $K_M$ constant by continuity. Thus $K_M=\tr M$ and the arithmetic--geometric mean equality gives $M=I$. Centre the measures by the additional maps tending to the identity constructed above. In both compactness arguments we may finally restore determinant one while preserving convergence to $I$.

\begin{proof}[Proof of Theorem \ref{thm:windows}]
Consider the orbit of $(I,\omega)$ under simultaneous disk automorphisms and positive rescaling of the matrix. Every pair on this orbit has $J_\gamma=1$ by invariance. Suppose that for every sufficiently large $j$ there is a pair $(M_j,r_j)$ outside the orbit, with $r_j$ a density and $J_{\gamma_j}(M_j,r_j)\ge1$, for a parameter in \eqref{eq:windows} with width $1/j$. On a subsequence $\gamma_j$ tends to zero from above or to $1/2$ from either side. After taking a further subsequence and transforming the pairs as above, $r_j$ are centred and converge weakly to $\omega$, while $M_j\to I$ with $\det M_j=1$. Then $A_j=\log M_j$ is traceless and tends to zero. Apply Lemma~\ref{lem:locmat} with $g=3/4$. It gives $A_j=0$ and then $r_j=\omega$ for all sufficiently large $j$. This contradicts the choice outside the orbit. Thus some width works for all pairs. The reformulation \eqref{eq:C2om} and Proposition~\ref{prop:C2} give both claimed inequalities.

For equality in \eqref{eq:Tpp} choose $M=D_N(\nu)^{1/N}T_\nu^{-1}$ as in Proposition \ref{prop:C2}. Equality in H\"older forces $p$ proportional to $\nu K_M$, so the measure $r$ above is $p\dd x$. The orbit description gives $p=p_b$ and $K_M$ proportional to $p_b^{-(N-1)}$. Indeed under $\phi$ the new $K$ at $\phi(z)$ equals the old $K$ divided by $|1-\bar a z|^{2(N-1)}$, up to scale, and the pushed uniform density at $\phi(z)$ is proportional to $|1-\bar a z|^2$. Hence $\nu=Cp_b^N$. Conversely these weights attain equality by changing variables in the Dyson integral using the chordal transformation in Lemma \textup{M2.2} and \textup{(M2.6)}. Proposition~\ref{prop:impl} and Lemma~\ref{lem:back} give the free-energy assertion on the circle. Lemma~\textup{M2.2} transfers it and the equality cases to the line.
\end{proof}

\section{Stability at higher temperatures}\label{sec:hightemp}

Fix $N\ge1$ and $0<\gamma=\beta/2<1$. Assume $P$ is a joint probability density of finite interaction energy and finite entropy, with admissible summed density $\rho$. For two densities of equal mass set $\KL(f\Vert g)=\int f\log(f/g)$. Write $u_0=1/(2\pi)$ and denote the circular $\beta$-ensemble by $L_\gamma$. On the circle put
\[
 K=\KL(P\Vert L_\gamma),\quad M=\KL(\rho\Vert Nu_0),\qquad
 F=K-(1-\gamma)M-\gamma D(\rho).
\]
Expanding the terms shows that $F$ is exactly the deficit of \textup{(M1.6)}. It is invariant when the same M\"obius map is applied to each particle. On the line pass to the circle first. Here $M$ measures marginal relative entropy and $K$ measures joint relative entropy.

\begin{theorem}[Relative entropy after centring]\label{thm:centred}
Let $N\ge1$ and $0<\beta<2$. There are $c,\epsilon>0$, depending only on $N$ and $\beta$, such that if $F<\epsilon$, then some M\"obius map, applied to every particle, gives
\[
 \int e^{ix}\rho(x)\dd x=0,
\]
and in every frame with this property
\[
 cK\le F\le K .
\]
Here $K$ is taken in the centred frame. In particular the joint density lies within $\sqrt{2F/c}$ in $L^1$ of a transformed circular ensemble.
\end{theorem}
One can take $c=\eta/2$ with $\eta$ from \eqref{eq:eta}. The threshold $\epsilon$ in the proofs comes from a compactness argument and is not explicit. For $N\ge2$, Theorem~\ref{thm:threshold} determines the supremum $\epsilon_*$ of the thresholds for which some $c>0$ exists. The value $\epsilon_*$ itself is not one of them. The first proof uses the monotone quantity of Section~\textup{M5} and the tangent inequality \eqref{eq:tangent}. It uses neither \eqref{eq:Tpp} nor Lemma~\ref{lem:cap}.

For $N=1$, $K=M$ and $F=\gamma(M-D(\rho))$. The centred one-particle estimate $M\ge2D(\rho)$ in the main paper (Section~\textup{M8.1}, paragraph ``One particle'') gives $F\ge(\gamma/2)K$ without a smallness condition. The constant $\gamma/2$ is best possible. Indeed $M=2D(\rho)$ holds for $\rho=\frac12(p_a+p_{-a})$, $a\in\Disc$, where $M=-\log(1-|a|^4)$ takes every value in $[0,\infty)$, and for no other centred density. To see this, note that equality requires equality in Corollary~\textup{M4} for the density $2\rho$ of mass two, so $2\rho$ is a sum of two Poisson densities, and centring makes their parameters opposite. For this density $\rho(x)=p_{a^2}(2x)$, so $M=\KL(p_{a^2}\Vert u_0)=-\log(1-|a|^4)$, and $D(\rho)=\frac14\bigl(-2\log(1-|a|^2)-2\log(1+|a|^2)\bigr)$.

\subsection{The smoothed deficit}\label{sec:smoothdef}
For an admissible density $\rho$ of mass $N$ on $\T$ let $A_\gamma^\rho$ be the integral in \textup{(M5.1)} and put
\[
 G(\rho)=\gamma N\log2\pi+\log Z_\gamma(N)+\gamma D(\rho)-\log A_\gamma^\rho .
\]
For $s>0$ let $\rho_s$ be the Poisson average of $\rho$, whose Fourier coefficients are those of $\rho$ multiplied by $e^{-s|k|}$.

\begin{lemma}\label{lem:smoothdef}
For every admissible $\rho$ and every $s>0$ we have $0\le G(\rho_s)\le G(\rho)$. If $G(\rho)=0$, then $\rho/N$ is a Poisson kernel. For every $P$ as above with density $\rho$, $F\ge G(\rho)$.
\end{lemma}
\begin{proof}
In the notation of Section~\textup{M5.3}, $V_s=U^{\rho_s}$, $p_s=2\pi\rho_s/N$ and $\Phi_s=D(\rho_s)$. Hence $A_\gamma^{\rho_s}=(2\pi)^{\gamma N}Z_\gamma(N)I_s$, and the function \textup{(M5.6)} is $L(s)=-G(\rho_s)$. Section~\textup{M5.4} shows that $L$ is non-decreasing on $(0,\infty)$ with limit $0$ at infinity, and Section~\textup{M5.5} gives $L(s)\to-G(\rho)$ as $s\downarrow0$. These arguments use only the admissibility of $\rho$. This proves the first claim. If $G(\rho)=0$, then $L$ vanishes identically, and Section~\textup{M5.6}, in the case below two, gives $\int e^{-ikx}\rho\dd x=Na^k$ for all $k\ge1$ with some $a\in\Disc$. The last claim is \textup{(M5.3)}, since relative entropy is nonnegative.
\end{proof}

\subsection{A relative entropy comparison}\label{sec:entcomp}
The following entropy comparison has a finite-set counterpart in \cite[Def.~2 and Thm.~4]{AJKPV}. For a real bounded $h$ let $L_h$ be the circular ensemble tilted by $\prod_i e^{h(x_i)}$, with intensity $\rho_h$. Write $K_h=\KL(P\Vert L_h)$ and $M_h=\KL(\rho\Vert\rho_h)$. The tangent inequality \eqref{eq:tangent} with weights $e^h,e^{h+q}$ gives
\begin{equation}\label{eq:tiltmoment}
 \E_{L_h}e^{\sum_i q(x_i)}\le\left(\frac{\int e^q\rho_h}{N}\right)^N .
\end{equation}
Here $q$ is bounded and real. The case $N=1$ is an identity. Gibbs' inequality and the supremum over bounded $q$ give $K_h\ge M_h$. In particular $K\ge M$ in every frame, so
\begin{equation}\label{eq:FKD}
 F\ge\gamma(M-D(\rho)),\qquad F\ge\gamma(K-D(\rho)).
\end{equation}

\subsection{From a small deficit to small relative entropy}\label{sec:global}
\begin{proposition}\label{prop:global}
Let $P_n$ be joint densities as above on $\T^N$ with $F(P_n)\to0$ and $\int e^{ix}\rho_n\dd x=0$. Then $D(\rho_n)\to0$ and $\KL(P_n\Vert L_\gamma)\to0$.
\end{proposition}
\begin{proof}
Write $F_n=F(P_n)$, $K_n,M_n$ for the relative entropies, and $a_k(\rho_n)=\int e^{-ikx}\rho_n\dd x$.

\emph{Weak convergence.} Let $\sigma_n$ be the Poisson average of $\rho_n$ at time $s=1$. Then $|a_k(\sigma_n)|\le Ne^{-|k|}$, and $\sigma_n$ is bounded below by a positive constant that depends only on $N$. Along a subsequence $\sigma_n$ converges, with all derivatives, to a positive smooth density $\sigma$ of mass $N$. On this family $D$ and $A_\gamma^{(\cdot)}$ are continuous. By Lemma~\ref{lem:smoothdef}
\[
 0\le G(\sigma)=\lim G(\sigma_n)\le\liminf G(\rho_n)\le\lim F_n=0 ,
\]
so $\sigma/N$ is a Poisson kernel. Its first Fourier coefficient is $\lim e^{-1}a_1(\rho_n)/N=0$, so $\sigma=Nu_0$ and $a_k(\rho_n)=e^{|k|}a_k(\sigma_n)\to0$ for every $k\ne0$ along the subsequence. As every subsequence has such a further subsequence, this holds for the whole sequence. By density of trigonometric polynomials, $\rho_n/N$ converges weakly to $u_0$.

\emph{Convergence of the energy.}
Write $f_n=\rho_n/N$. For $0<r<1$, let $\theta_n=\sup_x\int_{B(x,r)}f_n$, with $B(x,r)$ the arc of angular radius $r$. Weak convergence to $u_0$ gives $\theta_n\le2r/\pi$ for all sufficiently large $n$. Indeed, cover the possible centres by finitely many arcs of radius $r/2$. Each test arc is contained in one of the corresponding arcs of radius $3r/2$, all of which have limiting mass $3r/(2\pi)$.

Let $D_r$ be the energy with continuous kernel $-\log\max(d,2r/\pi)$, where $d=|e^{ix}-e^{iy}|$. Then $D_r(f_n)\to D_r(u_0)\le D(u_0)=0$. If $v$ is the angular distance, $d\ge2v/\pi$, so the discarded kernel is bounded by $\log_+(r/v)$. For $0<v<r$, Young's inequality gives
\[
 f_n(y)\log(r/v)\le 2f_n(y)\log_+(2\pi f_n(y))+\pi^{-1}\sqrt{r/v}.
\]
Integrate against $f_n(x)\dd x\dd y$ on $v<r$. The first term costs at most $2\theta_n(\KL(f_n\Vert u_0)+1/e)$, since $-t\log t\le1/e$ on $[0,1]$. The second costs $4r/\pi$. Hence
\[
 \frac{D(\rho_n)}{N^2}\le D_r(f_n)+2\theta_n\left(\frac{M_n}{N}+\frac1e\right)+\frac{4r}{\pi}.
\]
By \eqref{eq:FKD}, $M_n\le D(\rho_n)+F_n/\gamma$. Fix $r<\pi/(8N)$, so that eventually $2N\theta_n\le1/2$. Admissibility gives $D(\rho_n)<\infty$ by Lemma~\textup{M2.1}. Moving the energy term to the left and taking the upper limit gives
\[
 \limsup_n D(\rho_n)/N^2\le \frac{8r}{\pi}(1+1/e).
\]
Let $r\downarrow0$. This proves $D(\rho_n)\to0$, and \eqref{eq:FKD} gives $K_n\le F_n/\gamma+D(\rho_n)\to0$.
\end{proof}

\subsection{A local estimate}\label{sec:localentropy}
Put $a_k=\int e^{-ikx}\rho(x)\dd x$ and $V_k=\E_{L_\gamma}|\sum_je^{ikx_j}|^2$.

\begin{lemma}\label{lem:eta}
We have
\begin{equation}\label{eq:eta}
 \eta=\inf_{k\ge2}\Bigl[1-V_k\Bigl(\frac{1-\gamma}N+\frac\gamma k\Bigr)\Bigr]>0 ,\qquad \eta\le\gamma .
\end{equation}
\end{lemma}
\begin{proof}
Take $h=0$ and $q=t\cos(kx)$ in \eqref{eq:tiltmoment}. The terms of order $t^2$ give $V_k\le N$. So the bracket is at least $\gamma(1-N/k)\ge\gamma/2$ for $k\ge2N$. The remaining strictness also follows from Lemma~\ref{lem:strictvar}. We give a direct proof to keep the stability argument independent of the Jack polynomial calculation. For fixed $k\ge2$ apply Lemma~\textup{M5.1}, in the notation of Section~\textup{M5.2}, to the power sum $p_k=\sum_iz_i^k$, for which $\langle p_k,Ep_k\rangle=kV_k$. Since $S_k^*p_k=V_k$ and $\langle z_i^{k-j},(M_i^*)^jp_k\rangle=\langle z_i^k,p_k\rangle=V_k/N$ for $1\le j\le k$,
\[
 kV_k\ge\gamma V_k^2+(1-\gamma)\frac{kV_k^2}N .
\]
This says that the bracket is nonnegative. In case of equality all omitted terms vanish. Then $M_i^*p_k=(V_k/N)z_i^{k-1}$ for every $i$ and $S_1^*p_k=0$. But $S_1^*p_k=\sum_iM_i^*p_k=(V_k/N)p_{k-1}\ne0$, a contradiction. So the bracket is positive for each of the finitely many $k$ with $2\le k<2N$. Finally $V_k\to N$ as $k\to\infty$ by the Riemann--Lebesgue lemma, so the bracket tends to $\gamma$ and $\eta\le\gamma$.
\end{proof}

Assume $K$ small and $a_1=0$. By Pinsker and $M\le K$, $|a_k|\le\sqrt{2NK}$ for $k\ne0$. All constants below may depend on $N$ and $\gamma$.

Fix $m\ge2$ and take the real polynomial $\hat h(k)=a_k/V_k$ for $2\le|k|\le m$, zero otherwise. With sums below over positive $2\le k\le m$, the expansions are
\[
 K=K_h+\sum_k |a_k|^2/V_k+O_m(K^{3/2}),\qquad
 M=M_h+\sum_k |a_k|^2/N+O_m(K^{3/2}).
\]
For the first, subtract the log normaliser $\sum_k V_k|\hat h(k)|^2+O_m(K^{3/2})$ from $\int h\rho$, using rotation invariance. For the second, write $\rho_h/(Nu_0)=1+L+R$, $L=N^{-1}\sum_{2\le|k|\le m}a_ke^{ikx}$. Differentiating the tilt gives this linear term and $\|R\|_\infty=O_m(K)$, $\int R=0$. Expand the logarithm against $\rho$. Replacing $\rho$ by $Nu_0$ against $R-L^2/2$ costs $O_m(K^{3/2})$ by Pinsker. This proves the second expansion.

Let $T=\sum_{m<k\le l}|a_k|^2/k>0$. Take real mean-zero $\phi$ with coefficients $a_k/(|k|\sqrt T)$ on $m<|k|\le l$ and zero elsewhere. Then $\int\phi\rho=2\sqrt T$ and $\int\phi^2u_0\le2/(m+1)$. The one-particle Szeg\H o bound gives $\int e^{\pm2\phi}u_0\le e^4$, hence a uniform cubic Taylor remainder. Therefore
\[
 2s\sqrt T\le M+N\log\int e^{s\phi}u_0\le K+Ns^2/(m+1)+O_N(s^3).
\]
Take $s=\sqrt{(m+1)K/N}$ and let $l\to\infty$. The tail is at most $NK/(m+1)+O_m(K^{3/2})$, also valid for zero tail or $K=0$. Using $K_h\ge M_h$ and $\eta\le\gamma$ gives
\[
 F\ge\big(\eta-\gamma N/(m+1)\big)K-O_m(K^{3/2}).
\]
Choose $m$ large, then $K$ small. So there is $K_0>0$, depending on $N$ and $\beta$, such that
\begin{equation}\label{eq:localest}
 a_1=0,\quad K\le K_0\quad\Longrightarrow\quad F\ge\tfrac\eta2K .
\end{equation}

\subsection{Proof of Theorem \ref{thm:centred}}\label{sec:centredproof}
\emph{Centring.} Let $p$ be a probability density on $\T$ and, for $a\in\Disc$,
\[
 \Psi(a)=\int\frac{\xi-a}{1-\bar a\xi}\,p(x)\dd x,\qquad\xi=e^{ix}.
\]
As $a$ tends to a point $\zeta$ of the unit circle, the integrand tends to $-\zeta$ uniformly off any arc around $\zeta$, and short arcs carry uniformly small mass. So $\Psi$ extends continuously to the closed disk with $\Psi(\zeta)=-\zeta$ on the circle. By degree it has a zero in $\Disc$. This is the conformal centring argument of \cite[Cor.~6, $n=2$]{Lau20}. Hence $\rho$ has a centred frame, and $F$ is the same in all frames.

\emph{The estimate.} $F\le K$ holds in every frame, because $M\ge0$ and $D(\rho)\ge0$. Suppose that for no $\epsilon>0$ the condition $F<\epsilon$ implies $K\le K_0$ in all centred frames. Then there are $P_n$ with $a_1(\rho_n)=0$, $F(P_n)\to0$ and $\KL(P_n\Vert L_\gamma)>K_0$. This contradicts Proposition~\ref{prop:global}. So such an $\epsilon$ exists, and \eqref{eq:localest} gives $F\ge cK$ with $c=\eta/2$. Pinsker's inequality gives the $L^1$ bound. \qed

\proofhead{A second proof, formalised in Lean}
Here is the argument in the companion files \cite{archive}. It gives $c(K+M)\le F$ for small $F$, with no specified value of $c$. Centred frames exist and $F\le K$ holds, as in the first proof. The key is to keep a square from the first test in \textup{(M5.5)}. In the notation of Section~\textup{M5.4} put $\delta=1-\gamma$, $v=T_1$ and $B=\sum_i v(z_i)$. In a centred frame $u_1=w_1=0$. Replace the first tests by
\[
 u_1=\frac{\delta B}{N+1},\qquad v_{i1}=v(z_i)-\frac{\gamma B}{N+1}.
\]
The terms containing $S_1$ cancel. The gain in the integrand on the left of \textup{(M5.5)} is
\[
 \frac{\gamma\delta}{(N+1)^2}\bigl(2(N+1)-\delta-N\gamma\bigr)|B|^2 .
\]
The coefficient is positive since $\delta+N\gamma\le N$. For $1\le s\le2$ the tilt of $L_\gamma$ is bounded above and below by positive constants depending only on $N,\gamma$, by the Poisson kernel bounds and $|V_s|\le-N\log(1-e^{-s})$. Thus \textup{(M5.7)} and the proof of monotonicity give $L'(s)\ge C\int |B|^2\dd L_\gamma$ for some $C>0$.

This integral controls $\int |v|^2\dd\omega$. Indeed, let $B_i$ denote $B$ with $z_i$ replaced by an extra point $y$. Then $Nv(y)=\sum_i B_i-(N-1)B$. Square and integrate against $\omega^{N+1}$ times the minimum of the original ensemble density and its $N$ replacements. The weight is positive off the diagonals. By rotation its integral in the $z_i$ is a positive constant independent of $y$. Each square on the right is bounded in integral by $\int |B|^2\dd L_\gamma$. Now $zv=1-b(0)/b(z)$ and $p_s=|b|^2$, so
\[
 \left|\int z^k p_s\dd\omega\right|
 =\left|\int z^k\overline{zv}\,p_s\dd\omega\right|
 \le \|p_s\|_\infty\|v\|_{L^2(\omega)}\qquad(k\ge1).
\]
Indeed the difference integrates to zero by analyticity of $z^k b$ and its zero at the origin. The left side is $e^{-ks}|m_k|/N$. Thus $|m_k|^2\le C_kL'(s)$ for $1\le s\le2$. As $\int_1^2L'=L(2)-L(1)\le-L(1)\le F$ by Lemma~\ref{lem:smoothdef}, integration over $[1,2]$ gives $|m_k|^2\le C_kF$ for each fixed mode of the original density.

Put $\Sigma=K+M$. If the estimate failed for every $c=\epsilon=1/n$, there would be centred data with $F<1/n$ and $nF<\Sigma$, so that $\Sigma>0$, $F\to0$ and $F/\Sigma\to0$. Write $a=N/(2\pi)$ and $\lambda=(\rho-a)\dd x$. Both $\lambda$ and $\lambda/\sqrt\Sigma$ tend weakly to zero by the mode bounds and trigonometric approximation. Their total variations are bounded by $2N$ and $\sqrt{2N}$ respectively, the latter by Pinsker. Set
\[
 E=\E_\gamma\prod_i(\rho(x_i)/a)-1 .
\]
The linear terms vanish by uniformity. In every higher term divide two signed factors by $\sqrt\Sigma$. Approximation of the continuous ensemble density by sums of products now gives $E/\Sigma\to0$. Comparing $P$ with the normalised product tilt gives $M-K\le\log(1+E)\le E$. (Section~\ref{sec:entcomp} gives $M\le K$ directly. The present step does not use the tangent inequality.)

Likewise $D(\rho)/\Sigma\to0$. The kernel has mean zero, so we may use $\lambda$ in both slots. For $d=|e^{ix}-e^{iy}|$ and the continuous kernel $-\log\max(d,r)$ the assertion follows as above. To bound the remainder put $\phi(u)=u\log(u/a)-u+a$, $A=\int |1-e^{ix}|^{-1/2}\dd x$ and $b_r=\sup_z\int_{d(z,y)<r}\rho(y)\dd y$. The absolute error is at most
\[
 2M(16aA\sqrt r+2b_r).
\]
Indeed put $\Lambda=\log_+(r/d)$ and $u=\rho(x)$, $w=\rho(y)$, and work on $d<r$. When $u,w\le4a$, the bound $(u-a)^2\le10a\phi(u)$ in both variables and $\Lambda\le 2\sqrt{r/d}$ give $|u-a|\,|w-a|\Lambda\le10a(\phi(u)+\phi(w))\sqrt{r/d}$. When $u>4a$ use $|u-a|\le u$, $|w-a|\le w+a$, $u\le4\phi(u)$ and Young's inequality $w\Lambda\le2\phi(w)+2a e^{\Lambda/2}$. They give
\[
 |u-a|\,|w-a|\Lambda\le 2u\phi(w)+16a\phi(u)\sqrt{r/d}.
\]
For $w>4a$ interchange the variables. In every case the left side is at most the sum of the last bound and its interchange. Integrate, using $\int\phi(\rho)=M$. Weak convergence to uniform mass makes $\limsup b_r$ tend to zero with $r$, by the same finite covering as in Section~\ref{sec:global}.

Finally $\gamma\Sigma=2F+2\gamma D(\rho)+(2-\gamma)(M-K)$. Dividing by $\Sigma$ gives $\gamma\le0$, a contradiction. Pinsker and change of variables give the distance estimate in the original coordinates.

\subsection{The critical threshold}\label{sec:threshold}
How small must the deficit be in Theorem~\ref{thm:centred}? For $N\ge2$ the answer is an explicit number. For $n\ge1$ call a probability density $Q$ on $\T^n$ an \emph{$n$-particle law} if it has finite interaction energy, finite entropy and an admissible summed density $r$. Write
\begin{equation}\label{eq:Fn}
 F(Q)=2\gamma\,\E_QH_n+\Ent(Q)-\gamma D(r)-(1-\gamma)\Ent(r)+c_n ,
\end{equation}
with $c_n=c_n(\beta)$ from \textup{(M1.5)}. This is the deficit of \textup{(M1.6)} for $n$ particles. So $F(Q)\ge0$ by Theorem~\textup{M3}, and $F(P)=F$ when $n=N$. Call a pair $(P,\rho)$, where $P$ is a law of $N$ particles on the circle with summed density $\rho$, \emph{centred} if $\int e^{ix}\rho(x)\dd x=0$. For $1\le k\le N-1$ put
\begin{equation}\label{eq:epsk}
 \epsilon_k=c_N-c_k-c_{N-k}-\log\binom Nk,\qquad \epsilon_*=\epsilon_1 .
\end{equation}
Proposition~\ref{prop:twoclusters} shows that $\epsilon_k$ is the limiting deficit of the symmetrised law when $k$ of the particles move far from the other $N-k$ in the hyperbolic sense and the two groups independently follow M\"obius images of their own circular ensembles. As $c_1=\gamma\log2\pi$,
\begin{equation}\label{eq:epsstar}
 \epsilon_*=\log\frac{\Gamma(1+\gamma N)}{\Gamma(1+\gamma(N-1))\,\Gamma(1+\gamma)}
   +(1-\gamma)\log\frac{N^N}{(N-1)^{N-1}}-\log N .
\end{equation}
For two particles the duplication formula gives $\epsilon_*=\log\bigl(2\Gamma(\gamma+\tfrac12)/(\sqrt\pi\,\Gamma(\gamma+1))\bigr)$.

\begin{theorem}[The critical threshold]\label{thm:threshold}
Let $N\ge2$ and $0<\beta<2$.
\begin{enumerate}
\item $0<\epsilon_*=\min_k\epsilon_k\le(1-\gamma)\log(N+1)$.
\item Let $0\le\epsilon<\epsilon_*$ and $\chi=\epsilon_*-\epsilon$. Every centred pair with $F\le\epsilon$ satisfies $K\le K_*$, where
\begin{equation}\label{eq:Kstar}
\begin{gathered}
 K_*=16N^2(J\lambda+9)+\frac{16\epsilon}{\gamma},\qquad
 J=\Bigl\lceil\frac{32N^2}{\theta_*}\Bigr\rceil,\\
 \lambda=\max\Bigl\{\frac{16\log(N+1)}{\gamma\theta_*},\frac{16\gamma N^22^{N^2/2}}{\chi}\Bigr\},\qquad
 \theta_*=\Bigl(\frac{\chi}{12\log(N+1)}\Bigr)^2 .
\end{gathered}
\end{equation}
Hence there is $c>0$, depending only on $N$, $\beta$ and $\epsilon$, such that $cK\le F\le K$ for all centred pairs with $F\le\epsilon$.
\item There are centred pairs $(P_n,\rho_n)$ with $F(P_n)<\epsilon_*$, $F(P_n)\to\epsilon_*$ and $K(P_n)\to\infty$. So for no $c>0$ does $cK\le F$ hold for all centred pairs with $F<\epsilon_*$.
\end{enumerate}
\end{theorem}

Thus the estimate $cK\le F$ of Theorem~\ref{thm:centred} holds for all centred pairs with $F\le\epsilon$, with some $c>0$, exactly when $\epsilon<\epsilon_*$. In this sense $\epsilon_*$ is the critical threshold. Of Theorems~\ref{thm:centred} and~\ref{thm:threshold}, only the first is formalised in Lean. The second is proved here on paper.

\proofhead{Remarks}
(1) In (b) one can take $c=\min\{c',\epsilon'/K_*\}$, where $c',\epsilon'$ are the constants of Theorem~\ref{thm:centred}. This value is not explicit because $\epsilon'$ is not. The number $K_*$ is explicit but far from optimal. Since $\chi\le\log(N+1)$, it is at most $C\chi^{-4}$ with $C$ depending on $N$ and $\gamma$. Taking $\epsilon=F$ in (b) we get, for every centred pair with $F<\epsilon_*$ and $K>0$,
\[
 \epsilon_*-F\le(C/K)^{1/4}.
\]
In the examples for (c) below, $\epsilon_*-F$ is comparable to $e^{-K/2}$. We do not know the optimal rate.

(2) By Lemma~\ref{lem:epsk}, $\epsilon_*$ increases with $N$ and stays below $1-\gamma+\gamma\log\gamma-\log\Gamma(1+\gamma)$, its limit as $N\to\infty$. It tends to zero as $\beta\to2$. At $\beta=2$ every density $kp_a+(N-k)p_b$ already occurs among the equality cases of Theorem~\textup{M2}. Some values, rounded to four decimals:
\begin{center}\small
\begin{tabular}{c|ccccc}
 $N$ & $\gamma=0.1$ & $0.25$ & $0.5$ & $0.75$ & $0.9$\\\hline
 $2$ & $0.5689$ & $0.4223$ & $0.2416$ & $0.1069$ & $0.0402$\\
 $3$ & $0.6470$ & $0.4682$ & $0.2616$ & $0.1143$ & $0.0427$\\
 $4$ & $0.6765$ & $0.4834$ & $0.2676$ & $0.1164$ & $0.0434$\\
 $8$ & $0.7079$ & $0.4974$ & $0.2727$ & $0.1181$ & $0.0440$\\
 $\infty$ & $0.7196$ & $0.5017$ & $0.2742$ & $0.1186$ & $0.0442$
\end{tabular}
\end{center}

(3) The positivity of $\epsilon_k$ is a strict superadditivity of the constants $c_n-\log n!$. In the concentration compactness method of Lions \cite{Lio84}, strict inequalities of this type exclude splitting of minimising sequences. Here they show that, for each $\epsilon<\epsilon_*$, the centred laws with $F\le\epsilon$ have bounded relative entropy. For the stability of the Sobolev inequality, K\"onig \cite{Kon25} compares the optimal constant with the value given by two separated optimisers.

\begin{lemma}\label{lem:epsk}
For $x>0$ let
\[
 \alpha(x)=\log\Gamma(1+\gamma x)-x\log\Gamma(1+\gamma)+(1-\gamma)x\log x-\log\Gamma(1+x),
\]
and $\alpha(0)=0$. Then $\alpha$ is continuous on $[0,\infty)$ and strictly convex, $\alpha(1)=0$ and $\epsilon_k=\alpha(N)-\alpha(k)-\alpha(N-k)$. Consequently $\epsilon_k=\epsilon_{N-k}$, $0<\epsilon_1<\epsilon_2<\dots<\epsilon_{\lfloor N/2\rfloor}$, the number $\epsilon_*=\alpha(N)-\alpha(N-1)$ increases strictly with $N$, and
\[
 \lim_{N\to\infty}\epsilon_*=1-\gamma+\gamma\log\gamma-\log\Gamma(1+\gamma).
\]
Moreover $\epsilon_k\le(1-\gamma)\log(N+1)$.
\end{lemma}
\begin{proof}
Since $c_n=\gamma n\log2\pi+\log n!+\alpha(n)$, the formula for $\epsilon_k$ follows from \eqref{eq:epsk}. Let $\psi=(\log\Gamma)'$ and $p(x)=x^2\psi'(1+x)$. With $w(t)=t/(e^t-1)$ we have $\psi'(1+x)=\int_0^\infty e^{-xt}w(t)\dd t$. As $w(0)=1$ and $w'(0)=-\frac12$, two integrations by parts give
\[
 p(x)=x-\tfrac12+\int_0^\infty e^{-xt}w''(t)\dd t\qquad(x>0).
\]
Now $w(t)=\frac t2\coth\frac t2-\frac t2$ and $(y\coth y)''=2(y\coth y-1)/\sinh^2y>0$, so $w''>0$. Hence $p$ is strictly convex, $p'<1$ and $p(0)=0$. Therefore
\[
 x^2\alpha''(x)=p(\gamma x)+(1-\gamma)x-p(x)>0 .
\]
So $\alpha$ is strictly convex, and $\alpha(x)\to0$ as $x\to0$. A strictly convex function that vanishes at zero satisfies $\alpha(k)<(k/N)\alpha(N)$ for $0<k<N$. Adding this for $k$ and $N-k$ gives $\epsilon_k>0$. The function $k\mapsto\alpha(k)+\alpha(N-k)$ is strictly convex and symmetric about $N/2$, so it decreases strictly on $[0,N/2]$. This gives the ordering. Convexity also shows that $\alpha(N)-\alpha(N-1)$ increases with $N$. By Stirling's formula $\log\Gamma(1+\gamma N)-\log\Gamma(1+\gamma(N-1))=\gamma\log(\gamma N)+o(1)$ and $N\log N-(N-1)\log(N-1)=\log N+1+o(1)$. Insert this in \eqref{eq:epsstar} for the limit.

For the upper bound fix $k$, put $m=N-k$ and regard $\epsilon_k$ as a function $h$ of $\gamma\in[0,1]$. Then $h(1)=0$ and $\gamma^2h''(\gamma)=p(\gamma N)-p(\gamma k)-p(\gamma m)\ge0$, because the convex function $p$ with $p(0)=0$ is superadditive. So $h$ is convex and $h(\gamma)\le(1-\gamma)h(0)$. Finally $e^{-h(0)}=\binom Nk(k/N)^k(m/N)^m$ is the largest of the $N+1$ point probabilities of a binomial law with parameters $N$ and $k/N$. So it is at least $1/(N+1)$.
\end{proof}

The proof of (b) cuts the circle at a scale where few particles sit and the two sides hardly interact. Two identities describe the cut.

\begin{lemma}[Occupation numbers]\label{lem:mix}
Let $P$ be a symmetric $N$-particle law with summed density $\rho$. Let $I\subset\T$ be an arc and $\nu(x)$ the number of indices $i$ with $x_i\in I$. Put $\theta_j=\PP(\nu=j)$. Sums over $j$ run over the $j$ with $\theta_j>0$. For these $j$ let $P_j$ be $P$ conditioned on $\{\nu=j\}$ and $\rho_j$ its summed density. Then each $P_j$ is a symmetric $N$-particle law, $\rho_j\le\rho/\theta_j$, and
\begin{equation}\label{eq:occmix}
 F(P)=\sum_j\theta_jF(P_j)+\sum_j\theta_j\log\theta_j
   +\gamma\sum_j\theta_jD(\rho_j-\rho)+(1-\gamma)\sum_j\theta_j\KL(\rho_j\Vert\rho).
\end{equation}
The last two sums are nonnegative.
\end{lemma}
\begin{proof}
The events $\{\nu=j\}$ are symmetric and disjoint. So $P=\sum_j\theta_jP_j$, where the $P_j\le P/\theta_j$ are symmetric with disjoint supports. Each has finite energy and entropy, since $H_N$ is bounded below and $P\log P$ is integrable. Therefore $\E_PH_N=\sum_j\theta_j\E_{P_j}H_N$, $\Ent(P)=\sum_j\theta_j(\log\theta_j+\Ent(P_j))$ and $\rho=\sum_j\theta_j\rho_j$. As $D$ is a quadratic form that is finite on admissible densities, $\sum_j\theta_jD(\rho_j)-D(\rho)=\sum_j\theta_jD(\rho_j-\rho)$. Likewise $\sum_j\theta_j\Ent(\rho_j)-\Ent(\rho)=\sum_j\theta_j\KL(\rho_j\Vert\rho)$. Insert these in \eqref{eq:Fn}. The quadratic form is nonnegative on differences of admissible densities, since \textup{(M2.1)} holds for them too.
\end{proof}

\begin{lemma}[Splitting]\label{lem:split}
Let $1\le k\le N-1$ and $m=N-k$. Let $Q$ be a symmetric $N$-particle law with summed density $r$ that has exactly $k$ particles in the arc $I$ almost surely. Put $q=\binom NkQ$ on $I^k\times(\T\setminus I)^m$, with variables $(x,y)$. Let $q'$ and $q''$ be its marginals in $x$ and in $y$, and
\[
 \mathcal I=\KL(q\Vert q'\otimes q''),\qquad C(x,y)=\sum_{i\le k,\ j\le m}\ell(x_i,y_j).
\]
Then $q'$ and $q''$, extended by zero, are symmetric $k$- and $m$-particle laws with summed densities $r\one_I$ and $r\one_{\T\setminus I}$, and
\begin{equation}\label{eq:split}
 F(Q)=F(q')+F(q'')+\epsilon_k+\mathcal I+2\gamma\bigl(\E_qC-\E_{q'\otimes q''}C\bigr).
\end{equation}
\end{lemma}
\begin{proof}
The support of $Q$ is the disjoint union of $\binom Nk$ sets, one for each choice of the particles in $I$, and $Q$ takes the same values on each by symmetry. So $q$ is a probability density and $\Ent(Q)=\Ent(q)-\log\binom Nk$. The chain rule gives $\Ent(q)=\Ent(q')+\Ent(q'')+\mathcal I$. Relative to the uniform probability on $I^k\times(\T\setminus I)^m$ this is a sum of three nonnegative relative entropies with finite total, so each term is finite. Next $\E_QH_N=\E_{q'}H_k+\E_{q''}H_m+\E_qC$. Each term is bounded below, hence finite. The densities $r\one_I$ and $r\one_{\T\setminus I}$ are admissible, $\Ent(r)=\Ent(r\one_I)+\Ent(r\one_{\T\setminus I})$ and
\[
 D(r)=D(r\one_I)+D(r\one_{\T\setminus I})+2\iint_{I\times(\T\setminus I)}\ell(x,y)r(x)r(y)\dd x\dd y .
\]
The last integral is $\E_{q'\otimes q''}C$, since the one-particle densities of $q'$ and $q''$ are $r\one_I/k$ and $r\one_{\T\setminus I}/m$. Insert all this in \eqref{eq:Fn} for $Q$, $q'$ and $q''$ and use \eqref{eq:epsk}.
\end{proof}

Throughout let $\varsigma(x)=|\sin(x/2)|=\frac12|1-e^{ix}|$ and $I_t=\{x:\varsigma(x)<t\}$.

\begin{lemma}[Logarithmic cut-off]\label{lem:cutoff}
Let $0<r_1<r_2<1$, $\lambda=\log(r_2/r_1)$ and
\[
 \varphi(x)=\min\bigl\{1,\max\{0,\lambda^{-1}\log(r_2/\varsigma(x))\}\bigr\}.
\]
If $\sigma$ is the difference of two admissible densities of equal mass, then $D(\sigma)\ge\lambda\bigl(\int\varphi\sigma\dd x\bigr)^2$.
\end{lemma}
\begin{proof}
The function $\varphi$ is Lipschitz, equal to one where $\varsigma\le r_1$ and to zero where $\varsigma\ge r_2$. Its Fourier series $\sum_j\hat\varphi(j)e^{ijx}$ converges absolutely. Let $a_j=\int\sigma e^{-ijx}\dd x$, so that $a_0=0$ and $D(\sigma)=\sum_{j\ge1}|a_j|^2/j$ by \textup{(M2.1)} for differences. Then
\[
 \Bigl(\int\varphi\sigma\dd x\Bigr)^2=\Bigl(\sum_{j\ne0}\hat\varphi(j)\overline{a_j}\Bigr)^2
 \le4\sum_{j\ge1}j|\hat\varphi(j)|^2\,D(\sigma).
\]
The sum on the right is $(4\pi)^{-1}$ times the Dirichlet integral over $\Disc$ of the harmonic extension of $\varphi$. By Dirichlet's principle that integral is at most the one of $\Phi(z)=\min\{1,\max\{0,\lambda^{-1}\log(2r_2/|1-z|)\}\}$, which has the same boundary values. Now $|\nabla\Phi|=1/(\lambda|1-z|)$ for $2r_1<|1-z|<2r_2$, and $\nabla\Phi=0$ elsewhere. The disk lies in a half plane with the point $1$ on its boundary. In polar coordinates around $1$ the Dirichlet integral of $\Phi$ is therefore at most $\pi\int_{2r_1}^{2r_2}\dd t/(\lambda^2t)=\pi/\lambda$. So the sum is at most $1/(4\lambda)$.
\end{proof}

\begin{lemma}[Variance of the occupation number]\label{lem:occ}
In Lemma~\ref{lem:mix} let $I=I_t$ with $r_1<t<r_2$ as in Lemma~\ref{lem:cutoff}, and let $\vartheta\ge\int_{\{r_1<\varsigma<r_2\}}\rho$. Then
\[
 \Var_P(\nu)\le\frac{2\bigl(F(P)+\log(N+1)\bigr)}{\gamma\lambda}+8N\vartheta .
\]
\end{lemma}
\begin{proof}
The mass in question is at most $N$, so we may assume $\vartheta\le N$. Since $F(P_j)\ge0$ and $\sum_j\theta_j\log\theta_j\ge-\log(N+1)$, \eqref{eq:occmix} gives $\gamma\sum_j\theta_jD(\rho_j-\rho)\le F(P)+\log(N+1)$. Let $\bar\nu=\int_I\rho$ be the mean of $\nu$, and $\vartheta_j=\int_{\{r_1<\varsigma<r_2\}}\rho_j$. Then $\sum_j\theta_j\vartheta_j\le\vartheta$. The functions $\varphi$ and $\one_I$ differ only on $\{r_1<\varsigma<r_2\}$, by at most one, and $\int_I(\rho_j-\rho)=j-\bar\nu$. So Lemma~\ref{lem:cutoff} gives $D(\rho_j-\rho)\ge\lambda(|j-\bar\nu|-b_j)_+^2$ with $b_j=\vartheta_j+\vartheta\le2N$. Hence
\[
 \Var_P(\nu)=\sum_j\theta_j(j-\bar\nu)^2\le2\sum_j\theta_j(|j-\bar\nu|-b_j)_+^2+2\sum_j\theta_jb_j^2 ,
\]
and $\sum_j\theta_jb_j^2\le2N\sum_j\theta_jb_j\le4N\vartheta$.
\end{proof}

\begin{lemma}[A cut with weak interaction]\label{lem:cut}
For $\varsigma(x)<\varsigma(y)$ put $w(x,y)=-\log\bigl(1-\varsigma(x)/\varsigma(y)\bigr)$. Let $0<r_1<r_2<1$ and $\lambda=\log(r_2/r_1)$.
\begin{enumerate}
\item For every density $\rho$ of mass $N$ there is $t\in(r_1,r_2)$ with
\[
 \iint_{I_t\times(\T\setminus I_t)}w(x,y)\rho(x)\rho(y)\dd x\dd y\le\frac{N^2}{\lambda}.
\]
\item In Lemma~\ref{lem:split} with $I=I_t$, for any $0<t<1$,
\[
 \mathcal I+2\gamma\bigl(\E_qC-\E_{q'\otimes q''}C\bigr)\ge-4\gamma\,2^{N^2/2}\iint_{I\times(\T\setminus I)}w(x,y)r(x)r(y)\dd x\dd y .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Average the left side over $t$ with respect to the probability measure $\dd t/(\lambda t)$ on $(r_1,r_2)$. For fixed $x,y$ with $u=\varsigma(x)/\varsigma(y)<1$ the set of $t$ with $\varsigma(x)<t\le\varsigma(y)$ has measure at most $\lambda^{-1}\log(1/u)$. Since $-\log(1-u)\le u/(1-u)$ and $-\log u\le(1-u)/u$, we have $w\log(1/u)\le1$. So the average is at most $N^2/\lambda$.

(b) For $x\in I$ and $y\notin I$ let $\kappa(x,y)=|e^{ix}-e^{iy}|/|1-e^{iy}|$ and $u=\varsigma(x)/\varsigma(y)<1$. The triangle inequality gives $1-u\le\kappa\le1+u$. Write $C=C_1+C'$ with
\[
 C_1=-k\sum_j\log|1-e^{iy_j}|,\qquad C'=-\sum_{i,j}\log\kappa(x_i,y_j).
\]
Here $C_1$ is bounded, as $\varsigma(y_j)\ge t$, and depends only on $y$. It has the same mean under $q$ and under $q'\otimes q''$, so $C$ may be replaced by $C'$ on the left. Write $\E_0$ for the expectation under $q'\otimes q''$ and $W=\sum_{i,j}w(x_i,y_j)$. We may assume $\E_0W<\infty$. The function $-2\gamma C'$ is bounded above by
\[
 Z=2\gamma\sum_{i,j}\log\bigl(1+u(x_i,y_j)\bigr)\le2\gamma km\log2\le\tfrac12N^2\log2 ,
\]
and $C'$ is integrable under $q$. Gibbs' variational inequality for the relative entropy $\mathcal I$ gives
\[
 \mathcal I+2\gamma\,\E_qC'\ge-\log\E_0e^{-2\gamma C'}\ge-\E_0(e^Z-1)\ge-2^{N^2/2}\E_0Z\ge-2^{N^2/2}\,2\gamma\,\E_0W .
\]
We used $e^Z-1\le Ze^Z$ and $\log(1+u)\le u\le w$. Also $-2\gamma\E_0C'=2\gamma\E_0\sum_{i,j}\log\kappa(x_i,y_j)\ge-2\gamma\E_0W$. Finally $\E_0W=\iint_{I\times(\T\setminus I)}w\,r(x)r(y)\dd x\dd y$, because $x$ and $y$ are independent under $\E_0$.
\end{proof}

\begin{proposition}[Concentration costs $\epsilon_*$]\label{prop:conc}
Let $0<\chi\le\epsilon_*$, let $\theta_*,J,\lambda$ be as in \eqref{eq:Kstar} and $r_*=\frac13e^{-J\lambda}$. Let $(P,\rho)$ be a centred pair such that for some $x_0$ the arc $\{x:\varsigma(x-x_0)<r_*\}$ has $\rho$-mass at least $\frac34$. Then $F(P)\ge\epsilon_*-\frac23\chi$.
\end{proposition}
\begin{proof}
Symmetrising $P$ keeps $\rho$ and $\E_PH_N$ and does not increase $\Ent(P)$. So we may assume that $P$ is symmetric. Rotate so that $x_0=0$. We may also assume $F(P)<\epsilon_*$. Then $F(P)\le\log(N+1)$ by Lemma~\ref{lem:epsk}, which also gives $\theta_*\le1/144$.

\emph{Scales.} The $J$ sets $\{\frac13e^{-(j+1)\lambda}<\varsigma<\frac13e^{-j\lambda}\}$, $0\le j<J$, are disjoint. So one of them has $\rho$-mass at most $\vartheta=N/J\le\theta_*/(32N)$. Let $r_1<r_2$ be its two radii. Then $\log(r_2/r_1)=\lambda$. Choose $t$ by Lemma~\ref{lem:cut}(a) and put $I=I_t$.

\emph{The occupation number.} By Lemma~\ref{lem:occ} and the choice of $\lambda$ and $J$,
\[
 \Var_P(\nu)\le\frac{4\log(N+1)}{\gamma\lambda}+8N\vartheta\le\frac{\theta_*}2 .
\]
If $\nu'$ is an independent copy of $\nu$, then $\Var(\nu)=\frac12\E(\nu-\nu')^2\ge\frac12\PP(\nu\ne\nu')\ge\frac12(1-\max_j\theta_j)$. So there is $j_0$ with $\theta_{j_0}\ge1-\theta_*\ge\frac34$. As $r_*\le r_1<t$, the arc $I$ contains the given arc, and $\bar\nu\ge\frac34$. If $j_0=0$, then $\Var(\nu)\ge\theta_0\bar\nu^2\ge(\frac34)^3$, which exceeds $\theta_*/2$. On $I$ we have $\re e^{ix}=1-2\varsigma(x)^2\ge\frac79$. Centring gives $0\ge\frac79\bar\nu-(N-\bar\nu)$, that is $\bar\nu\le\frac9{16}N\le N-\frac78$. If $j_0=N$, then $\Var(\nu)\ge\frac34(\frac78)^2$, again too large. So $1\le j_0\le N-1$.

\emph{Conclusion.} Put $\theta=\theta_{j_0}$. By \eqref{eq:occmix} and $F(P_j)\ge0$,
\[
 F(P)\ge\theta F(P_{j_0})+\sum_j\theta_j\log\theta_j .
\]
The law $P_{j_0}$ has exactly $j_0$ particles in $I$, and its summed density is at most $\rho/\theta$. Apply Lemma~\ref{lem:split} to it. Since $F(q'),F(q'')\ge0$, Lemma~\ref{lem:cut} and the choice of $\lambda$ give
\[
 F(P_{j_0})\ge\epsilon_{j_0}-\frac{4\gamma\,2^{N^2/2}N^2}{\theta^2\lambda}\ge\epsilon_*-\frac{\chi}{4\theta^2},
 \qquad\text{so}\qquad\theta F(P_{j_0})\ge\theta\epsilon_*-\frac\chi3 .
\]
Let $\theta'=1-\theta\le\theta_*$. The entropy of $(\theta_j)$ is at most $-\theta'\log\theta'-(1-\theta')\log(1-\theta')+\theta'\log N\le\frac2e\sqrt{\theta'}+\theta'+\theta'\log N$, and $\theta'\epsilon_*\le\theta'\log(N+1)$. Since $\theta'\le\sqrt{\theta'}$ and $\frac2e+1<2\log3\le2\log(N+1)$,
\[
 F(P)\ge\epsilon_*-\frac\chi3-4\sqrt{\theta_*}\log(N+1)=\epsilon_*-\frac{2\chi}3 . \qedhere
\]
\end{proof}

\begin{lemma}[Spread densities]\label{lem:spread}
Let $N\ge2$ and $0<r\le1$, and let $(P,\rho)$ be a pair such that every arc of length $2r$ has $\rho$-mass at most $\frac34$. Then
\[
 K\le16N^2\Bigl(\log\frac{\pi}{2r}+8\Bigr)+\frac{16F}{\gamma}.
\]
\end{lemma}
\begin{proof}
Let $v\in[0,\pi]$ be the arc distance of $x$ and $y$. Then $|e^{ix}-e^{iy}|\ge2v/\pi$, so $\ell\le\log\frac\pi{2r}+\log_+(r/v)$. The inequality $st\le s\log s-s+e^t$ with $s=\rho(y)$, $t=\frac45\log(r/v)$ gives
\[
 \rho(y)\log\frac rv\le\frac54\Bigl(\rho(y)\log_+\rho(y)+(r/v)^{4/5}\Bigr)\qquad(v<r).
\]
Integrate against $\rho(x)$ over $v<r$. In the first term the mass of $\rho$ within distance $r$ of $y$ is at most $\frac34$. In the second $\int_{v<r}(r/v)^{4/5}\dd y=10r$. Also $\int\rho\log_+\rho\le\Ent(\rho)+2\pi/e$ and $\Ent(\rho)=M+N\log(N/2\pi)$. Hence
\[
 D(\rho)\le B+\tfrac{15}{16}M,\qquad B=N^2\log\frac\pi{2r}+N\log N+3+13N\le N^2\Bigl(\log\frac\pi{2r}+8\Bigr).
\]
By \eqref{eq:FKD}, $M\le D(\rho)+F/\gamma$. As $D(\rho)$ is finite this gives $D(\rho)\le16B+15F/\gamma$, and then $K\le D(\rho)+F/\gamma\le16B+16F/\gamma$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:threshold}\,\textup{(a)} and \textup{(b)}]
(a) is part of Lemma~\ref{lem:epsk}. For (b) let $(P,\rho)$ be centred with $F\le\epsilon$. If an arc $\{\varsigma(x-x_0)<r_*\}$ had mass at least $\frac34$, Proposition~\ref{prop:conc} would give $F\ge\epsilon_*-\frac23\chi>\epsilon$. An arc of length $4r_*$ lies in such a set. So Lemma~\ref{lem:spread} applies with $r=2r_*$. As $\log(\pi/(4r_*))=\log(3\pi/4)+J\lambda\le J\lambda+1$, we get $K\le K_*$.

Let $c',\epsilon'$ be the constants of Theorem~\ref{thm:centred}. If $F<\epsilon'$, then $F\ge c'K$. Otherwise $F\ge\epsilon'\ge(\epsilon'/K_*)K$. Recall that $F\le K$ in every frame.
\end{proof}

\begin{proposition}[Two clusters]\label{prop:twoclusters}
Let $1\le k\le N-1$, $m=N-k$ and $a,b\in\Disc$. Let $P'_a$ be the image of the circular ensemble of $k$ particles under a disk automorphism that takes $0$ to $a$, applied to every particle. Let $P''_b$ be the same for $m$ particles and $b$, and $P_{a,b}$ the symmetrisation of $P'_a\otimes P''_b$. Then $P_{a,b}$ is an $N$-particle law with summed density $kp_a+mp_b$. Put
\[
 \tau=\frac{(1-|a|^2)(1-|b|^2)}{|1-\bar ab|^2},\qquad
 X_s=\tfrac12\Bigl((s-1)\tau+\sqrt{4s\tau+(1-s)^2\tau^2}\Bigr)\quad(s>0).
\]
Then
\begin{equation}\label{eq:twocl}
 F(P_{a,b})=\epsilon_k+h_1-(1-\gamma)h_2,\qquad h_2=k\log(1+X_{m/k})+m\log(1+X_{k/m}),
\end{equation}
where $0\le h_1\le\bigl(\binom Nk-1\bigr)\tau\bigl(1+\pi^{-1}\log(4/\tau)\bigr)^2$. Moreover
\begin{equation}\label{eq:twoclM}
\begin{aligned}
 M&=k\log\frac{k}{N(1-|a|^2)}+m\log\frac{m}{N(1-|b|^2)}+h_2,\\
 D(\rho)&=-k^2\log(1-|a|^2)-m^2\log(1-|b|^2)-2km\log|1-\bar ab| .
\end{aligned}
\end{equation}
In particular, for fixed $N$ and $\gamma$, $F(P_{a,b})=\epsilon_k-2(1-\gamma)\sqrt{km\tau}+O(\tau\log^2(1/\tau))$ as $\tau\to0$.
\end{proposition}
\begin{proof}
By rotation invariance the one-particle densities of $P'_a$ are the harmonic measure $p_a$. For $|z|=1$ the functions $\zeta\mapsto\log|z-\zeta|$ and $\zeta\mapsto\log|1-\bar a\zeta|$ are harmonic in $\Disc$. Hence $U^{p_a}(x)=-\log|1-\bar ae^{ix}|$ and $\iint\ell\,p_a\,p_b=-\log|1-\bar ab|$. This gives $D(\rho)$. Under $P'_a\otimes P''_b$ a particle of the first group and one of the second are independent with densities $p_a$ and $p_b$. So the interaction between the groups contributes $-2\gamma km\log|1-\bar ab|$ to $2\gamma\,\E H_N$ and the same amount to $\gamma D(\rho)$. It cancels in \eqref{eq:Fn}.

For a set $S$ of $k$ labels let $P_S$ be the product law in which the particles with labels in $S$ form the first group. Then $P_{a,b}=\binom Nk^{-1}\sum_SP_S$, and
\[
 \Ent(P_{a,b})=\Ent(P'_a)+\Ent(P''_b)-\log\binom Nk+h_1,\qquad
 h_1=\int P_S\log\frac{\sum_{S'}P_{S'}}{P_S},
\]
\[
 \Ent(\rho)=\Ent(kp_a)+\Ent(mp_b)+h_2,\qquad
 h_2=\int kp_a\log\Bigl(1+\frac{mp_b}{kp_a}\Bigr)+\int mp_b\log\Bigl(1+\frac{kp_a}{mp_b}\Bigr).
\]
The deficits of $P'_a$ and $P''_b$ for their own particle numbers vanish by Theorem~\textup{M3}. This gives the first formula in \eqref{eq:twocl}. The formula for $M$ follows from $\Ent(kp_a)=k\log k-k\log(2\pi(1-|a|^2))$. Here we used $\int p_a\log(2\pi p_a)=-\log(1-|a|^2)$, again by the mean value property for $\log|1-\bar a\zeta|$.

\emph{The term $h_2$.} A disk automorphism maps the measures $p_a\dd x$ and $p_b\dd x$ to two measures of the same kind and preserves $\tau$. So in $\int p_b\log(1+sp_a/p_b)$ we may take $b=0$ and $a=\sqrt{1-\tau}$. The integral becomes the mean over the circle of $\log(B-2a\cos x)-\log|1-ae^{ix}|^2$, with $B=2+(s-1)\tau$. The mean of the second term is zero. That of the first is $\log\frac12(B+\sqrt{B^2-4a^2})=\log(1+X_s)$. This proves the formula for $h_2$, and $X_s=\sqrt{s\tau}+O(\tau)$ gives $h_2=2\sqrt{km\tau}+O(\tau)$.

\emph{The term $h_1$.} It is nonnegative since the sum contains $S$. From $\log(1+\sum_ju_j)\le\sum_j\sqrt{u_j}$ we get $h_1\le\sum_{S'\ne S}\int\sqrt{P_SP_{S'}}$. For $S'\ne S$ choose $i\in S\setminus S'$ and $j\in S'\setminus S$. By the Cauchy--Schwarz inequality in the other variables, $\int\sqrt{P_SP_{S'}}$ is at most the same integral for the marginals in $(x_i,x_j)$. These are $p_a\otimes p_b$ and $p_b\otimes p_a$. So the integral is at most $A^2$ with $A=\int\sqrt{p_ap_b}$. For $b=0$, $a=\sqrt{1-\tau}$,
\[
 A=\frac{\sqrt\tau}{2\pi}\int_\T\frac{\dd x}{|1-ae^{ix}|}
  =\frac{2\sqrt\tau}{\pi}\int_0^{\pi/2}\frac{\dd t}{\sqrt{\sin^2t+\tau\cos^2t}}
  \le\sqrt\tau\Bigl(1+\frac1\pi\log\frac4\tau\Bigr).
\]
The middle step is the series of the complete elliptic integral. For the last step bound the integrand by $\min\{\tau^{-1/2},1/\sin t\}$ and split the integral at $\arcsin\sqrt\tau$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:threshold}\,\textup{(c)}]
Take $k=1$, $a=t$ and $b=-t/(N-1)$ with $0<t<1$ in Proposition~\ref{prop:twoclusters}. The summed density $p_a+(N-1)p_b$ is centred, because $\int e^{ix}p_a\dd x=a$. As $t\to1$ we have $\tau\to0$, since $|1-\bar ab|\ge1$. So $F(P_{a,b})\to\epsilon_*$, with $F(P_{a,b})<\epsilon_*$ for $t$ near one. By \eqref{eq:twoclM}, $M\ge-\log(1-t^2)-N\log N\to\infty$, and $K\ge M$.
\end{proof}

In these examples $K=F+(1-\gamma)M+\gamma D(\rho)$ equals $-\log(1-t^2)+O(1)$ for $N\ge3$ and $-2\log(1-t^2)+O(1)$ for $N=2$, while $\tau$ is comparable to $1-t^2$ and to $(1-t^2)^2$ respectively. This is the rate $e^{-K/2}$ of Remark~(1). The same construction with any $k\le N/2$, $a=t$ and $b=-kt/(N-k)$ gives centred pairs with $F\to\epsilon_k$ and $K\to\infty$.

The proof of (b) also shows that a law of bounded deficit can concentrate only whole particles.

\begin{proposition}[Concentration in whole particles]\label{prop:atoms}
Let $(P_n,\rho_n)$ be pairs with $\sup_nF(P_n)<\infty$ such that $\rho_n\dd x$ converges weakly to a measure $\mu$. Then every atom of $\mu$ has integer mass.
\end{proposition}
\begin{proof}
We may assume that the $P_n$ are symmetric and that the atom is at $0$, with mass $\mu_0$. For $0<r_1<r_2<1$ the mass of $\{r_1\le\varsigma\le r_2\}$ under $\rho_n$ has upper limit at most $\vartheta:=\mu(\{0<\varsigma\le r_2\})$, which tends to zero with $r_2$. For $r_1<t<r_2$ all limit points of $\bar\nu=\int_{I_t}\rho_n$ lie in $[\mu_0,\mu_0+\vartheta]$. Since $\nu$ takes integer values, $\Var(\nu)\ge\dist(\bar\nu,\Z)^2$. Lemma~\ref{lem:occ} bounds the variance by $2(\sup_nF(P_n)+\log(N+1))/(\gamma\log(r_2/r_1))+8N(\vartheta+o(1))$. Let $n\to\infty$, then $r_1\to0$, then $r_2\to0$. This gives $\dist(\mu_0,\Z)=0$.
\end{proof}

\section{The mean-field limit}\label{sec:mf}

Uniform bounds in $N$ for the partition function at $\beta\sim1/N$ relative to a product measure are due to Delgadino and Gvalani \cite{DG25}, and the limit is identified in \cite{DGR26}. Their results hold in every dimension and for general bounded densities. Theorem \ref{thm:mf} concerns only the value of the limit, in dimension one.

\begin{theorem}\label{thm:mf}
Let $\mu$ be a smooth positive probability density on $\T$, let $U^\mu,D(\mu)$ be as above, $h(\mu)=\int\mu\log(2\pi\mu)$, and let $\kappa_1\ge\kappa_2\ge\dots$ be the nonzero eigenvalues of the integral operator on $L^2(\mu)$ with kernel $\ell(x,y)-U^\mu(x)-U^\mu(y)+D(\mu)$. They are positive. Let $(n_j)_{j\ge1}=(1,1,2,2,3,3,\dots)$ and let $\gamma_E$ be Euler's constant. For $b>0$ the number $K_\infty(b;\mu)=e^{bD(\mu)}\prod_j(1+2b\kappa_j)^{-1/2}e^{b\kappa_j}$ satisfies
\begin{equation}\label{eq:mf}
\log K_\infty(b;\mu)=b\,h(\mu)+\log\Gamma(1+b)+\gamma_Eb-\frac12\sum_{j\ge1}\log\frac{1+2b\kappa_j}{1+b/n_j},
\end{equation}
where the series converges and is $\ge0$, with value $0$ if and only if $\mu$ is a Poisson kernel.
\end{theorem}

For these $\mu$, the limit theorem of Delgadino, Gvalani and Rosenzweig \cite{DGR26} identifies the limiting deficit in the dual form of \textup{(M1.6)} for $\beta=2b/N$ and $\rho=N\mu$. As $N\to\infty$ it tends to half the series in \eqref{eq:mf}. This determines the equality case in the limit (Corollary~\ref{cor:mf}).

\subsection{Proof of Theorem \ref{thm:mf}}
Let $W=2\pi\mu$, $U=U^\mu$, $D=D(\mu)$, $h=h(\mu)$. All operators act on $L^2(\T,\mathrm dx)$. On the space $L^2_0$ of functions of mean zero let $\mathsf D$ be the Fourier multiplier $k$, $|\mathsf D|$ the multiplier $|k|$ and $\mathsf e$ the multiplier $\sgn k$, so $\mathsf e=\mathsf e^*$ and $\mathsf e^2=1$. Since $\hat g(k)=\frac1{2|k|}$, $|\mathsf D|^{-1}$ is the integral operator with kernel $\frac1\pi g(x-y)=\frac1\pi\ell(x,y)$. Let $\Pi$ be the orthogonal projection onto the complement of $W^{1/2}$, and
\[ \mathsf V=|\mathsf D|^{-1/2}W^{1/2}\Pi:L^2\to L^2_0,\]
\[ S=\mathsf V^*\mathsf V=\Pi W^{1/2}|\mathsf D|^{-1}W^{1/2}\Pi,\qquad S'=\mathsf V^*\mathsf e\mathsf V=\Pi W^{1/2}\mathsf D^{-1}W^{1/2}\Pi .\]

\emph{Eigenvalues of $S$.} $S$ has the kernel $\frac1\pi W(x)^{1/2}[\ell(x,y)-U(x)-U(y)+D]W(y)^{1/2}$. So it is unitarily equivalent to twice the operator in the theorem, and its nonzero eigenvalues are $s_j=2\kappa_j$. If $Sf=0$, then $W^{1/2}\Pi f$, a function of mean zero, vanishes. So $S$ is positive with kernel spanned by $W^{1/2}$.

\emph{Eigenvalues of $S'$.} Let $S'f=\lambda f$, $f\perp W^{1/2}$, and $v=\mathsf D^{-1}(W^{1/2}f)$, that is, $-iv'=W^{1/2}f$. Then $S'f=W^{1/2}(v-c)$ with a constant $c$. If $\lambda\ne0$, $y=v-c$ satisfies $-i\lambda y'=Wy$, so $y$ is a multiple of $e^{is(x)/\lambda}$ with $s(x)=\int_0^xW$. As $s(2\pi)=2\pi$, we get $1/\lambda=n\in\Z\setminus\{0\}$, and each of these is a simple eigenvalue with normalised eigenfunction $f_n=(W/2\pi)^{1/2}e^{ins}$. If $\lambda=0$, then $v$ is constant and $f=0$.

\emph{Weyl's inequality.} Let $\mathsf A=\mathsf e\mathsf V\mathsf V^*$ on $L^2_0$. Its nonzero eigenvalues are those of $\mathsf V^*\mathsf e\mathsf V=S'$ with the same algebraic multiplicities. Since $\mathsf A^*\mathsf A=(\mathsf V\mathsf V^*)^2$, its singular values are the $s_j$. By Weyl's theorem \cite[(4), pp.~409, 411]{Wey49}\ $\prod_{j\le M}n_j^{-1}\le\prod_{j\le M}s_j$ for every $M$. Let $x_j=\log s_j$, $y_j=-\log n_j$, $X_M=\sum_{j\le M}(x_j-y_j)\ge0$, and let $\Psi(t)=\log(1+be^t)$, a strictly convex increasing function. By convexity and Abel summation
\begin{multline}\label{eq:abel}
\sum_{j\le M}[\Psi(x_j)-\Psi(y_j)]=\sum_{j\le M}\bigl[\Psi(x_j)-\Psi(y_j)-\Psi'(y_j)(x_j-y_j)\bigr]\\
+\sum_{j<M}X_j\bigl(\Psi'(y_j)-\Psi'(y_{j+1})\bigr)+X_M\Psi'(y_M)\ge0 .
\end{multline}
All terms on the right are nonnegative. The left side is $\sum_{j\le M}\log\frac{1+2b\kappa_j}{1+b/n_j}$.

\emph{Trace.} We show
\begin{equation}\label{eq:trace}
\sum_{j\ge1}\Bigl(s_j-\frac1{n_j}\Bigr)=2(h-D).
\end{equation}
The operator $|S'|$ has the kernel $\sum_{n\ne0}\frac1{|n|}f_n(x)\overline{f_n(y)}=\frac1\pi W(x)^{1/2}W(y)^{1/2}g(s(x)-s(y))$. So $S-|S'|$ has the kernel
\[ \tfrac1\pi W(x)^{1/2}W(y)^{1/2}\Bigl[\log\Bigl|\frac{\sin\frac{s(x)-s(y)}2}{\sin\frac{x-y}2}\Bigr|-U(x)-U(y)+D\Bigr],\]
which is smooth. It is therefore of trace class, and its trace is $\int\frac W\pi(\log W-2U+D)=2(h-2D+D)$. Let $\Pi_M$ and $\Pi_M'$ be the spectral projections of $S$ and $|S'|$ for their $M$ largest eigenvalues. By Ky Fan's maximum principle \cite[Thm.~1, p.~653]{Fan49}
\[ \tr\Pi_M'(S-|S'|)\Pi_M'\le\sum_{j\le M}\Bigl(s_j-\frac1{n_j}\Bigr)\le\tr\Pi_M(S-|S'|)\Pi_M .\]
Both projections converge strongly to $\Pi$, and $S-|S'|$ vanishes on $W^{1/2}$. So both bounds converge to $\tr(S-|S'|)$.

\emph{Conclusion.} The series $\sum_j[bs_j-\log(1+bs_j)]$ converges, because $S$ is a Hilbert--Schmidt operator, and
\begin{align*}
\log K_\infty&=bD+\frac12\sum_j[bs_j-\log(1+bs_j)]\\
&=bD+\frac b2\sum_j\Bigl(s_j-\frac1{n_j}\Bigr)+\frac12\sum_j\Bigl[\frac b{n_j}-\log\Bigl(1+\frac b{n_j}\Bigr)\Bigr]-\frac12\sum_j\log\frac{1+bs_j}{1+b/n_j}.
\end{align*}
The first two series on the right converge, hence so does the third. With \eqref{eq:trace} and Weierstrass's formula $\log\Gamma(1+b)+\gamma_Eb=\sum_{n\ge1}[\frac bn-\log(1+\frac bn)]$ this is \eqref{eq:mf}.

\emph{Equality.} If the last series is $0$, then the partial sums \eqref{eq:abel} tend to $0$. Each of them is at least the first sum on the right of \eqref{eq:abel}, whose terms are $\ge0$. So all these terms vanish, and by strict convexity $x_j=y_j$ for all $j$. Thus the eigenvalues $\lambda_j$ of $\mathsf A$ in order of decreasing modulus satisfy $\sum_j|\lambda_j|^2=\sum_j s_j^2=\|\mathsf A\|_{HS}^2$. This is equality in the Hilbert--Schmidt bound \cite[\S1.6, Thm.~1.15 with $\varphi(t)=t^2$]{SimTI}.

Here is a direct proof that $\mathsf A$ is normal. Its nonzero eigenvalues are simple, as shown above. Choose an eigenvector for each in order and apply Gram--Schmidt to obtain $u_j$. The first $j$ vectors span an invariant subspace, and $\mathsf A u_j-\lambda_j u_j$ lies in the span of the preceding vectors. Complete the sequence with an orthonormal basis $(v_l)$ of its orthogonal complement. By Pythagoras,
\[
0=\|\mathsf A\|_{HS}^2-\sum_j|\lambda_j|^2
 =\sum_j\|\mathsf A u_j-\lambda_j u_j\|^2+\sum_l\|\mathsf A v_l\|^2 .
\]
Hence $\mathsf A$ is diagonal in this basis and is normal.

Let $\mathsf B=\mathsf V\mathsf V^*\ge0$. Then $\mathsf B^2=\mathsf A^*\mathsf A=\mathsf A\mathsf A^*=\mathsf e\mathsf B^2\mathsf e$. So $\mathsf e$ commutes with $\mathsf B^2$, hence with $\mathsf B=|\mathsf D|^{-1/2}\bigl(W-\frac1{2\pi}W\otimes W\bigr)|\mathsf D|^{-1/2}$. So the matrix elements of $W-\frac1{2\pi}W\otimes W$ between $e^{imx}$ and $e^{-inx}$ vanish for $m,n\ge1$, which means $\hat W(m+n)=\hat W(m)\hat W(n)$. Hence $\hat W(m)=\hat W(1)^m$ for $m\ge1$, and $\hat W(0)=1$. Since $\hat W(m)\to0$, $|\hat W(1)|<1$ and $\mu$ is a Poisson kernel. Conversely, for a Poisson kernel these matrix elements vanish, $\mathsf e$ commutes with $\mathsf B$, $\mathsf A$ is normal, $s_j=1/n_j$, and the series is $0$. \qed

\subsection{The dual form and the limit}
\begin{lemma}\label{lem:dual}
Let $0<\gamma\le1$. Inequality \textup{(M1.6)} on $\T$ holds for all $P$ and all admissible $\rho$ if and only if for all admissible $\rho$
\begin{equation}\label{eq:dual}
\log\int_{\T^N}|\Delta(x)|^{2\gamma}\prod_ie^{2\gamma U^\rho(x_i)}\Bigl(\frac{\rho(x_i)}N\Bigr)^{1-\gamma}\dd x\le\gamma N\log2\pi+\log Z_\gamma(N)+\gamma D(\rho).
\end{equation}
\end{lemma}
\begin{proof}
\eqref{eq:dual} implies \textup{(M1.6)} as in the proof of Proposition \ref{prop:impl}. Conversely, let $W$ be the integrand, $P=W/\int W$ and $\sigma$ the density of $P$. It is admissible, because $W\le C\prod\rho(x_i)^{1-\gamma}$. Then $\log\int W$ equals
\begin{align*}
&-\bigl[2\gamma\,\E_PH_N+\Ent(P)\bigr]+2\gamma\int U^\rho\sigma+(1-\gamma)\int\sigma\log\frac\rho N\\
&\qquad\le c_N(2\gamma)-(1-\gamma)N\log N+\gamma D(\rho)-\gamma D(\rho-\sigma)-(1-\gamma)\int\sigma\log\frac\sigma\rho,
\end{align*}
by \textup{(M1.6)}. Here $D(\rho-\sigma)=D(\rho)+D(\sigma)-2\int U^\rho\sigma\ge0$ by \textup{(M2.1)}, which holds for differences too, and the relative entropy is $\ge0$ since $\int\rho=\int\sigma$.
\end{proof}

\begin{corollary}\label{cor:mf}
Let $\mu$ be a smooth positive probability density on $\T$ and $b>0$. Let
\[ X_{N,b}=\exp\Bigl(-\frac{2b}NH_N+2b\sum_iU^\mu(x_i)-bN\,D(\mu)\Bigr)\]
with $x_1,\dots,x_N$ independent with density $\mu$. Then $\E X_{N,b'}\to K_\infty(b';\mu)$ for every $b'>0$ \cite[Thm.~2.2, Rem.~2.1]{DGR26}, and for $\gamma=b/N$ and $\rho=N\mu$ the right side of \eqref{eq:dual} minus the left side converges, as $N\to\infty$, to $\frac12\sum_j\log\frac{1+2b\kappa_j}{1+b/n_j}\ge0$.
\end{corollary}
\begin{proof}
The first claim is the cited theorem. The left side of \eqref{eq:dual} minus $\gamma N\log2\pi+\gamma D(\rho)$ is $\log\E[X_{N,b}Y_N]$ with $Y_N=\prod_i(2\pi\mu(x_i))^{-b/N}$. $Y_N$ is bounded above and below, and by the law of large numbers $Y_N\to e^{-bh(\mu)}$ in probability. Since $X_{N,b}^2=X_{N,2b}$, $X_{N,b}$ is bounded in $L^2$. So $\E[X_{N,b}Y_N]\to e^{-bh(\mu)}K_\infty(b;\mu)$. Also $\log Z_{b/N}(N)=\log\Gamma(1+b)-N\log\Gamma(1+\frac bN)\to\log\Gamma(1+b)+\gamma_Eb$. Use \eqref{eq:mf}.
\end{proof}

\begin{remark}\label{rem:dgr}
In \cite{DGR26} the inverse temperature is $2b$ in our notation. The theorem is stated there on $\R^d$, for $0\le s<d/2$ and bounded densities. Remark 2.1 of that paper says that it holds, with the same proof, on the flat torus for the periodic kernel with the same Fourier multiplier; the proof on the torus is not written out. For $d=1$ and $s=0$ this kernel is a positive multiple of $\sum_{k\ge1}\frac1k\cos kx=-\log|2\sin\frac x2|$. The multiple does not matter, since every inverse temperature is allowed. The additional conditions for $s=0$ hold because $U^\mu$ is bounded and $\ell\in L^2(\mu\otimes\mu)$. The limit can also be obtained from the bound $\sup_N\E X_{N,b'}<\infty$ for all $b'>0$, which is \cite[Thm.~2.5, Lemma~A.1]{DG25} on the one-dimensional torus, and the classical limit theorem for degenerate $U$-statistics.
\end{remark}

\section{Two particles in the plane}\label{sec:plane}

In this section $\ell(x,y)=-\log|x-y|$ on $\R^2$, and a density $\rho$ of mass $N$ is admissible if $\int\rho\log_+\rho<\infty$ and $\int\rho\log(1+|x|)<\infty$.

\begin{theorem}\label{thm:plane}
Let $x_1,x_2$ be random points in $\R^2$ with an admissible one-particle density $\rho$, $\int\rho=2$. Then
\begin{multline}\label{eq:plane}
\E\bigl[-\log|x_1-x_2|\bigr]+\frac12\iint\rho(x)\rho(y)\log|x-y|\dd x\dd y+\frac14\int\rho\log\rho\dd x\\
\ge\ -1+\frac12\log2-\frac12\log\pi .
\end{multline}
Equality holds if and only if there are $a\in\R^2$ and $b>0$ with $\rho(x)=\frac2\pi\frac{b^2}{(b^2+|x-a|^2)^2}$, and $x_2-a=-b^2\frac{x_1-a}{|x_1-a|^2}$ almost surely.
\end{theorem}

Let $\sigma$ be the normalised area on $\Sph^2\subset\R^3$, and for a probability density $f$ with respect to $\sigma$ let $S(f)=\int f\log f\dd\sigma$, $\mathcal U(f)=\iint f(x)f(y)(-\log|x-y|)\dd\sigma\dd\sigma$ and $I_0=\mathcal U(1)=\frac12-\log2$.

Andreasson, Berman and Svensson \cite[Thm.~1.6, (1.11)]{ABS25} proved the centred inequality below. Their Corollary~1.7, (1.12), gives stability on the two-sphere in relative entropy with optimal coefficient $1/2$. We cite version~3. Version~4 \cite[p.~2 and ref.~7, p.~58]{ABS4} assigns this topic to a companion work listed there as in preparation. Ghosh, Karmakar, Sinha and Verma \cite[Thm.~1.1 and the following paragraph, p.~3]{GKSV26} give an independent proof of the centred bound and acknowledge the earlier result. In our notation the energy in \cite[(4.3), $w=0$, p.~41]{ABS25} is $2(\mathcal U(f)-I_0)$, in agreement with the Green function in \cite[\S3.1, p.~9]{GKSV26}.

\begin{lemma}[{\cite[v3, Thm.~1.6]{ABS25}, and independently \cite[Thm.~1.1, $\alpha=\frac12$]{GKSV26}}]\label{lem:abs}
If $\int xf\dd\sigma=0$ and $S(f)<\infty$, then $S(f)\ge4(\mathcal U(f)-I_0)$, with equality if and only if $f=1$.
\end{lemma}

\begin{proof}[Proof of Theorem \ref{thm:plane}]
Let $\Sigma:\R^2\to\Sph^2$ be the inverse stereographic projection and $J(x)=4/(1+|x|^2)^2$ its area factor. Then $|\Sigma x-\Sigma y|=|x-y|J(x)^{1/4}J(y)^{1/4}$. The same formula holds for every conformal map of $\Sph^2$ with its area factor. Under such a map, with $A=\int\rho\log J$, the three terms in \eqref{eq:plane} change by $\frac14A$, $-\frac12A$ and $\frac14A$. So the left side of \eqref{eq:plane} is the same for the image of the law on $\Sph^2$, with chordal distance and area, and it is invariant under conformal maps of $\Sph^2$. The spherical density is nonnegative and integrable with mass two. Hersch's centring lemma \cite[Lemma~1.1, p.~2 of the English translation]{Her70}, in the form of \cite[Cor.~6, p.~11]{Lau20} with $n=3$, gives a conformal map after which $\int_{\Sph^2}x\rho=0$. Let $\rho=\frac2{4\pi}f$. The left side of \eqref{eq:plane} is
\[ \E[-\log|x_1-x_2|]-2\,\mathcal U(f)+\tfrac12S(f)-\tfrac12\log2\pi\ \ge\ -\log2-2I_0+\tfrac12\bigl[S(f)-4(\mathcal U(f)-I_0)\bigr]-\tfrac12\log2\pi ,\]
because $|x_1-x_2|\le2$ on $\Sph^2$. By Lemma \ref{lem:abs} the bracket is $\ge0$, and $-\log2-2I_0-\frac12\log2\pi=-1+\frac12\log2-\frac12\log\pi$. Equality means $f=1$ and $x_2=-x_1$ almost surely, up to a conformal map. Rotations preserve this law, and every conformal map of $\Sph^2$ that preserves the orientation is a rotation followed by a map that corresponds to $x\mapsto a+bx$, $a\in\R^2$, $b>0$, in the plane. Orientation reversing maps give the same laws, since reflections also preserve the law. For $a=0$, $b=1$, stereographic projection gives $\rho=\frac2\pi(1+|x|^2)^{-2}$ and $x_2=-x_1/|x_1|^2$.
\end{proof}

In dimension one the analogous sharp statement holds for every $N$ with the uniform density among the optimal ones. In the plane this fails for some $N$.

\begin{proposition}\label{prop:nonuni}
For a law $P$ on $(\Sph^2)^N$ with density $\rho$ with respect to the area let $\Phi_N(P)=\E_PH_N-\frac12\iint\rho\rho\ell+\frac14\int\rho\log\rho$. For $N=3$ and for $N=5$ there are laws $P$ with $\Phi_N(P)$ smaller than the value for every law with uniform density.
\end{proposition}
\begin{proof}
Let $x^*$ be a minimiser of $H_N$ on $\Sph^2$, and let $P$ be the law of $Rx^*$ with a random rotation $R$. Let $\rho=\frac N{4\pi}f$. Then $\E_PH_N=\min H_N$, which is at most the value of any law. So the difference between $\Phi_N(P)$ and the infimum over the laws with uniform density is
\[ \frac N4S(f)-\frac{N^2}2(\mathcal U(f)-I_0)=\frac N4S(f)-\frac{N^2}2\sum_{l\ge1}\frac{\|f_l\|^2}{2l(l+1)},\]
where $f_l$ is the projection of $f$ onto the spherical harmonics of degree $l$, with the norm of $L^2(\sigma)$.

\emph{$N=3$.} The minimiser is an equilateral triangle on a great circle. Let the unit normal $n$ of its plane have the density $\frac32(1-n_3^2)$ with respect to $\sigma$, and rotate the triangle uniformly in its plane. Then $f=\frac34(1+x_3^2)=1+\frac12P_2(x_3)$ with the Legendre polynomial $P_2$, $S(f)=\log\frac32-\frac76+\frac\pi4$, and $\|f_2\|^2=\frac1{20}$. The difference is $\frac34(\log\frac32-\frac76+\frac\pi4)-\frac3{160}=-0.000602\ldots<0$.

\emph{$N=5$.} The minimiser is the triangular bipyramid \cite[Thm.~1]{DLT02}: two antipodal points $\pm n$ and an equilateral triangle on the great circle orthogonal to $n$. Let $n$ have the density $1+2P_2(n_3)\ge0$. For a point at angle $\theta$ from $n$ the mean of $P_2(x_3)$ over rotations about $n$ is $P_2(\cos\theta)P_2(n_3)$, and $\frac15\sum_iP_2(x_i\cdot n)=\frac15(2-\frac32)=\frac1{10}$. So $f=1+\frac15P_2(x_3)$. Let $g=f-1$, so $|g|\le\frac15$, $\int g\dd\sigma=0$ and $\int g^2\dd\sigma=\frac1{125}$. From $(1+g)\log(1+g)-g=\sum_{n\ge2}\frac{(-g)^n}{n(n-1)}\le\frac{g^2}2\frac1{1-|g|}$ we get $S(f)\le\frac1{200}$. The difference is at most $\frac54\cdot\frac1{200}-\frac{25}2\cdot\frac1{12}\cdot\frac1{125}=\frac1{160}-\frac1{120}<0$. (Numerically it is $-0.003415$.)
\end{proof}

\section{Open problems}\label{sec:open}

\begin{enumerate}[label=\textup{\arabic*.},leftmargin=1.6em]
\item \emph{Independent weights.} Prove or disprove Conjecture \ref{conj} for general weights beyond Proposition~\ref{prop:rationalweight} when $N\ge4$ and $\beta\in(0,2)$, outside \eqref{eq:windows}. An equivalent matrix and weight formulation of this inequality is \eqref{eq:C2}. Section~\ref{sec:C2} also gives a formulation with one density, as a stronger form of Theorem~\textup{M3}. By Theorem \ref{thm:first} the inequality \eqref{eq:Tpp} is true to first order at $\gamma=0$; the corresponding statement at $\gamma=1$ is open to us for $N\ge4$. For $N=3$ it would be good to have a proof of Lemma \ref{lem:cap} without a computer.

\item \emph{Quantitative ranges.} Give effective lower bounds for the widths in Theorem \ref{thm:windows} or decide whether a width independent of $N$ is possible. Theorem~\ref{thm:threshold} determines the critical threshold $\epsilon_*$ in Theorem~\ref{thm:centred}, but no value of the constant. Find an explicit $c$ for each threshold $\epsilon<\epsilon_*$, the supremum of the thresholds for which $c=\eta/2$ is admissible, and the optimal rate in Remark~(1) of Section~\ref{sec:threshold}.

\item \emph{Power-law kernels in dimension one.} Let $0<s<1$. Is it true that for every $N$, every density $\rho$ of mass $N$ on $\R$ and every law $P$ with density $\rho$
\begin{equation}\label{eq:R}
\E_P\sum_{i<j}\frac1{|x_i-x_j|^s}-\frac12\iint\frac{\rho(x)\rho(y)}{|x-y|^s}\dd x\dd y\ \ge\ \zeta(s)\int_\R\rho^{1+s}\dd x\ ?
\end{equation}
Here $\zeta(s)<0$ is the value for the uniform gas, so no better constant is possible \cite{LLS23}. We can prove \eqref{eq:R} only for sums of $N$ Cauchy densities; this is Theorem \ref{thm:I} in Appendix \ref{app:riesz}. For general densities the question is open to us. As $\zeta(0)=-\frac12$ and $\zeta'(0)=-\frac12\log2\pi$, inequality \textup{(M1.1)} is the formal limit of \eqref{eq:R} as $s\to0$. See Section \textup{M9} for possible earlier work.

\item \emph{The plane.} For which $N$ is the uniform density on the sphere optimal in the setting of Section \ref{sec:plane}? It is for $N=1$, and for $N=2$ by Theorem \ref{thm:plane} (which uses Lemma \ref{lem:abs}), and it is not for $N=3$ and $N=5$. Is the best constant per particle, as $N\to\infty$, the one of the uniform gas in the plane?

\end{enumerate}

\section*{Contributions and use of AI}
Under Mohan Kolli's direction, Claude (Anthropic) developed the first manuscript with its proofs, the static Lean formalisation, the interval programs and the numerical tests. Codex (OpenAI) developed the all-temperature proof, formalised the free-energy bound and the equality criteria in Lean, developed the proofs on stability and on intervals for independent weights, and edited the two texts. Claude extended the stability proof below $\beta=2$ to every particle number. Codex simplified its energy estimate and developed a second proof of Theorem~\ref{thm:centred} in Lean. Claude then determined the critical threshold, Theorem~\ref{thm:threshold}. The literature was searched and read with AI tools. No specialist has reviewed this work, and no person has compared the citations with the original sources.

\appendix\renewcommand{\thesection}{S\Alph{section}}

\section{Power-law kernels and sums of Cauchy densities}\label{app:riesz}

Recall that $\HH$ is the upper half-plane and $c_z(x)=(\im z)/(\pi|x-z|^2)$ for $z\in\HH$. Put $F(x)=\int_{-\infty}^x\rho$ and $X(p)=\inf\{x:F(x)\ge p\}$. The comonotone configuration consists of $X(t+j)$ for $0\le j<N$ with $t$ uniform on $(0,1)$. For $I=[z,z+l)$ put $n_{z,l}=\#\{i:x_i\in I\}$ and $Q(z,l)=\int_I\rho$. Write $b(Q)=\{Q\}(1-\{Q\})$, where $\{Q\}=Q-\lfloor Q\rfloor$.

For an even kernel $\kk$ and a density $\rho$ on $\R$ let $\EE_\kk[\rho]=\E\sum_{i<j}\kk(x_i-x_j)-\frac12\iint\rho(x)\rho(y)\kk(x-y)\dd x\dd y$ for the comonotone law. For $a>0$ and $\delta\ge0$ let
\[ \kk_a(x)=\int_0^a\frac12\log\Bigl(1+\frac{b^2}{x^2}\Bigr)\dd b,\qquad\chi(\delta)=\int_0^\delta\log\frac t{1-e^{-t}}\dd t\ge0 .\]

\begin{theorem}\label{thm:I}
Let $z_1,\dots,z_N\in\HH$, $\rho=\sum_{j=1}^Nc_{z_j}$, and let $P$ be a law on $\R^N$ with density $\rho$.
\begin{enumerate}
\item For every $a>0$, $\displaystyle\E_P\sum_{i<j}\kk_a(x_i-x_j)-\frac12\iint\rho(x)\rho(y)\kk_a(x-y)\dd x\dd y>-\frac1{4\pi}\int_\R\chi(2\pi a\rho)\dd x.$
\item For $0<s<1$, $\displaystyle\E_P\sum_{i<j}\frac1{|x_i-x_j|^s}-\frac12\iint\frac{\rho(x)\rho(y)}{|x-y|^s}\dd x\dd y>\zeta(s)\int_\R\rho^{1+s}\dd x.$
\end{enumerate}
The constant $\zeta(s)$ in \textup{(b)} cannot be replaced by a larger one for all $N$ and all densities of this form.
\end{theorem}

In this appendix $z_j=\xi_j+i\eta_j$, $v=2\pi\rho$, $B(z)=\prod_j\frac{z-z_j}{z-\overline{z_j}}$, and $e_m=e^{2\pi imF}$. As $2\pi\rho=\frac{\mathrm d}{\mathrm dx}\arg B$, $e_1=cB$ on $\R$ with a constant $c$, $|c|=1$.

\begin{lemma}\label{lem:sup}
Let $H(x,y)=-\frac1y\log|B(x+iy)|$ for $y>0$ and $H(x,0)=v(x)$. For $c_0>0$ the function $\Phi(y)=\int_\R(1-e^{-c_0H(x,y)})\dd x$ is finite and strictly decreasing on $[0,\infty)$.
\end{lemma}
\begin{proof}
Let $G=-\log|B|=\frac12\sum_j\log\bigl(1+\frac{4y\eta_j}{|z-z_j|^2}\bigr)$ for $y>0$. So $0<H\le\sum_j\frac{2\eta_j}{(x-\xi_j)^2}$, which gives finiteness, and with $1-e^{-c_0H}\le1$ a majorant for dominated convergence. Regard $H$ as the function $H(x,|Y|)$ on $\R\times\R^3$. As $\log|B(\bar z)|=-\log|B(z)|$, $G$ is real analytic and odd in $y$ near $y=0$. So $G/y$ is an even real analytic function of $y$ there, with the value $\partial_yG(x,0)=v(x)$ at $y=0$ by the Cauchy--Riemann equations, and $H$ is smooth near $\{Y=0\}$. For $Y\ne0$ we have $\Delta H=H_{xx}+H_{yy}+\frac2yH_y=\frac1y(\partial_x^2+\partial_y^2)G=0$ except on the spheres $\Sigma_j=\{x=\xi_j,|Y|=\eta_j\}$, where $H\to+\infty$. So $H$ is harmonic on $\R^4\setminus\bigcup\Sigma_j$.

Let $u=1-e^{-c_0H}$, with $u=1$ on $\Sigma_j$. It is continuous and $0<u\le1$. Off the $\Sigma_j$, $\Delta u=-c_0^2e^{-c_0H}|\nabla H|^2\le0$. At the points of $\Sigma_j$, $u$ has its maximal value, and the super mean value inequality is trivial. A continuous function with the super mean value inequality for small balls around each point is superharmonic, so $\Delta u\le0$ as a distribution.

The function $\Phi(|Y|)=\int u(x,Y)\dd x$ is continuous on $\R^3$. For $0\le\psi\in C_c^\infty(\R^3)$ and a cutoff $\eta_L(x)=\eta(x/L)$,
\[ \int\Phi\,\Delta\psi\dd Y=\lim_{L\to\infty}\iint u\,\eta_L\Delta_Y\psi=\lim_{L\to\infty}\Bigl[\iint u\,\Delta(\eta_L\psi)-\iint u\,\eta_L''\psi\Bigr]\le0,\]
since the last integral is $O(L^{-2})$. So $\Phi$ is superharmonic and radial on $\R^3$, hence non-increasing in $|Y|$. If $\Phi(y_1)=\Phi(y_2)$ with $y_1<y_2$, then $\Phi$ is constant for $y_1\le|Y|\le y_2$, so $\iint\psi\,\Delta u=0$ for $\psi$ supported in this shell, and $\nabla H=0$ there off the $\Sigma_j$. This is impossible because $H>0$ and $H\to0$ as $|x|\to\infty$.
\end{proof}

\begin{lemma}\label{lem:mu}
For $m\ge1$ let $h_m=e_m-c^m$ and $\mathrm d\mu_m(k)=\frac1{2\pi}\bigl|\int h_me^{-ikx}\dd x\bigr|^2\dd k$. The measure $\mu_m$ is carried by $(0,\infty)$, $\int k\dd\mu_m=\int mv\dd x=2\pi mN$, and for $\tau>0$
\[ \int_0^\infty(1-e^{-\tau k})\dd\mu_m(k)=\int_\R\bigl(1-|B(x+\tfrac{i\tau}2)|^{2m}\bigr)\dd x<\int_\R(1-e^{-\tau mv(x)})\dd x .\]
\end{lemma}
\begin{proof}
$h_m=c^m(B^m-1)$ is smooth and extends holomorphically to a neighbourhood of the closed half plane, with decay $O(1/|z|)$. So $h_m$ is in the Hardy space of $\HH$, $\mu_m$ is carried by $(0,\infty)$, and $\int|h_m(x+iy)|^2\dd x=\int e^{-2ky}\dd\mu_m$. Put $e_m(z)=c^mB(z)^m$. Then $1-|e_m|^2=-2\re(\overline c^mh_m)-|h_m|^2$ on $\{y\ge0\}$. As $1-|B|^{2m}=O(x^{-2})$, the integral $\int_\R\re(\overline c^mh_m(x+iy))\dd x$ converges (as a limit of integrals over $[-L,L]$), and by Cauchy's theorem on $[-L,L]\times[0,y]$, whose vertical sides contribute $O(y/L)$, it does not depend on $y$. So $\int(1-|e_m(x+iy)|^2)\dd x=C-\int e^{-2ky}\dd\mu_m$, and $y=0$ gives $C=\mu_m(\R)$. This is the first identity with $y=\tau/2$. Next, $\int k\dd\mu_m=\int(-ih_m')\overline{h_m}\dd x=\int mv\,e_m(\overline{e_m}-\overline c^m)\dd x=\int mv\dd x+i\overline c^m\int h_m'\dd x=\int mv\dd x$. The inequality is Lemma \ref{lem:sup} with $c_0=\tau m$, since $|B(x+\frac{i\tau}2)|^{2m}=e^{-\tau mH(x,\tau/2)}$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:I}]
\emph{Reduction to the comonotone law.} The kernels $\ell_b(x)=\frac12\log(1+b^2/x^2)$, $\kk_a$ and $|x|^{-s}$ are positive, convex and decreasing on $(0,\infty)$ and vanish at infinity; for $\ell_b$ use $\ell_b''=\frac1{x^2}+\frac{b^2-x^2}{(x^2+b^2)^2}\ge0$. For such a kernel $\kk(u)=\int_0^\infty(l-|u|)_+\dd\kk'(l)$, and as in Lemma \textup{M6.1}
\begin{equation}\label{eq:winline}
\begin{aligned}
\E_P\sum_{i<j}\kk(x_i-x_j)-\tfrac12\iint\rho\rho\,\kk&=\tfrac12\int_0^\infty\dd\kk'(l)\int_\R(\Var_P(n_{z,l})-Q)\dd z\\
&\ge\EE_\kk[\rho]=-\tfrac12\int_0^\infty\dd\kk'(l)\int_\R(Q-b(Q))\dd z ,
\end{aligned}
\end{equation}
where all terms for the comonotone law are finite, since $\iint\rho\rho\,\kk<\infty$ and $0\le Q-b(Q)\le Q^2$. (If $\E_P\sum\kk=\infty$ there is nothing to prove.) So we may assume that $P$ is the comonotone law.

\emph{The kernel $s_b(x)=-\frac12\log(x^2+b^2)$.} By Frullani's formula $s_b(x)=\int_0^\infty(\cos kx-\one_{k<1})e^{-bk}\frac{\mathrm dk}k+C_b$. If $\sigma$ is a finite signed measure on $\R$ with $\sigma(\R)=0$ and $\int\log(1+|x|)\dd|\sigma|<\infty$, then by Fubini's theorem $\iint s_b(x-y)\dd\sigma\dd\sigma=\int_0^\infty e^{-bk}|\hat\sigma(k)|^2\frac{\mathrm dk}k$ with $\hat\sigma(k)=\int e^{-ikx}\dd\sigma$. Apply this to $\sigma_t=\sum_j\delta_{x_j(t)}-\rho\dd x$, $x_j(t)=X(t+j)$, and average over $t\in(0,1)$. Since $\E\sigma_t=0$, the left side becomes $\E\sum_{i,j}s_b(x_i-x_j)-\iint\rho\rho\,s_b=2\EE_{s_b}[\rho]-N\log b$. As in the proof of Proposition \textup{M6.3},
\[ \E|\hat\sigma_t(k)|^2=\sum_{m\ne0}\Bigl|\int\rho\,e_me^{-ikx}\dd x\Bigr|^2,\qquad\int\rho\,e_me^{-ikx}\dd x=\frac k{2\pi m}\int h_me^{-ikx}\dd x .\]
The terms with $m<0$ vanish for $k>0$, because $\mu_{|m|}$ is carried by $(0,\infty)$. Hence
\[ 2\EE_{s_b}[\rho]=N\log b+\frac1{2\pi}\sum_{m\ge1}\frac1{m^2}\int_0^\infty ke^{-bk}\dd\mu_m(k).\]
By Theorem \textup{M1}, $2\EE_{-\log|\cdot|}[\rho]=-\int\rho\log(2\pi\rho)$, and $\ell_b=-\log|x|-s_b$. Subtract and integrate over $b\in(0,a)$, which is allowed by Tonelli's theorem since $\ell_b\ge0$ and $\iint\rho\rho\,\kk_a<\infty$:
\[ 2\EE_{\kk_a}[\rho]=-a\int\rho\log(2\pi\rho)-N(a\log a-a)-\frac1{2\pi}\sum_{m\ge1}\frac1{m^2}\int_0^\infty(1-e^{-ak})\dd\mu_m .\]
By Lemma \ref{lem:mu} the last sum is smaller than $\int_\R\sum_m\frac{1-e^{-amv}}{m^2}\dd x=\int_\R\int_0^{av}-\log(1-e^{-t})\dd t\dd x$. On the other hand $-a\rho\log(2\pi\rho)-\rho(a\log a-a)=-\frac1{2\pi}\int_0^{av}\log t\dd t$. Adding the two gives $2\EE_{\kk_a}[\rho]>-\frac1{2\pi}\int\chi(av)\dd x$, which is (a).

\emph{Powers.} By Tonelli's theorem and $\int_0^\infty\frac12\log(1+b^2)b^{-1-s}\dd b=\frac1s\int_0^\infty\frac{b^{1-s}}{1+b^2}\dd b=\frac\pi{2s\sin(\pi s/2)}$,
\begin{equation}\label{eq:mix}
|x|^{-s}=\kappa_s\int_0^\infty a^{-2-s}\kk_a(x)\dd a,\qquad\kappa_s=\frac{2s(1+s)}\pi\sin\frac{\pi s}2>0\qquad(0<s<1).
\end{equation}
Integrate (a) against $\kappa_sa^{-2-s}\dd a$. This gives (b) with $\zeta(s)$ replaced by $-\frac{\kappa_s}{4\pi}(2\pi)^{1+s}\int_0^\infty\delta^{-2-s}\chi(\delta)\dd\delta$. The integral converges, since $\chi(\delta)\sim\delta^2/4$ at $0$ and $\chi(\delta)\sim\delta\log\delta$ at $\infty$. Two integrations by parts and $\int_0^\infty t^{z-1}\bigl(\frac1{e^t-1}-\frac1t\bigr)\dd t=\Gamma(z)\zeta(z)$ $(0<\re z<1)$ at $z=1-s$ give $\int_0^\infty\delta^{-2-s}\chi=-\frac{\Gamma(1-s)\zeta(1-s)}{s(1+s)}$. So the constant is $2^s\pi^{s-1}\sin\frac{\pi s}2\,\Gamma(1-s)\zeta(1-s)=\zeta(s)$ by the functional equation.

\emph{Optimality.} Let $\varphi(u)=u-b(u)$. Then $0\le\varphi(u)\le\min(u,u^2)$ and $\varphi(u)=u^2-2\sum_{n\ge1}(u-n)_+$. The function $s\mapsto\int_1^\infty u^{-2-s}\varphi\dd u$ is analytic for $\re s>0$ and equals $\frac1{s-1}-\frac{2\zeta(s)}{s(s+1)}$ for $\re s>1$, hence for all $\re s>0$ by continuation. For $0<s<1$ we have $\int_0^1u^{-2-s}\varphi\dd u=\frac1{1-s}$. So $\int_0^\infty u^{-2-s}\varphi(u)\dd u=-\frac{2\zeta(s)}{s(s+1)}$ for $0<s<1$. Let $\rho_N=\sum_{j=1}^Nc_{j+iy}\le\rho_\infty=\sum_{j\in\Z}c_{j+iy}$. In \eqref{eq:winline} with $\mathrm d\kk'(l)=s(s+1)l^{-2-s}\dd l$ we have, for fixed $l$, $\frac1N\int\varphi(Q_N)\dd z\to\int_0^1\varphi(Q_\infty)\dd z$ as $N\to\infty$, with the majorant $\min(l,\|\rho_\infty\|_\infty l^2)$, and $\frac1N\int\rho_N^{1+s}\to\int_0^1\rho_\infty^{1+s}$. As $y\to\infty$, $\rho_\infty\to1$ uniformly. So the ratio $\EE_{|x|^{-s}}[\rho_N]/\int\rho_N^{1+s}$ comes arbitrarily close to $-\frac{s(s+1)}2\int_0^\infty l^{-2-s}\varphi(l)\dd l=\zeta(s)$.
\end{proof}

\begin{remark}
By \eqref{eq:mix} the power $|x|^{-s}$ is a mixture of the kernels $\kk_a$, which are themselves mixtures of the kernels $\ell_b$. One cannot argue with the single kernels $\ell_b$. For $N=5$ and $b=0.85$ we have a numerical example of a sum of Cauchy densities for which the inequality for $\ell_b$ with the constant of the uniform gas is violated.
\end{remark}

\section{The computer-assisted step for three particles}\label{app:cap}

This appendix concerns Lemma \ref{lem:cap}. Subsection \ref{app:capB} reduces statement (B), by hand, to a finite expression. Subsections \ref{app:capB2} and \ref{app:capA} say which inequalities were given to the computer and why they imply (A) and (B). Subsection \ref{app:capC} describes the programs. We use the notation of Section \ref{sec:three}, with $0<\gamma<1$ and $0\le s\le y<1$.

\subsection{Statement (B): reduction to finitely many terms}\label{app:capB}
For $n\ge0$ let
\[ A_n={}_2F_1(n-\gamma,\tfrac12-\gamma;n+\tfrac12;y),\qquad B_n={}_2F_1(-2\gamma,n-\gamma;n+\gamma+1;y),\]
for $n\ge1$ let $\delta_n=A_n-R_nB_n$ with
\begin{equation}\label{eq:Rn}
R_n=\frac{n+3\gamma}{n+\gamma}\prod_{k=1}^{n-1}\Bigl(1-\frac{4\gamma^2}{(k+\gamma)^2}\Bigr),
\end{equation}
and for $n\ge2$ let $g_n=\frac{(1+\gamma)_{n-1}(2-\gamma)_{n-2}}{(\frac12)_n\,n!}$.

\emph{The expansion of $E$.} We have
\begin{equation}\label{eq:Eser}
E(y,s)=A_0+B_0-2\gamma^2\delta_1s-\gamma^2(1-\gamma)\sum_{n\ge2}g_n\delta_ns^n .
\end{equation}
First,
\[ E_1(y,s)=(1-s)^\gamma\,{}_2F_1\Bigl(-\gamma,\tfrac12-\gamma;\tfrac12;\tfrac{y-s}{1-s}\Bigr)=\sum_{n\ge0}\frac{(-\gamma)_n(\gamma)_n}{(\frac12)_n\,n!}\,A_n\,s^n .\]
The first equality is the binomial series applied to \eqref{eq:E1}. For the second, let $0<\gamma<\frac12$ and let $U$ have the Beta distribution with the parameters $\gamma$ and $\frac12-\gamma$, so that $\E U^n(1-U)^m=\frac{(\gamma)_n(\frac12-\gamma)_m}{(\frac12)_{n+m}}$. Since $1-sU-y(1-U)=(1-s)\bigl(1-\frac{y-s}{1-s}(1-U)\bigr)$, both expressions are equal to $\E\bigl(1-sU-y(1-U)\bigr)^\gamma$; for the series expand in powers of $s$ and $y$. Both are analytic in $\gamma$, so they are equal for all $\gamma\in(0,1)$. Second, for $n\ge1$ the identity $(k-\gamma)(k+3\gamma)=(k+\gamma)^2-4\gamma^2$ gives
\[ \frac{(-\gamma)_n(3\gamma+1)_n}{(\gamma+1)_n}=-R_n\,(\gamma)_n .\] So the coefficient of $s^n$ in $E$ is $\frac{(-\gamma)_n(\gamma)_n}{(\frac12)_nn!}\,\delta_n$ for $n\ge1$, and \eqref{eq:Eser} follows.

\emph{The second derivative.} Let $r=l/L(s)$, $z=rs$ and $b_n(z)=n(n-1)-2(1-\gamma)nz-\gamma(1-\gamma)z^2$. From $f''=L^{1-\gamma}\bigl[\partial_s^2E-2(1-\gamma)r\,\partial_sE-\gamma(1-\gamma)r^2E\bigr]$ and \eqref{eq:Eser}
\begin{equation}\label{eq:X}
\begin{gathered}
f''(s)=\gamma(1-\gamma)L(s)^{1-\gamma}X,\\
X=-r^2(A_0+B_0)+2\gamma\delta_1r(2+\gamma z)-\gamma\sum_{n\ge2}g_n\,\delta_n\,b_n(z)\,s^{n-2}.
\end{gathered}
\end{equation}

\emph{We have $L>0$ on $[0,y]$ and $|z|\le1$.} Let $L_0=L(0)=3-(1-4\gamma)y\ge2$. If $l<0$, then $L=L_0+|l|s>|l|s$. If $l\ge0$, both claims follow from $2ly\le L_0$, that is, from $3(1-4\gamma)y+8\gamma(1-\gamma)y^2\le3$. The left side is convex in $y$, it is $0$ for $y=0$ and $3-4\gamma-8\gamma^2$ for $y=1$.

\emph{Signs.} Consequently, for $n\ge3$,
\begin{equation}\label{eq:bn}
0\le n(n-3)+2\gamma n-\gamma(1-\gamma)\le b_n(z)\le n(n+1).
\end{equation}
Moreover $0\le R_{n+1}\le R_n$, since $\frac{R_{n+1}}{R_n}=\frac{(n-\gamma)(n+1+3\gamma)}{(n+\gamma)(n+1+\gamma)}$ and the difference of denominator and numerator is $2\gamma+4\gamma^2$.

\emph{The terms with $n\ge5$.}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $\gamma\le\frac12$ and $y\ge0.27$. The terms of the series of $A_n$ are nonnegative, so $A_n\ge1$. In the series of $B_n$ all terms after the first are $\le0$, so $B_n\le1-2\gamma y\frac{n-\gamma}{n+\gamma+1}$. By \eqref{eq:Rn} $R_n\le1+\frac{2\gamma}{n+\gamma}$. So $\delta_n\ge0$ if $\frac1{n+\gamma}\le y\,\frac{n-\gamma}{n+\gamma+1}$, that is, if $\bigl(1+\frac1{n+\gamma}\bigr)\frac1{n-\gamma}\le y$. For $n\ge5$ the left side is at most $\frac65\cdot\frac1{4.5}<0.27$.
\item Let $\gamma\ge\frac12$. By Euler's integral $A_n$ is the mean of $(1-yU)^{\gamma-\frac12}\ge1-yU$ for a Beta variable $U$ with mean $\frac{n-\gamma}{n+\frac12}$, and $B_n$ is the mean of $(1-yU)^{2\gamma}\le1-yU$ for a Beta variable with mean $\frac{n-\gamma}{n+\gamma+1}$. So
\[ \delta_n\ge1-y\frac{n-\gamma}{n+\frac12}-R_n\Bigl(1-y\frac{n-\gamma}{n+\gamma+1}\Bigr).\]
The right side is affine in $y$. It is $\ge0$ for $y=0$ if $R_n\le1$ and for $y=1$ if $R_n\le\frac{n+\gamma+1}{2n+1}$. Both hold if $R_n\le\frac12$. For $n\ge5$ we have $R_n\le R_5\le\frac{13}{27}$. Indeed, $R_5=\frac{13}{27}$ for $\gamma=\frac12$, and $R_5$ is decreasing on $[\frac12,1]$: in \eqref{eq:Rn} the logarithmic derivative of $\frac{5+3\gamma}{5+\gamma}$ is $\frac{10}{(5+3\gamma)(5+\gamma)}<0.3$, that of the factor $k=1$ is $\le-1.2$ (with $\chi=\frac{2\gamma}{1+\gamma}\ge\frac23$ it is $-\frac{2\chi\chi'}{1-\chi^2}$ and $\chi'=\frac2{(1+\gamma)^2}\ge\frac12$), and the other factors decrease.
\item Let $\gamma\le\frac12$ and $y\le0.3$. As in (i) $A_n\ge1$ and $B_n\le1$, so $\delta_n\ge1-R_n\ge-\frac{2\gamma}n$. With \eqref{eq:bn} and $\frac{g_{n+1}}{g_n}=\frac{(n+\gamma)(n-\gamma)}{(n+\frac12)(n+1)}\le1$ the terms with $n\ge5$ contribute to $X$ at most
\begin{equation}\label{eq:tailB}
2\gamma^2\sum_{n\ge5}g_n(n+1)y^{n-2}\le T_5:=\frac{12\,\gamma^2g_5\,y^3}{1-\frac76y}.
\end{equation}
\end{enumerate}
So $X\le X_4$ in the cases (i) and (ii), and $X\le X_4+T_5$ in case (iii), where $X_4$ is the expression \eqref{eq:X} with the sum restricted to $n\in\{2,3,4\}$.

\subsection{Statement (B): what was verified by computer}\label{app:capB2}
For all $s\in[0,y]$:
\begin{center}
\begin{tabular}{lll}
\hline
$\gamma$&$y$&verified\\\hline
$[0,0.1]$&$[0,0.3]$&$X_4+T_5<0$\\
$[0.1,0.5]$&$[0,0.3]$&$X_4+T_5<0.1$\\
$[0.5,0.55]$&$[0,0.3]$&$X_4<0.1$\\
$[0.55,1]$&$[0,0.3]$&$X_4<0$\\
$[0,1]$&$[0.3,1]$&$X_4<0$\\\hline
\end{tabular}
\end{center}
The end points $0.1$, $0.55$ and $0.3$ stand for the numbers $\gamma_0$, $\gamma_1$ and $y_0$ of Lemma \ref{lem:cap}. With \eqref{eq:X} this is (B). The programs cover the domain of $(\gamma,y)$ by boxes. On each box the range $[0,1]$ of $s/y$ is cut into eight intervals, $X_4$ is enclosed on each of them in interval arithmetic, and an interval is halved up to twice if the enclosure does not suffice. If this fails, the box in $(\gamma,y)$ is halved. The functions $A_n,B_n$, $n\le4$, are enclosed by partial sums and the tail bounds of Subsection \ref{app:capC}. In the last line of the table and for $\gamma\le\frac12$ the derivatives of $A_n$ in $y$ are unbounded near $y=1$. There one uses closed forms: with $u=(1+\sqrt y)^{2\gamma}$ and $v=(1-\sqrt y)^{2\gamma}$, differentiation of \eqref{eq:E1} at $s=0$ gives
\[ A_0=\frac{u+v}2,\qquad\gamma A_1=\frac{u-v}{4\sqrt y},\qquad\gamma A_2=\frac3{4(1-\gamma^2)}\Bigl[\frac{(1+y)(u-v)}{4y^{3/2}}-\frac{\gamma(u+v)}{2y}\Bigr].\]
In $X_4$ the coefficients of $A_3$ and $A_4$ are $\le0$ by \eqref{eq:bn}, so $A_3$ and $A_4$ may be replaced by lower bounds. These are partial sums, or $A_4\ge A_3\ge A_2$, which holds term by term. The resulting upper bound for $X_4$ is affine in $v$ when $\gamma,y,s$ are fixed, so it is enough to check it for the two ends of an interval that contains $v$.

\subsection{Statement (A): what was verified by computer}\label{app:capA}
The following identities concern the two vertical sides for $y<1$ and the bottom side. No joint limit at $(0,1)$ is used.

\begin{lemma}\label{lem:Gzero}
$G(0,y)=G(1,y)=0$ for $0\le y<1$ and $G(\gamma,0)=\partial_yG(\gamma,0)=0$ for $0\le\gamma\le1$.
\end{lemma}
\begin{proof}
For $\gamma=0$ we have $E=2$ and $\mathcal J=1$. For $\gamma=1$, $E_1=1+y-2s$, $E_2=1+y+4s$ and $\mathcal J=1+4y+y^2$, so $(1-y)^2+3\mathcal J=2(1+2y)(2+y)$. With $s_*=\frac y{2(1+y)}$ we get $1-s_*=\frac{2+y}{2(1+y)}$ and $\frac12E(y,s_*)=1+y+s_*=\frac{(1+2y)(2+y)}{2(1+y)}$. Insert this in \eqref{eq:G}. For $y\to0$, $(1-y)^{2\gamma}+3\mathcal J(y)=4+(12\gamma^2-2\gamma)y+O(y^2)$, $s_*=\frac y2+O(y^2)$, $E(y,s_*)=2+(4\gamma^2-\gamma)y+O(y^2)$, and the last logarithm in \eqref{eq:G} is $\frac y2+O(y^2)$. So $G=\bigl[(6\gamma^2-\gamma)-(6\gamma^2-\frac32\gamma)-\frac12\gamma\bigr]y+O(y^2)=O(y^2)$.
\end{proof}

Therefore one verifies the sign of $G$ itself only away from these sides. Near $\gamma=0$ and $\gamma=1$ one verifies the sign of $\partial_\gamma G$. For small $y$ one uses $G(\gamma,y)=\int_0^y(y-u)\,\partial_y^2G(\gamma,u)\dd u$ and verifies the sign of $\partial_y^2G$, and in the corners, where $\partial_y^2G$ vanishes too, that of $\partial_\gamma\partial_y^2G$. Near $y=1$ the function $v=(1-y)^{2\gamma}$ is not smooth in $y$. Let $\varrho=\sqrt{1-s_*}+\sqrt{y-s_*}$. As $E_1(y,s_*)=\frac12(\varrho^{2\gamma}+v\varrho^{-2\gamma})$, $G$ is a function of $\gamma$, $y$ and $v$, and for fixed $\gamma,y$ it is non-increasing in $v\ge0$ if
\begin{equation}\label{eq:mono}
2\varrho^{4\gamma}+4\varrho^{2\gamma}E_2(y,s_*)\le9\mathcal J(y).
\end{equation}
For $y\ge y_1$ let $\overline G$ be the function that arises from $G$ when $v$ is replaced by its upper bound $(1-y_1)^{2\gamma}$. If \eqref{eq:mono} holds, then $G\ge\overline G$, and $\overline G=0$ for $\gamma=0$. The regions of the first program are the following; those of the second are given in Subsection \ref{app:capC}.
\begin{center}
\begin{tabular}{lll}
\hline
$\gamma$&$y$&verified\\\hline
$[0,0.05]$, $[0.95,1]$&$[0,\frac1{16}]$&$\partial_\gamma\partial_y^2G>0$, respectively $<0$\\
$[0.05,0.95]$&$[0,\frac1{16}]$&$\partial_y^2G>0$\\
$[0,0.05]$&$[\frac1{16},0.98]$&$\partial_\gamma G>0$\\
$[0.95,1]$&$[\frac1{16},1]$&$\partial_\gamma G<0$\\
$[0.05,0.95]$&$[\frac1{16},0.98]$&$G>0$\\
$[0,0.05]$&$[0.98,1]$&\eqref{eq:mono} and $\partial_\gamma\overline G>0$, $y_1=0.98$\\
$[0.05,0.65]$&$[0.98,1]$&\eqref{eq:mono} and $\overline G>0$, $y_1\ge0.98$\\
$[0.65,0.95]$&$[0.98,1]$&$G>0$\\
$[0.1,0.55]$&$[0,0.3]$&$\frac12\partial_y^2G>0.08\,\gamma(1-\gamma)$\\\hline
\end{tabular}
\end{center}
In the seventh line $y_1$ is the lower end of the current box in $y$. For $\gamma\ge0.65$ and $y\ge0.995$ the number $v$ and its derivatives in $\gamma$ are enclosed by intervals with the end $0$. The first eight lines give $G>0$ on $(0,1)^2$, and the last line gives the second statement in (A). On a box with centre $q$ and half-widths $\eta_i$ a function $\Phi$ is bounded below by $\Phi(q)-\sum_i\eta_i\sup|\partial_i\Phi|$, with enclosures of $\Phi(q)$ and of the derivatives on the box. If this bound does not suffice, the box is halved in one of the two directions. Near $y=1$, where $v$ is replaced by a bound or enclosed by an interval, this is done in the direction $\gamma$ only, and $y$ stays an interval. Numerically, the infimum of $G/(\gamma(1-\gamma)y^2)$ on the open square is about $0.0073$, and it is approached near $\gamma=y=1$.

\subsection{Tail bounds and programs}\label{app:capC}
\emph{Tails.} All functions are finite combinations of elementary functions and of sums $\sum_mt_m$ with $t_{m+1}/t_m=\frac{(m+\mathsf a)(m+\mathsf b)}{(m+\mathsf c)(m+1)}\,y$, where $\mathsf a,\mathsf b,\mathsf c$ are affine functions of $\gamma$, and of sums over $n$ as in \eqref{eq:E2}. Taylor coefficients in $(\gamma,y)$ on a box are computed with truncated power series $\sum c_{ij}\xi^i\eta^j$ whose coefficients are intervals. For the remainder after $K$ terms let $\|\cdot\|$ be a submultiplicative norm that bounds the coefficients, and let $\alpha,\alpha',\alpha''>-K$ be numbers with $\|m+\mathsf a\|\le m+\alpha$, $\|m+\mathsf b\|\le m+\alpha'$, $\|(m+\mathsf c)^{-1}\|\le(m+\alpha'')^{-1}$ for $m\ge K$. Then $\|t_{m+1}\|\le\frac{(m+\alpha)(m+\alpha')}{(m+\alpha'')(m+1)}\|y\|\,\|t_m\|$. If the factor is at most $\theta<1$ for $m\ge K$, then $\sum_{m>K}\|t_m\|\le\frac\theta{1-\theta}\|t_K\|$. If $\|y\|\le1$, $\alpha'\le1$, $\alpha'\le\alpha''$ and $\sigma=1+\alpha''-\alpha-\alpha'>1$, then
\begin{equation}\label{eq:gausstail}
\frac{(m+\alpha)(m+\alpha')}{(m+\alpha'')(m+1)}\le\frac{m+\alpha}{m+\alpha+\sigma}\qquad\text{and}\qquad\sum_{m>K}\|t_m\|\le\frac{K+\alpha}{\sigma-1}\,\|t_K\| .
\end{equation}
The first inequality in \eqref{eq:gausstail} is equivalent to $(\alpha'-\alpha'')(1-\alpha')\le0$, the second follows from Gauss's formula for ${}_2F_1(K+\alpha,1;K+\alpha+\sigma;1)$. It is used for $y$ near $1$. The first program uses the norm $\sum|c_{ij}|h_1^ih_2^j$ with $h_1\le0.05$ and $h_2<1-y$ (or $h_2=0$), so a remainder of norm $\Theta$ changes $c_{ij}$ by at most $\Theta h_1^{-i}h_2^{-j}$. The second program uses the supremum on the complex polydisc $|\gamma'-\gamma|\le h_1$, $|y'-y|\le h_2$ and Cauchy's estimates. The sums over $n$ are cut in the same way, with the ratio $\|s_*\|$ times a factor close to $1$, where $s_*\le\frac y2$. The hypergeometric functions in the omitted terms are bounded with \eqref{eq:gausstail}.

\emph{Two programs.} The first program is written in Python and uses the ball arithmetic of the library Arb \cite{Joh17} with $80$ bits. The second is written in C++ and uses intervals of double precision numbers. In it only the operations $+$, $-$, $\times$, $/$ and the square root are used, and after each of them the interval is enlarged by more than the rounding error that the IEEE standard permits; $\exp$ and $\log$ are computed from these operations by power series with explicit remainders. An overflow or a division by an interval that contains $0$ sets a flag, and a box with this flag is never accepted.

The second program was first written separately, from the formulas and not from the first program. For the final version both were revised together, so the final versions are not fully independent of each other. They share the reductions of this appendix, the estimate \eqref{eq:gausstail} and the mean value bound of Subsection \ref{app:capA}. They differ in the arithmetic, in the treatment of the remainders, in the regions for (A), and for small $y$ in the formula for $E_1$: there the first program uses the double series in $s$ and $y$ of Subsection \ref{app:capB}, and the second uses $E_1(y,s)=(1-s)^\gamma{}_2F_1(-\gamma,\frac12-\gamma;\frac12;\frac{y-s}{1-s})$. For larger $y$ both use \eqref{eq:E1}.

\emph{Regions of the second program.} For (B) and for the second statement in (A) they are those of the tables. For $G>0$ the cuts are at $\gamma=0.06$ and $0.94$ in place of $0.05$ and $0.95$, and at $y=0.07$ in place of $\frac1{16}$; the cuts at $\gamma=0.65$ and at $y=0.98$, $0.995$ are the same.

\emph{Result.} Both programs finished on all regions, and no box was left undecided. The numbers of boxes in $(\gamma,y)$, counting also those that were halved later, are the following.
\begin{center}
\begin{tabular}{lrr}
\hline
&first program&second program\\\hline
starting boxes&$876$&$382$\\\hline
(A), $G>0$&$45\,340$&$52\,855$\\
(A), second statement&$596$&$611$\\
(B)&$6\,688$&$7\,680$\\
$R_5\le\frac12$ and constants of the last step&$254$&$154$\\\hline
all boxes&$52\,878$&$61\,300$\\
computing time in seconds&$2142$&$26$\\\hline
\end{tabular}
\end{center}
The bound for $R_5$ and the constants at the end of the proof of Proposition \ref{prop:three} are also proved by hand. The programs verify the constants in a slightly weaker form that is still sufficient.

\emph{Check of the logs.} A third program reads the exact end points of the boxes from the logs and uses only rational arithmetic. For each of the two programs it checks that the boxes fill every region without a hole; that the regions cover the closed unit square, separately for (A) and for (B); that the regions in which only a derivative was enclosed reach the side from which one integrates; that $y_1$ is one number in the whole region $[0,0.05]\times[0.98,1]$ (respectively $[0,0.06]\times[0.98,1]$); and that the boxes with the bound $0.1$ in (B) lie in the region of the second statement in (A). It also verifies Lemma \ref{lem:Gzero} by polynomial identities.

\emph{Versions and tests.} The run was made on Linux (x86\_64) with g++ 13.3.0, Python 3.13.18, python-flint 0.9.0 and FLINT 3.6.0, which contains Arb. The following tests are not part of the proof. In $1980$ comparisons with values computed with $50$ digits no violation of an enclosure or bound was found. Nine statements that are false, or that cannot be proved by a direct enclosure because $G$ or its derivative vanishes on the boundary of the box, were not certified by either program. The second program gave the same boxes without compiler optimisation, with a second compiler, and with a rounding margin that was $400$ times larger. The programs, the logs, the tests and instructions for a new run are in the folder \code{certificate} of the archive \cite{archive}.

\emph{What the lemma rests on.} Either program is enough for Lemma \ref{lem:cap}. Its validity rests on the reductions by hand in this appendix, which both programs use; on the correctness of the program and of the compiler or interpreter; and on the arithmetic, that is, on Arb for the first program and on the rounding of the processor for the second. Nothing in this step has been formalised in a proof assistant.

\end{document}